\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.6cm]{geometry}
\usepackage{array,longtable}
\usepackage[hyphens]{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}
\makeatletter
\newcommand{\genericthmname}{}
\theoremstyle{plain}
\newtheorem*{gthm}{\genericthmname}
\theoremstyle{definition}
\newtheorem*{grem}{\genericthmname}
\newenvironment{nthm}[4][]{\renewcommand{\genericthmname}{#2 #3}%
  \if\relax\detokenize{#1}\relax\begin{gthm}\else\begin{gthm}[#1]\fi
  \phantomsection\protected@edef\@currentlabel{#3}\label{#4}\ignorespaces}{\end{gthm}}
\newenvironment{nrem}[4][]{\renewcommand{\genericthmname}{#2 #3}%
  \if\relax\detokenize{#1}\relax\begin{grem}\else\begin{grem}[#1]\fi
  \phantomsection\protected@edef\@currentlabel{#3}\label{#4}\ignorespaces}{\end{grem}}
\newcommand{\numlabel}[2]{\phantomsection\protected@edef\@currentlabel{#1}\label{#2}}
\newcommand{\eqanchor}[2]{\hfill\phantomsection\protected@edef\@currentlabel{#1}\label{#2}(#1)}
\makeatother

\title[Rule 30 / Rule 150 hybrids from a single seed]{Rule 30 / Rule 150 hybrids from a single seed: partial results on the periodicity of the centre column}
\author{\"Onder Mutluer}
\email{onder@ondermutluer.com}
\date{Preprint draft, 2026-12-29}

\begin{document}
\begin{abstract}
Let $M(S)$ be the cellular automaton on $\mathbb Z$ in which every cell follows the linear Rule 150, except the cells of $S$, which follow Rule 30, started from a single 1 at cell 0. Rule 30 is $M(\mathbb Z)$; whether its centre column is eventually periodic is the first of three open problems on Rule 30 posed by S. Wolfram in 2019. We do not solve it and prove nothing new about Rule 30. For other $S$ we prove: (i) for $S=\{-2,-1\}$ and $\{-3,-2,-1\}$ the centre column is not eventually periodic; (ii) for seven infinite sparse families of $S$ it has a closed form in the Motzkin-parity series $H=z(1+H+H^2)$, and six of the families are not eventually periodic; (iii) if $S\subset\mathbb Z_{<0}$ contains all cells $\le-K_0$, it is not eventually constant; (iv) if $S\subset\mathbb Z_{<0}$, $\min S=-K$ and $-K+1\in S$, it is not $2^r$-periodic from any time $N\le K-2$ on; (v) if the cells $\le0$ follow Rule 150, cell 1 follows Rule 30 and the left half starts empty with a 1 at cell 0, an eventually periodic centre column whose least period is not divisible by 8 is eventually 1, and if cell 2 also follows Rule 30 it is not eventually 1. Computer-assisted results (proved reductions plus exhaustive searches): no period $2^r$ for the strips $\{-K,\dots,-1\}$, $K\le7$, and for 14 of the 15 nonempty subsets of $\{-4,\dots,-1\}$; in (iv), constancy from time $K-1$ on is excluded for $K\le40$. In the setting of (v), a non-constant periodic tail has every period divisible by 16, and if cell 2 also follows Rule 30 the periods $16b$, $32b$ ($b$ odd) and $64$ are excluded; these steps are partly computer-assisted. We also show that the strips converge to the half model $M(\mathbb Z_{<0})$, not to Rule 30. Every non-periodicity proof uses a linear half of the configuration or the sparsity or small size of $S$; we explain why none reaches Rule 30. Numerical observations are labelled and never used in proofs.
\end{abstract}
\maketitle

\begin{center}\small\itshape
Preprint draft, 2026-12-30. Not peer reviewed. The audit status of each result is given in Section~\ref{sec:1.3} and Appendix~\ref{sec:C}.\\[2pt]
This is NOT a solution of the open Rule 30 centre-column problem. Nothing new is claimed for Rule 30 itself.
\end{center}

\tableofcontents

\section{Introduction and scope}\label{sec:1}

\subsection{The problem}\label{sec:1.1}

Rule 30 is the elementary cellular automaton $x_i(t+1)=x_{i-1}(t)+\bigl(x_i(t)\vee x_{i+1}(t)\bigr)$ over $\mathbb F_2$. The first of Wolfram's three open problems on Rule 30 \cite{W19} asks whether the centre column $x_0(t)$, started from a single 1 at cell 0, is ever eventually periodic. It is open. The results on Rule 30 known to us are recalled in Section~\ref{sec:1.5}.

\subsection{\texorpdfstring{The hybrid models $M(S)$}{The hybrid models M(S)}}\label{sec:1.2}

Since $a\vee b=a+b+ab$, Rule 30 is Rule 150, $x_i(t+1)=x_{i-1}+x_i+x_{i+1}$, plus the quadratic term $x_ix_{i+1}$. For $S\subseteq\mathbb Z$ let $M(S)$ be the automaton
\[
x_i(t+1)=x_{i-1}(t)+x_i(t)+x_{i+1}(t)+[i\in S]\,x_i(t)\,x_{i+1}(t),\qquad x_i(0)=[i=0].
\]
The cells of $S$ are called \emph{OR cells}. $M(\varnothing)$ is Rule 150 and $M(\mathbb Z)$ is Rule 30. The centre column is $c(t)=x_0(t)$. Throughout, ``periodic'' means eventually periodic, and ``constant'' means eventually constant, unless we say otherwise.

The idea is to add the nonlinearity in the smallest possible amounts and to see what can still be proved. Spatial mixtures of Rules 30 and 150 are not new: they have been studied for cryptographic purposes (Section~\ref{sec:1.5}). We do not claim the model as new.

\subsection{Results and their status}\label{sec:1.3}

Every statement in this paper carries one of three labels.

\begin{itemize}
\item \textbf{Proved} (theorem, proposition, lemma): a complete argument is given. ``Audited'' means: re-derived line by line, once, in an independent check made by a separate run of Claude that had not written it (see Appendix~\ref{sec:C} and the statement on the use of AI tools), \emph{in the form in which the result was first written in the project} (the source form). Several proofs were rewritten for this paper (Sections~\ref{sec:2}, \ref{sec:5}, \ref{sec:6} and \ref{sec:7} are in a new, uniform presentation). The write-up in this paper was read in an independent referee check (a check of the same kind, by a further separate run of Claude) on 2026-12-29, which re-derived the proofs of Sections~\ref{sec:2}, \ref{sec:5}, \ref{sec:6.1}--\ref{sec:6.4} and \ref{sec:7} line by line; the same referee check did \textbf{not} re-derive the algebra of Sections~\ref{sec:3} and \ref{sec:4} (there only the transfer from the earlier drafts, the tables and the elimination of Section~\ref{sec:3.5} were checked). The table below says which of the two applies. The results added in the last stage of the project (Lemmas~\ref{lem:6.10}, \ref{lem:6.11}, \ref{lem:6.14}, \ref{lem:6.15}, Propositions~\ref{prop:6.12}, \ref{prop:6.13}, Theorem~\ref{thm:13}, Corollary~\ref{cor:6.16}, Remark~\ref{rem:6.17}, and Section~\ref{sec:8}) were audited in their source form in one independent check each; their write-up in this paper was made from the audited reports and has \textbf{not} been read in a second check. Section~\ref{sec:8.1} (Theorems~\ref{thm:15} and \ref{thm:16} and the statements around them, and the corrections of Section~\ref{sec:8}, Remarks 1 and 2, and of Appendix~\ref{sec:D}) was added after that, from three source reports that were each audited once (valid with corrections, applied here); its write-up has likewise \textbf{not} been read in a second check.
\item \textbf{Computer-assisted}: a proved reduction to a finite computation, plus the result of that computation. The scripts are listed in Appendix~\ref{sec:A}.
\item \textbf{Observation (numerical)}: seen in simulations only. Never used in a proof.
\end{itemize}

{\footnotesize
\setlength{\tabcolsep}{0.012\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.130\linewidth}>{\raggedright\arraybackslash}p{0.160\linewidth}>{\raggedright\arraybackslash}p{0.302\linewidth}>{\raggedright\arraybackslash}p{0.312\linewidth}}
\hline
 & \textbf{Set $S$ of OR cells} & \textbf{Statement about the centre column} & \textbf{Status} \\
\hline
\endhead
\hline
\endfoot
Thm 1 & $\{-2,-1\}$ & not eventually periodic & proved; audited in source form (wording corrections applied afterwards, corrected text not re-read; algebra not re-derived in the referee check of this paper, but re-derived later in two further checks, see Appendix~\ref{sec:C}) \\
Thm 2 & $\{-3,-2,-1\}$ & not eventually periodic & proved; audited in source form (wording corrections applied afterwards, corrected text not re-read; algebra not re-derived in the referee check of this paper, but re-derived later in two further checks, see Appendix~\ref{sec:C}) \\
Thm 3 & $-K\in S\subseteq\{-K,\dots,-1\}$ & no period $2^r$, provided a finite search terminates & reduction proved; audited in source form (one definition error and four missing justifications were found and corrected; the corrected text was not re-read; algebra not re-derived in the referee check of this paper, but re-derived later in two further checks, see Appendix~\ref{sec:C}) \\
Comp. 4.1 & strips $K=2,\dots,7$; 14 of the 15 nonempty subsets of $\{-4,\dots,-1\}$ & the search of Thm 3 terminates & computer-assisted, four independent programs \\
Thm 4 (B1) & nonempty subset of $-\{1,5,17,65,\dots\}$ & closed form; not eventually periodic & proved; audited in source form; this write-up re-derived in the referee check \\
Thm 5 (B2) & $\{0\}\cup$ any subset of $\{-2\cdot4^k,\,2\cdot4^k-1:k\ge1\}$ & $1,1,0,0,0,\dots$ (eventually constant) & proved; audited in source form; this write-up re-derived in the referee check \\
Thm 6 (B3) & nonempty subset of $-\{8,32,128,\dots\}$ & closed form; not eventually periodic & proved; the source proof (half-scale reduction) was audited in outline; the direct proof given here (Section~\ref{sec:5.4}) was re-derived in the referee check \\
Thm 7 (B4) & $\{4^k-2\}$, $k\ge1$ & closed form; not eventually periodic & proved; audited in source form; this write-up re-derived in the referee check \\
Thm 8 (B5) & $\{4^k-1\}$, $k\ge1$ & closed form; not eventually periodic & proved; audited in source form; this write-up re-derived in the referee check \\
Thm 9 (B6) & $\{2\cdot4^k\}$, $k\ge1$ & closed form; not eventually periodic & proved; audited in source form; this write-up re-derived in the referee check \\
Thm 10 (B7) & $\{2\cdot4^k-4\}$, $k\ge1$ & closed form; not eventually periodic & proved; audited in source form; this write-up re-derived in the referee check \\
Prop 5.9 & $\{0,1\}$, $\{-1,0\}$, $\{-1,1\}$, $\{-2,2\}$ & closed form; not eventually periodic & proved by hand (the closed forms were first found by the program of Comp. 5.4); re-derived in an independent check \\
Thm 11 & $\mathbb Z_{\le -K_0}\subseteq S\subseteq\mathbb Z_{<0}$ & not eventually constant & proved; audited in source form; this write-up re-derived in the referee check (two independent proofs exist in the sources) \\
Thm 12 & $S\subset\mathbb Z_{<0}$, $\min S=-K$, $-K+1\in S$ & not constant from time $N$ on, for $N\le K-2$ & proved; audited in source form; this write-up re-derived in the referee check \\
Thm 13 & as in Thm 12 & not $2^r$-periodic from time $N$ on, for $N\le K-2$ and every $r\ge0$ & proved; audited in source form (valid with corrections, applied here); this write-up not re-read \\
Prop 6.12 & $S\subset\mathbb Z_{<0}$, $\min S=-K$ & if the centre is $2^r$-periodic from time $N$ on, then $(1+y^{P_0})(1+y+y^2)^N\Phi$ is a polynomial of degree $\le P_0+2N$ & proved; as for Thm 13 \\
Comp. 6.8 & as in Thm 12, $K\le 40$ & not constant from time $N=K-1$ on (so not from any $N\le K-1$) & computer-assisted, at least two independent programs for $K\le40$, one program for $41\le K\le45$ \\
Lemmas~\ref{lem:6.14}, \ref{lem:6.15}, Cor 6.16 & seeds of the left exterior & block lemma; edge consistency is decided within $2n$ steps & proved (an application of known self-similarity); audited in source form (valid); this write-up not re-read \\
Remark~\ref{rem:6.17} & pre-period $N\ge K$ & the two OR cells at the edge give no contradiction (witness $1+y^2$) & (b) proved (short); (a) a decision procedure, sketched here and audited in source form; the depth data are computer-assisted (two programs; depth 12 for $1+y^2+\dots+y^8$ by one program only); this write-up not re-read \\
Comp. 6.9 & strips $K=8,\dots,13$ & not eventually constant & computer-assisted ($K=13$ run by one program only) \\
Prop 7.1 & strips versus half model; two-sided strips versus Rule 30 & first disagreement of the centre columns exactly at $t=2K+3$ & proved; audited in source form; this write-up re-derived in the referee check \\
Thm 14 & cells $\le0$ Rule 150, cell 1 Rule 30, cells $\ge2$ arbitrary; empty left half, $x_0(0)=1$ & if eventually periodic with $8\nmid p$, then eventually 1 & proved; audited in source form (valid with corrections; one step completed by the auditor and given here in that form); this write-up not re-read \\
Cor 8.7 & as in Thm 14, and cell 2 Rule 30 (e.g. $\{1,2\}\subseteq S\subseteq\mathbb Z_{\ge1}$) & not eventually 1; the least period, if any, is divisible by 8 (sharpened in Thm 15, Cor 8.14 and Thm 16) & proved; as for Thm 14 \\
Thm 15 & as in Thm 14 & if eventually periodic and not eventually constant, then 16 divides every period & proved: period 8 by hand; periods $8b$ ($b>1$ odd) computer-assisted (two independent programs); audited in source form (valid with corrections, applied here); this write-up not re-read \\
Cor 8.14 & as in Cor 8.7 & the least period, if any, is divisible by 16 & as for Thm 15 \\
Prop 8.15 & sequences with $c(0)=1$ that satisfy \eqref{eq:8.1}, and the latch only for $t\ge61$ & a non-constant tail with least period 16 occurs & computer-assisted; audited in source form (valid with a correction: the latch fails 13 times, not once; applied here); this write-up not re-read \\
Thm 16 & as in Cor 8.7 & no period $16b$ or $32b$ ($b$ odd, $b=1$ included) and no period 64; least periods $64b$ ($b\ge3$ odd) and multiples of 128 remain open & computer-assisted (reductions proved by hand in Lemma~\ref{lem:8.16}, Prop 8.17, Lemma~\ref{lem:8.18}; each case by two independent programs); audited in source form (valid with corrections, applied here); this write-up not re-read \\
Sect. 8, Remarks 8, 9 & Rule 210 at cell 1; $M(S)$ with $2\in S\subseteq2\mathbb Z_{\ge1}$ & mirror form of Thms 14 and 15 (eventually 1 excluded, eventually 0 allowed and attained); for these $M(S)$ the centre column is not eventually 1, and if it is eventually periodic and not eventually 0, its least period $P$ has $16\mid P$, $P\ne16$ and $32\mid P$ & proved (the parts that use Thm 15(b), among them $32\mid P$, computer-assisted); audited in source form (valid with corrections, applied here); this write-up not re-read \\
\end{longtable}
}

\subsection{What is not claimed}\label{sec:1.4}

\begin{itemize}
\item Nothing new is proved about $S=\mathbb Z$ (Rule 30); the elementary period-1 fact recalled in Section~\ref{sec:1.5} is not ours to claim.
\item There is no argument that works for all strip widths $K$ at once, except Theorems~\ref{thm:12} and \ref{thm:13}, which only exclude small pre-periods ($N\le K-2$): Theorem~\ref{thm:12} for period 1, Theorem~\ref{thm:13} for periods $2^r$. Neither excludes any period for any single $K$.
\item For $K\ge4$ nothing is proved about periods with an odd factor greater than 1.
\item For the half model $M(\mathbb Z_{<0})$ only period 1 is excluded.
\item Theorem~\ref{thm:14} and Section~\ref{sec:8.1} need a linear left half and an empty left tail. Periods divisible by 8 are treated only in part: under (H) a non-constant periodic tail has every period divisible by 16 (Theorem~\ref{thm:15}), and if cell 2 also follows Rule 30, the periods $16b$, $32b$ ($b$ odd) and 64 are excluded (Theorem~\ref{thm:16}); least periods $64b$ ($b\ge3$ odd) and multiples of 128 are open. The property of cell 1 that these proofs use, the latch, is shared by some rules other than the OR (Section~\ref{sec:8}, Remark 8). For models with OR cells on both sides of the centre there is no general result; only the family of Theorem~\ref{thm:5} and a few small models are settled: $\{-2,1\}$ (by hand, Section~\ref{sec:5.8}) and $\{-1,1\}$, $\{-2,2\}$ (by hand, Proposition~\ref{prop:5.9}).
\item The sparse families of Section~\ref{sec:5} are solvable because in them the OR either never fires or acts linearly on the orbit. Their non-periodicity comes from the linear part. They say nothing about the mechanism that makes Rule 30 look random.
\item A strip of width $K$ agrees with the half model, not with Rule 30, and only for $2K+2$ steps at the centre (Section~\ref{sec:7}). Pointwise convergence does not transport ``not eventually periodic'' to the limit.
\item Novelty is not established for any result here; see Section~\ref{sec:1.5}.
\end{itemize}

\subsection{Relation to earlier work}\label{sec:1.5}

The literature search behind this section was short, used open sources only, and for most items only the abstract or a search summary was read. ``Not found'' below does not mean ``does not exist''.

\begin{itemize}
\item \textbf{The model.} Hybrid automata that mix Rule 30 and Rule 150 cells are known in the cryptographic literature, for example Karmakar \cite{K18}, who studies such hybrids as pseudo-random generators over a few iterations and varies the spacing of the nonlinear cells; see also \cite{MR21} for linear automata with a few injected nonlinear cells, and \cite{DFP12} for the general theory of non-uniform cellular automata; nilpotency, periodic points and decidable properties of non-uniform automata are studied in \cite{KK21,P22} (known to us from their zbMATH and arXiv records only). In the abstracts that were read there is no statement about periodicity of a column from a single seed.
\item \textbf{The series $H$ and $E$.} $H=z(1+H+H^2)$ is the generating function of the Motzkin numbers shifted by one, reduced mod 2 (Deutsch and Sagan \cite{DS06}; OEIS A039963). $E=\sum_{v_2(n)\text{ even}}z^n$ is the period-doubling sequence; its appearance in the column next to the centre of Rule 150 is noted in \cite[p.~885]{NKS}. That the space-time diagrams of linear cellular automata over finite fields are algebraic, and their columns automatic, is classical \cite{LD93,AHPPS97,RY15}; Lemmas~\ref{lem:6.14}, \ref{lem:6.15} and Remark~\ref{rem:6.17}(a) are applications of this self-similarity. None of this is ours.
\item \textbf{Rule 30, diagonals.} Left diagonals of Rule 30 from a single seed are eventually periodic with periods that are powers of two. Our literature notes attribute this theorem to Rowland \cite{R06}; see also Jen \cite{J86,J90}, whose papers we have not read and whose statements on diagonals we therefore do not cite. We use the elementary recursion behind this fact in Section~\ref{sec:6}.
\item \textbf{Rule 30, columns.} According to secondary accounts (our literature notes and the summary given in \cite{C26}), Jen proved that in the orbit of a finite configuration of Rule 30 at most one column can be eventually periodic (\cite{J86}, Theorem 2b, and \cite{J90}, Proposition 3, as cited in \cite{C26}), and Kopra \cite{Ko22} generalised this to a class of automata containing Rule 30. We have not read the original texts.
\item \textbf{Rule 30, the centre column is not eventually constant: an elementary fact.} For Rule 30 itself, from a single seed, the centre column cannot be eventually constant, by a short argument that uses left permutivity \eqref{eq:2.7}, the OR at cell 0 (for the constant 1), the monotonicity of $x_1$ while $c=0$ (the OR at cell 1), and the two edges of the single-seed light cone. It was written down in this project as a remark (with the comment ``probably classical; no claim of novelty'') and re-derived in the referee check of this paper. In full: suppose $c(t)=1$ for $t\ge N$. Then $1=c(t+1)=x_{-1}(t)+(1\vee x_1(t))$ gives $x_{-1}(t)=0$ for $t\ge N$, and \eqref{eq:2.7} gives in turn $x_{-2}(t)=1$, $x_{-3}(t)=0$, $x_{-4}(t)=1,\dots$ for $t\ge N$: ones outside the light cone at time $N$, a contradiction. Suppose instead $c(t)=0$ for $t\ge N$. Then $x_{-1}(t)=x_1(t)$ and $x_1(t+1)=x_1(t)\vee x_2(t)$ for $t\ge N$, so $x_1$ is nondecreasing from time $N$ on. If $x_1$ is eventually 1, then so is $x_{-1}$, and \eqref{eq:2.7} applied to the two adjacent constant columns $x_{-1}\equiv1$, $c\equiv0$ gives $x_{-2}\equiv0$, $x_{-3}\equiv1$, $x_{-4}\equiv0,\dots$, the same contradiction. If $x_1(t)=0$ for all $t\ge N$, then $x_2(t)=0$ and then successively every column to the right vanishes for $t\ge N$, contradicting $x_t(t)=1$. We do not know where this argument first appears; \cite{C26} reports that the case ``eventually 1'' is already excluded by Jen (\cite{J86}, Theorem 7a; not checked by us). In $M(S)$ with $S\subset\mathbb Z_{<0}$ this short argument is not available, because the cells 0 and 1 are not OR cells. So the Rule 30 counterpart of our period-1 results (Theorems~\ref{thm:11} and \ref{thm:12}, Computation~\ref{comp:6.9}) for the single seed is an elementary fact and not a recent or deep result.
\item \textbf{Condrey.} Condrey \cite{C26} (arXiv preprint, September 2026, not refereed) states and proves the stronger statement that for Rule 30 no column of the orbit of a nonzero finite configuration is eventually constant, with the sharp bound that, for a nonzero configuration supported in $[-w,w]$, $w\ge1$, the constant prefix of the centre column has length at most $w+2$ (times $0,\dots,w+1$); periods $\ge2$ are explicitly left open there. The proof is elementary and local: left permutivity makes the left half a function of the right half and the centre column, and the OR at the observed cell (for the constant 1) or at its right neighbour (for the constant 0) forces an alternating pattern with infinitely many ones on the left. The full text (HTML version v1) was read once in this project and its main chain of statements was re-derived; this is not a referee check. A second, independent check compared this paragraph with the full text and followed the main chain; the general-$w$ proof of the bound was not re-derived in either check (it was only reproduced numerically for $w\le7$). An independent Lean formalisation of the bound $w+2$ is claimed in a public repository (only its README was read; not verified). Condrey's method does not extend, as it stands, to the centre columns treated in Theorems~\ref{thm:11} and \ref{thm:12}: it needs the OR in the observed cell (for the constant 1) and in its right neighbour (for the constant 0), whereas in those theorems the cells 0 and 1 are linear and all OR cells lie strictly to the left of the centre. Its direct adaptation says nothing about those centre columns; we have not shown that no local argument of this type can reach them. Conversely, our method does not give Rule 30 either: it uses the linearity of the right half through \eqref{eq:2.8}. As far as we can tell neither result implies the other; our period-1 results are a counterpart of \cite{C26} for a different family of automata, not a special case of it. \emph{Remark (checked independently, not by a human).} A short adaptation of Condrey's argument gives: in any $M(S)$ and for any nonzero finite initial configuration, column $i$ is not eventually 1 if $i\in S$ and not eventually 0 if $i+1\in S$. (Derived in the project; re-derived once and tested in a second, independent check; no human has read it; whether it is in the literature was not searched and no novelty is claimed; not used in this paper.) Neither condition can be dropped: $M(\{1\})$ has centre column identically 1 (Section~\ref{sec:5.8}) and $M(\{0\})$ has centre column $1,1,0,0,\dots$ (Theorem~\ref{thm:5}). Theorem~\ref{thm:14} (Section~\ref{sec:8}) extends the case $i=0$, $1\in S$ of this remark from period 1 to all periods not divisible by 8, under a linear left half and an empty left tail; its proof does not use the remark.
\item \textbf{Other recent preprints.} Chan-L\'opez and Mart\'{\i}n-Ruiz \cite{CM26} compare Rule 30 with symmetric nonlinear rules and use Rule 150 as a control; the rule there is the same in every cell. A public repository \cite{Co-repo} collects source formulas of the Green type for Rule 30 and a list of approaches ``shown not to work''. (a) Kaimfa \cite{Ka26} (Hexagon preprint, October 2026, not refereed; its Hexagon page declares a mix of human-written and AI-generated text, and its acknowledgement states that the computational experiments and verification scripts were developed with the assistance of AI systems) studies Wolfram's first problem through a half-line driven by a periodic boundary sequence and reduces it, using Condrey's result and the reduction to finite seeds, to an open statement called the Echo Lemma; it also proves the analogue for Rule 150 at every odd period. We read the full text of version 1 after the rest of this paper was written; we did not check its proofs. It uses the device of Sections~\ref{sec:3}, \ref{sec:4} and \ref{sec:6}, a periodic centre column that drives the left half through left permutivity, for Rule 30 itself and a non-constant period (the constant case is left to Condrey's result); there the column $x_{-1}$ is free at dark minutes, whereas in Sections~\ref{sec:3}, \ref{sec:4} and \ref{sec:6} the linear right half fixes it through \eqref{eq:2.8}. It was posted before this paper. Two of its statements are close to items of ours. Its triangularity (Proposition 4.4 there, stated after a dependence-window lemma without a separate proof: at a dark minute the new condition forces the free bit, at a lit minute it only filters earlier bits) rests on the same principle as the ``balance'' statement of Section~\ref{sec:9}, item 1: the newest unknown bit enters each new condition by XOR. The settings differ (there Rule 30 itself, a non-constant periodic centre and the condition that the start is finite; here a strip, a constant centre and the true values of the edge column $x_{-K}$), and the second half of our statement (for arbitrary data the search need not terminate) is not stated there. Its forced identities near the centre for two-sided period two (Section~\ref{sec:5} there, including $x_{-4}(2n)\equiv0$) agree with computations in our project notes, which go up to depth 5 and are not reproduced in this paper. One item of its list of barriers, the observation that exact local forcing ends within about 9 to 11 cells of the centre, is of the same kind as the obstacle described in Section~\ref{sec:9}, item 1. We found in it no statement about the hybrid models $M(S)$. The items (b) to (d) are known to us only from titles, abstracts or search summaries; they were not read and not checked. (b) Nersissian \cite{N26} (2026) concerns diagonal periods of Rules 30, 86 and 135 and is related to Section~\ref{sec:6.2}; according to the search summary it does not determine the centre column. (c) Coven, Pivato and Yassawi \cite{CPY07} study orbit closures of left permutive cellular automata (odometers); the automaton there is the same in every cell. (d) Hartman, Tamayo and Klein \cite{HTK87} study random fixed mixtures of XOR and AND cells, in two dimensions and experimentally.
\item \textbf{What was not found.} A topic-level search of zbMATH Open, done at an earlier stage of the project (the project note says ``about 50 queries''; the stored query log contains 32 distinct queries), and a limited title search in MR Lookup found, in the records screened at that time, no statement on the periodicity of the centre column of a Rule 30/150 hybrid from a single seed and no mention of the distances $4^k+1$ or $2\cdot4^k$. The later families ($4^k-2$, $4^k-1$, $2\cdot4^k-4$) were not searched separately. The identity behind the families (the supports of $H^{q+1}$ and $H^q$ are disjoint for $q=4^k$) is a short computation and may well be folklore. Proposition~\ref{prop:7.1} is an elementary light-cone statement and is very likely known in some form. A second search of zbMATH Open on 2026-12-29 (34 free-text queries and 14 field searches in titles, review texts, the MSC classes 37B15, 68Q80, 11B85 and reference lists) found no publication that overlaps the results of Sections~\ref{sec:2} to \ref{sec:7}; it found the general items \cite{LD93,AHPPS97,KK21} cited above. That search was made before the latest results (Theorems~\ref{thm:13} to \ref{thm:16}, Proposition~\ref{prop:6.12}, the branching of the edge frame in Section~\ref{sec:9}, item 3) were obtained and contained no queries aimed at them; arXiv was not searched systematically; \cite{Ka26} was read later (item (a) above). We therefore make no claim about their novelty. The branching is close to the known folding criterion for the left diagonals of Rule 30 \cite{R06}; the recursion \eqref{eq:6.1} and this criterion are also stated in \cite{Ka26} (Proposition 4.8 there, which refers to Wolfram's notes).
\end{itemize}

\subsection{Organisation}\label{sec:1.6}

Section~\ref{sec:2} collects the common tools. Sections~\ref{sec:3} and \ref{sec:4} treat the strips $\{-2,-1\}$, $\{-3,-2,-1\}$ and periods $2^r$ for wider strips. Section~\ref{sec:5} treats the sparse families. Section~\ref{sec:6} contains the two ``not eventually constant'' results, their extension to periods $2^r$ with small pre-period, and an analysis of the next pre-period. Section~\ref{sec:7} identifies the limit of the strips. Section~\ref{sec:8} treats a class with a linear left half and an OR cell at cell 1, and Section~\ref{sec:8.1} the periods divisible by 8 in that class. Section~\ref{sec:9} lists open questions. Appendix~\ref{sec:A} lists all computer-assisted steps and the scripts, Appendix~\ref{sec:B} the numerical tests (which are not part of any proof), Appendix~\ref{sec:C} the audit status of each result, Appendix~\ref{sec:D} the four sanity requirements theorem by theorem.

Four sanity requirements were applied to every argument, and we recommend them to anyone attempting to extend this work. An argument for non-periodicity (1) must fail for the linear rules (Rules 90, 150) and for Rule 210; (2) must not ``prove'' non-periodicity for the models whose centre column is periodic, namely $S=\{-2\},\{0\},\{1\},\{-2,1\}$ and the family of Theorem~\ref{thm:5}; (3) must use the single-seed start, that is, the fact that the left tail is identically zero; (4) must not rest on a finite computation unless it is explicitly a proved reduction to one. Theorems~\ref{thm:14} and \ref{thm:15} do not meet the Rule 210 part of requirement (1) as it is stated: with Rule 210 at cell 1 the same proofs run and give the mirror statement (eventually 0 instead of eventually 1), which is true and is attained (Section~\ref{sec:8}, Remarks 1 and 8). We report this as it is and leave the requirement as stated.

\section{Common tools}\label{sec:2}

\subsection{\texorpdfstring{The series $E$ and $H$}{The series E and H}}\label{sec:2.1}

All series are in $\mathbb F_2[[z]]$ or $\mathbb F_2((z))$. For a column $x_i$ we write $X_i=\sum_{t\ge0}x_i(t)z^t$, and $C=X_0$. $\odot$ is the termwise product of series, $[z^n]F$ or $[F]_n$ the coefficient of $z^n$, and $[\,\cdot\,]$ around a condition is 1 if it holds and 0 otherwise. A sequence over a finite field is eventually periodic if and only if its generating function is rational.

Let $e(n)=1$ if $n\ge1$ and $v_2(n)$ is even, and $e(n)=0$ otherwise; $E(z)=\sum_n e(n)z^n$. Then $E^2=\sum_{v_2(m)\text{ odd}}z^m$, so
\begin{equation*}\tag{2.1}\label{eq:2.1}
E^2+E=\frac{z}{1+z},\qquad E(z)=E(z^2)+\frac{z}{1+z}.
\end{equation*}
Let $H\in\mathbb F_2[[z]]$ be the unique series with $H(0)=0$ and $H=z(1+H+H^2)$, and let $h(n)=[z^n]H$.

\begin{nthm}{Lemma}{2.1}{lem:2.1}
(a) $H=1+\dfrac{(1+z)E}{z}$, that is, $h(0)=0$ and $h(n)=e(n)+e(n+1)$ for $n\ge1$.\par (b) $\dfrac1H=\dfrac1z+1+H=\dfrac{1+(1+z)E}{z}$. \eqanchor{2.2}{eq:2.2}\par (c) $1+zH^2=(1+z)(1+H)$, $\ 1+H^2=\dfrac{(1+z)H}{z}$, $\ H+\dfrac1H=1+\dfrac1z$. \eqanchor{2.3}{eq:2.3}\par (d) $\dfrac{H}{1+z}=\dfrac1{1+z}+\dfrac Ez$, hence $\sum_{M\le n}h(M)=1+e(n+1)$ for $n\ge0$. \eqanchor{2.4}{eq:2.4}\par (e) $HE=1+\dfrac Ez$, hence $[HE]_n=[n=0]+e(n+1)$. \eqanchor{2.5}{eq:2.5}\par (f) $H^q=H(z^q)$ if $q$ is a power of 2.
\end{nthm}

\begin{proof}
(a) Put $K=1+(1+z)E/z$. Its constant term is $1+e(1)=0$. By \eqref{eq:2.1}, $zK^2+(1+z)K+z=z+\frac{(1+z)^2}{z}(E^2+E)+1+z+z=(1+z)+(1+z)=0$, so $K=z(1+K+K^2)$ and $K=H$. (b) Divide $H=z(1+H+H^2)$ by $zH$ and insert (a). (c) $zH^2=H+z+zH$ gives the first identity; the other two are $zH^2+(1+z)H+z=0$ divided by $z$ and by $zH$. (d) is (a) divided by $1+z$. (e) $HE=E+(1+z)E^2/z=E+(1+z)E/z+1$ by \eqref{eq:2.1}. (f) Frobenius.
\end{proof}

\begin{nthm}[irrationality]{Lemma}{2.2}{lem:2.2}
$E\notin\mathbb F_2(z)$; $H$ is quadratic over $\mathbb F_2(z)$ with conjugate $1/H$; and for $n\ge1$, $a\in\mathbb Z$ the series $(1+z^aH^n)/(1+z)$ is not rational. Hence a centre column with $C=(1+z^aH^n)/(1+z)$, $n\ge1$, is not eventually periodic.
\end{nthm}

\begin{proof}
Suppose $e$ had eventual period $P=2^bo$ with $o$ odd. For $n=2^{b+1}r$ with $r$ odd and large, $v_2(n)=b+1$ and $v_2(n+P)=b$, so $e(n)\ne e(n+P)$. So $E$, and by Lemma~\ref{lem:2.1}(a) also $H$, is not rational. $H$ is a root of $zX^2+(1+z)X+z$. Since $H\notin\mathbb F_2(z)$ and the degree is 2, this polynomial is irreducible over $\mathbb F_2(z)$; it is separable (its derivative in $X$ is $1+z\ne0$), and its roots have product 1. So the extension $\mathbb F_2(z)(H)$ has a nontrivial automorphism $\sigma$, and $\sigma$ sends $H$ to $1/H$ (equivalently $E$ to $E+1$). If $H^n\in\mathbb F_2(z)$ then $H^n=\sigma(H^n)=H^{-n}$, so $H^{2n}=1$; but $H^{2n}$ has $z$-adic valuation $2n\ge1$. Finally $z^a$ and $1+z$ are units of $\mathbb F_2(z)$.
\end{proof}

\subsection{The Green (Duhamel) decomposition}\label{sec:2.2}

For $j\in S$ let $s_j(t)=x_j(t)\,x_{j+1}(t)$ be the \emph{firing sequence} of the OR cell $j$, and $\mathcal S_j=\sum_t s_j(t)z^t$ its series. By the definition of $M(S)$, the model is Rule 150 with the source $s_j(t)$ added at cell $j$ at time $t+1$.

\begin{nthm}[Rule 150 from a single seed]{Lemma}{2.3}{lem:2.3}
In $M(\varnothing)$, $X_i=G_i:=\dfrac{H^{|i|}}{1+z}$.
\end{nthm}

\begin{proof}
The columns of Rule 150 are the unique power series with $X_i=[i=0]+z(X_{i-1}+X_i+X_{i+1})$. For $G_i$: if $i\ge1$, $(1+z)G_i+z(G_{i-1}+G_{i+1})=\bigl(H^i+H^{i-1}z(1+H+H^2)\bigr)/(1+z)=0$; if $i=0$ it is $(1+z+2zH)/(1+z)=1$.
\end{proof}

\begin{nthm}[Green formula]{Proposition}{2.4}{prop:2.4}
In every $M(S)$, including Rule 30,
\begin{equation*}\tag{2.6}\label{eq:2.6}
X_i=G_i+z\sum_{j\in S}G_{i-j}\,\mathcal S_j=\frac{1}{1+z}\Bigl(H^{|i|}+z\sum_{j\in S}H^{|i-j|}\mathcal S_j\Bigr).
\end{equation*}
In particular the centre column is eventually periodic if and only if $\sum_{j\in S}H^{|j|}\mathcal S_j$ is rational.
\end{nthm}

\begin{proof}
Linearity of Rule 150 (Duhamel's principle): a unit source at cell $j$ at time $t+1$ contributes $z^{t+1}G_{i-j}$ to column $i$. The sum converges $z$-adically because $s_j(t)=0$ for $t<|j|$ (light cone).
\end{proof}

This formula, in various notations, is standard; formulas of this type for Rule 30 also appear in \cite{Co-repo}. It says that every $M(S)$ orbit is the Rule 150 triangle of the seed plus one Rule 150 triangle for each firing.

\begin{nthm}[exterior regions]{Corollary}{2.5}{cor:2.5}
If $b\ge0$ and $S\subseteq(-\infty,b]$, then $X_i=H^{\,i-b}X_b$ for $i\ge b$. If $a\le0$ and $S\subseteq[a,\infty)$, then $X_i=H^{\,a-i}X_a$ for $i\le a$. In particular, for $S\subseteq\{-K,\dots,-1\}$: $X_i=H^iC$ for $i\ge0$ and $X_i=H^{|i|-K}X_{-K}$ for $i\le-K$.
\end{nthm}

\begin{proof}
For $i\ge b$ and every $j\in S\cup\{0\}$, $|i-j|=(i-b)+|b-j|$; factor $H^{i-b}$ out of \eqref{eq:2.6}. Similarly on the left.
\end{proof}

So everything outside the strip is the Rule 150 propagation of the two edge columns.

\begin{nthm}[edge column of a strip, trace form]{Proposition}{2.6}{prop:2.6}
Let $S\subseteq\{-K,\dots,-1\}$ and put $\mathcal S_{-m}=0$ for $-m\notin S$. Then
\[
X_{-K}=H^K\Bigl(C+\sum_{m=1}^{K}\tau_m\,\mathcal S_{-m}\Bigr),\qquad \tau_m=\frac{H^m+H^{-m}}{H+H^{-1}}\in\mathbb F_2[1/z],
\]
with $\tau_0=0$, $\tau_1=1$, $\tau_{m+1}=(1+\tfrac1z)\tau_m+\tau_{m-1}$.
\end{nthm}

\begin{proof}
By \eqref{eq:2.6}, $(1+z)X_{-K}=H^K+z\sum_mH^{K-m}\mathcal S_{-m}$ and $(1+z)C=1+z\sum_mH^m\mathcal S_{-m}$. Subtract $H^K$ times the second from the first and use $z(H+H^{-1})=1+z$ from \eqref{eq:2.3}.
\end{proof}

For $K=1$ this is the closed relation $X_{-1}/H=C+\mathcal S_{-1}$. For $K\ge2$ the firing series enter the two edge columns with different weights ($H^{K-m}$ on the left, $H^m$ at the centre), and Proposition~\ref{prop:2.6} is an identity that by itself decides nothing about periodicity.

\begin{nthm}[verification principle]{Lemma}{2.7}{lem:2.7}
Let $T\subseteq S$ be finite and let series $\mathcal Q_j\in z\,\mathbb F_2[[z]]$, $j\in T$, be given. Define $\tilde X_i=G_i+z\sum_{j\in T}G_{i-j}\mathcal Q_j$. If $\tilde X_j\odot\tilde X_{j+1}=\mathcal Q_j$ for all $j\in T$ and $\tilde X_j\odot\tilde X_{j+1}=0$ for all $j\in S\setminus T$, then $\tilde X_i=X_i$ for all $i$: the $\tilde X_i$ are the columns of $M(S)$, and $\mathcal S_j=\mathcal Q_j$ ($j\in T$), $\mathcal S_j=0$ ($j\in S\setminus T$).
\end{nthm}

\begin{proof}
By Lemma~\ref{lem:2.3} and linearity, $\tilde X_i=[i=0]+z(\tilde X_{i-1}+\tilde X_i+\tilde X_{i+1})+[i\in T]\,z\mathcal Q_i$. With the hypothesis, the coefficients $\tilde x_i(t)$ satisfy $\tilde x_i(0)=[i=0]$ and the recursion of $M(S)$. The recursion determines the orbit from the initial row.
\end{proof}

The restrictions ``$T$ finite'' and ``$\mathcal Q_j\in z\,\mathbb F_2[[z]]$'' in the statement are not used in the proof; they are kept because they hold in every application below. Infinite $S$ in Theorems~\ref{thm:4} to \ref{thm:6} is handled through Corollary~\ref{cor:2.8}.

\begin{nthm}[transparent cells]{Corollary}{2.8}{cor:2.8}
If $x_jx_{j+1}\equiv0$ on the orbit of $M(S)$ for every $j$ in a set $T$, then $M(S\cup T)$ has the same orbit as $M(S)$.
\end{nthm}

\subsection{Determination to the left}\label{sec:2.3}

In every $M(S)$ the rule can be solved for the left neighbour:
\begin{equation*}\tag{2.7}\label{eq:2.7}
x_{i-1}(t)=x_i(t+1)+f_i\bigl(x_i(t),x_{i+1}(t)\bigr),\qquad f_i=\vee\ (i\in S),\quad f_i=+\ (i\notin S).
\end{equation*}
So two adjacent columns determine every column to their left. This holds in Rule 30 as well (left permutivity) and is the reason why any argument must use that the left tail is empty: with a free left tail the centre column can be continued arbitrarily.

\begin{nthm}[the column next to the centre]{Lemma}{2.9}{lem:2.9}
Let $S\subseteq\mathbb Z_{<0}$, and put $i_j=c(j)+c(j-1)$ with $c(-1)=0$, $I=\sum_ji_jz^j=(1+z)C$. Then $X_1=HC$ and
\begin{equation*}\tag{2.8}\label{eq:2.8}
zX_{-1}=C+1+I\,E,\qquad\text{i.e.}\qquad x_{-1}(t)=c(t+1)+\sum_{0\le j\le t}i_j\,e(t+1-j)\quad(t\ge0).
\end{equation*}
\end{nthm}

\begin{proof}
$X_1=HC$ by Corollary~\ref{cor:2.5}. Cell 0 follows Rule 150, so $(C+1)/z=X_{-1}+C+HC$. By Lemma~\ref{lem:2.1}(d), $HC=HI/(1+z)=C+IE/z$.
\end{proof}

Thus, when the right half is linear, the column $x_{-1}$ is the centre column plus a superposition of shifted copies of the fixed sequence $e$, one for each change of the centre column. If the centre column is eventually constant the superposition is finite. This is the entry point of Sections~\ref{sec:3}, \ref{sec:4} and \ref{sec:6}.

\section{\texorpdfstring{Two adjacent OR cells: $S=\{-2,-1\}$}{Two adjacent OR cells: S=-2,-1}}\label{sec:3}

\begin{nthm}{Theorem}{1}{thm:1}
In $M(\{-2,-1\})$ the centre column $c(t)=x_0(t)$ is not eventually periodic (any period, any pre-period).
\end{nthm}

The proof uses that both sides of $\{-2,-1\}$ are linear. In our experiments $M(\{-2,-1\})$ is among the smallest hybrids whose centre column looks random (an observation, not used in the proof).

The proof assumes that $c$ is eventually periodic, computes one nonlinear equation in an explicit field of algebraic functions, and compares one coefficient. The comparison fails at the eighth step for the actual first eight centre bits $1,1,1,0,0,0,0,0$. The period and the pre-period are arbitrary throughout; the only finite computation is the eight-step table in Section~\ref{sec:3.5}.

Numbering: the four lemmas of this section are Lemmas~\ref{lem:3.1} to \ref{lem:3.4}. The two lemmas of Section~\ref{sec:4} are called Lemma~\ref{lem:4.A} and Lemma~\ref{lem:4.B}, because the numbers 4.1 to 4.5 are used there for a computation and for observations.

\subsection{One equation}\label{sec:3.1}

Write $C,A,Y$ for the series of $c=x_0$, $a=x_{-1}$, $y^\circ=x_{-2}$. The cells $i\ge1$ and $i\le-3$ are linear and start empty, so $X_1=HC$, $X_{-3}=HY$ (Corollary~\ref{cor:2.5}).

\begin{itemize}
\item Cell 0: $(C+1)/z=A+C+HC$, so $A=C/H+1/z$.
\item Cell $-1$: $a(t+1)=y^\circ(t)+(a(t)\vee c(t))$, $a(0)=0$.
\item Cell $-2$: $Y/z=HY+Y+A+A\odot Y$, so $Y/H=A\odot(1+Y)$. If $a(t)=1$ then $1+y^\circ(t)=a(t+1)$ by cell $-1$. Hence
\end{itemize}
\begin{equation*}\tag{3.1}\label{eq:3.1}
Y/H=\sum_t a(t)a(t+1)z^t.
\end{equation*}

Shift the index by one. Put $i_n=c(n)+c(n-1)$ with $c(-1)=0$, $i_n=0$ for $n<0$, and $I=\sum i_nz^n=(1+z)C$. Put
$b(n)=a(n-1)$, $y(n)=y^\circ(n-1)$, $g(n)=b(n)b(n+1)$ for $n\ge1$, all $0$ for $n\le0$. By \eqref{eq:2.2}, $zA=C+1+IE$, so for $n\ge1$
\begin{equation*}\tag{3.2}\label{eq:3.2}
b(n)=c(n)+\sum_{0\le j<n}i_j\,e(n-j),\qquad y(n)=b(n+1)+\bigl(b(n)\vee c(n-1)\bigr).
\end{equation*}
With $\mathcal Y=\sum y(n)z^n$, $\mathcal G=\sum g(n)z^n$, equation \eqref{eq:3.1} becomes
\begin{equation*}\tag{3.3}\label{eq:3.3}
z\,\mathcal G=\bigl(1+(1+z)E\bigr)\mathcal Y.
\end{equation*}

\textbf{From now on suppose $c$ is periodic.} Then $(i_n)$ is periodic; let $P=pm$ be a period of its tail, $p=2^r$, $m$ odd.

\subsection{The field and the atoms}\label{sec:3.2}

Let $\mathbb F=\overline{\mathbb F_2}$, $R=\mathbb F(z)$, $\mu=\{\zeta\in\mathbb F:\zeta^m=1\}$ (so $|\mu|=m$), $\wp(X)=X^2+X$. For $\zeta\in\mu$ put
\[
r_\zeta=\frac{\zeta z}{1+\zeta z},\quad U_\zeta=E(\zeta z),\quad \ell_\zeta(n)=\sum_{0\le j\le n}\zeta^{j}e(n-j),\quad F_\zeta=\sum_n e(n)\,\ell_\zeta(n)\,z^n .
\]

By \eqref{eq:2.1}, $\wp(U_\zeta)=r_\zeta$. Also $\sum\ell_\zeta(n)z^n=U_1/(1+\zeta z)$ and $\ell_\zeta(n)^2=\ell_{\zeta^2}(n)$.
Let $\mathbb M=R(U_\zeta:\zeta\in\mu)$.

\begin{nthm}{Lemma}{3.1}{lem:3.1}
$\wp(F_1)=\dfrac{U_1}{1+z}$, and for $\zeta\ne1$, with $k_\zeta=\dfrac1{1+\zeta}$,
\[
\wp(F_\zeta)=\frac{U_1}{1+\zeta z}+k_\zeta\,(U_\zeta+U_1+r_\zeta+r_1).
\]
\end{nthm}

\begin{proof}
Put $n_\xi(n)=\sum_{1\le d\le n}e(d)\xi^d$ and $s_\xi(n)=\sum_{1\le d\le n}\xi^d$. Splitting $d$ into odd and even and using $e(2d')=1+e(d')$,
$n_\xi(n)=n_{\xi^2}(\lfloor n/2\rfloor)+s_\xi(n)$. With $\xi=\zeta^{-1}$ we have $\ell_\zeta(n)=\zeta^nn_\xi(n)$, so $F_\zeta=\sum e(n)\zeta^nn_\xi(n)z^n$ and
$F_\zeta^2=\sum_q e(q)\zeta^{2q}n_{\xi^2}(q)z^{2q}$. Splitting $F_\zeta$ into even and odd $n$,
\[
F_\zeta=F_\zeta^2+\sum_n\zeta^n n_{\xi^2}(\lfloor n/2\rfloor)z^n+\sum_n\zeta^ns_\xi(n)z^n+\sum_q e(q)\zeta^{2q}s_\xi(2q)z^{2q}.
\]
The two middle sums add to $\sum\zeta^nn_\xi(n)z^n=U_1/(1+\zeta z)$. If $\zeta=1$ then $s_\xi(2q)=0$. If $\zeta\neq1$ then $s_\xi(2q)=k_\zeta(1+\zeta^{-2q})$
and the last sum is $k_\zeta(U_\zeta^2+U_1^2)$.
\end{proof}

\begin{nthm}[independence]{Lemma}{3.2}{lem:3.2}
(a) The monomials $U^S=\prod_{\zeta\in S}U_\zeta$, $S\subseteq\mu$, are a basis of $\mathbb M$ over $R$.\par (b) $1$ and the $F_\zeta$ $(\zeta\in\mu)$ are linearly independent over $\mathbb M$.
\end{nthm}

\begin{proof}
Fact used: if $x\in R$ has a pole at a point then $\wp(x)$ has a pole of even order there. So no element of $R$ with a simple pole is in $\wp(R)$.\par (a) A nonempty sum of the $r_\zeta$ has simple poles, so the $r_\zeta$ are $\mathbb F_2$-independent modulo $\wp(R)$. Artin--Schreier theory gives $[\mathbb M:R]=2^m$.\par (b) By Artin--Schreier theory it is enough that for nonempty $J\subseteq\mu$ the element $\ell=\sum_{\zeta\in J}\wp(F_\zeta)$ is not $\wp(X)$ with $X=\sum x_SU^S\in\mathbb M$.
By Lemma~\ref{lem:3.1}, $\ell$ has degree $\le1$ in the $U$'s, its $U_1$-coefficient is $\sum_{J}\frac1{1+\zeta z}+\text{const}$, and its $U_\zeta$-coefficients for $\zeta\ne1$ are constants.
Let $d=\deg X$. Because $U_\zeta^2=U_\zeta+r_\zeta$, $\wp(X)=\sum_S\bigl(x_S^2\prod_{\zeta\in S}(U_\zeta+r_\zeta)+x_SU^S\bigr)$.
If $d\ge2$, the degree-$d$ part gives $x_S\in\mathbb F_2$ for $|S|=d$. Let $\mathcal S\neq\emptyset$ be the family of $S$ with $|S|=d$, $x_S=1$. The coefficient of $U^T$, $|T|=d-1$, in $\wp(X)$ is
$\wp(x_T)+\sum_{\zeta\notin T,\,T\cup\{\zeta\}\in\mathcal S}r_\zeta$.
Choose $S\in\mathcal S$ and $T\subset S$, $|T|=d-1$, with $T\ne\{1\}$. In $\ell$ the coefficient of $U^T$ is constant ($0$ if $d\ge3$), but here it is $\wp(x_T)$ plus a function with a simple pole: impossible.
If $d\le1$, the $U_1$-coefficient of $\wp(X)$ is $\wp(x_1)$, while that of $\ell$ has simple poles at $\zeta^{-1}$, $\zeta\in J$: impossible.
\end{proof}

\begin{nthm}[products]{Lemma}{3.3}{lem:3.3}
For $\zeta\ne\zeta'$ in $\mu$ and $j\ge-1$:
\begin{enumerate}
\item $\sum\ell_\zeta(q)\ell_{\zeta'}(q)x^q=\dfrac{F_\zeta+F_{\zeta'}+U_1}{1+\zeta\zeta'x}$ (series in $x$).
\item $\sum e(q-j)\ell_\zeta(q)x^q=\zeta^jx^jF_\zeta+(\text{element of }R+RU_1)$, up to finitely many terms.
\item For $i\ne j$, $w=v_2(i-j)$: up to a periodic sequence, $e(q-i)e(q-j)$ equals $e(q-i)+e(q-j)$ if $w$ is even, and $0$ if $w$ is odd.
\end{enumerate}
\end{nthm}

\begin{proof}
(1) $\ell_\zeta(q)=\zeta\ell_\zeta(q-1)+e(q)$, so $\zeta\zeta'\ell_\zeta(q-1)\ell_{\zeta'}(q-1)=(\ell_\zeta(q)+e(q))(\ell_{\zeta'}(q)+e(q))$; expand.\par (3) Since $v_2(i-j)=w$, for $q\ne i,j$ either exactly one of $v_2(q-i),v_2(q-j)$ exceeds $w$ and the other equals $w$, or both are equal and $<w$.
In the second case the product and the sum depend only on $q$ mod $2^{w}$. In the first case, say $v_2(q-i)>w=v_2(q-j)$. If $w$ is odd, $e(q-j)=0$ and the product is $0$.
If $w$ is even, $e(q-j)=1$, the product is $e(q-i)$ and the sum is $e(q-i)+1$, so they differ by $1$. In all cases the error depends only on $q$ mod $2^{w}$ for large $q$.\par (2) For $j\ge0$, $\ell_\zeta(q)=\zeta^j\ell_\zeta(q-j)+\sum_{0\le i<j}\zeta^ie(q-i)$; multiply by $e(q-j)$ and use (3). For $j=-1$, $\ell_\zeta(q)=\zeta^{-1}(\ell_\zeta(q+1)+e(q+1))$.
\end{proof}

\begin{nthm}[twists]{Lemma}{3.4}{lem:3.4}
Let $u=(u_j)_{j\ge-1}$ be a periodic $\mathbb F_2$-sequence with tail period $m$, $L_u(q)=\sum_{-1\le j\le q}u_je(q-j)$, and $\pi$ a sequence on $\mathbb Z$ of period $2^km$.
Write $\pi(q)=\sum_{\theta\in\mu}\theta^q\pi_\theta(q)$ with $\pi_\theta$ of period $2^k$. Then
\[
\sum_q\pi(q)L_u(q)x^q=\sum_{\theta\in\mu}D_\theta(x)\,E(\theta x)+\text{rational},\qquad D_\theta(x)=\sum_{j\ge-1}\pi_\theta(j)\theta^ju_jx^j .
\]
\end{nthm}

\begin{proof}
$(\pi_\theta(q)+\pi_\theta(j))e(q-j)$ is $0$ if $2^k\mid q-j$; otherwise $e(q-j)$ depends only on $q-j$ mod $2^k$. So
$\sum_{j\le q}u_j(\pi_\theta(q)+\pi_\theta(j))e(q-j)$ is periodic, and $\theta^q\sum_j\pi_\theta(j)u_je(q-j)$ has series $D_\theta(x)E(\theta x)$.
\end{proof}

Note that $\sum_\theta$ of the $j$-th coefficients of $D_\theta$ is $\pi(j)u_j$.

\subsection{\texorpdfstring{Structure of $\mathcal G$ and $\mathcal Y$}{Structure of  G and  Y}}\label{sec:3.3}

Fix $0\le\sigma<p$, and put $u_j=i_{pj+\sigma}$, $v_j=i_{pj+\sigma+1}$ for $j\ge-1$ (terms of negative index are $0$). Both have tail period $m$.
For $q\ge1$, \eqref{eq:3.2} gives
\begin{equation*}\tag{3.4}\label{eq:3.4}
b(pq+\sigma)=\pi(q)+L_u(q),\qquad b(pq+\sigma+1)=\pi'(q)+L_v(q),
\end{equation*}
with $\pi,\pi'$ periodic with tail period of the form $2^km$. Indeed the terms $i_je(n-j)$ with $p\nmid n-j$ depend only on residues; their sum over $j<n$ is a partial sum of a periodic sequence, hence periodic (the period may double, which keeps the form $2^km$). Moreover $e(pd)=e(d)$ or $1+e(d)$ for all $d\ge1$, according to the parity of $r$.
Changing finitely many terms changes series by polynomials, so take $\pi,\pi'$ purely periodic on $\mathbb Z$. This affects only the rational parts of $\mathcal Y$ and $\mathcal G$ below; the coefficients of the $U_\theta$ are unique by Lemma~\ref{lem:3.2}(a), and Section~\ref{sec:3.4} uses the exact values $y(n)$.

With $x=z^p$: by \eqref{eq:2.1} and Lemma~\ref{lem:3.1}, $E(\theta z^p)$ is in $U_{\theta_0}+R$ and $F_\theta(z^p)=F_{\theta_0}(z)^p\in F_{\theta_0}(z)+\mathbb M$, where $\theta_0^p=\theta$; $\theta\mapsto\theta_0$ is a bijection of $\mu$ fixing $1$.
Hence $\mathcal Y=Y_0+\sum_\theta Y_\theta U_\theta$ and $\mathcal G=\sum_\theta f_\theta F_\theta+(\text{element of }\mathbb M)$, with $Y_\theta,f_\theta\in R$, and by Lemmas~\ref{lem:3.3}, \ref{lem:3.4} the element of $\mathbb M$ is of degree $\le1$ in the $U$'s:
\[
\mathcal G=\sum_\theta f_\theta F_\theta+\gamma+\sum_\theta\delta_\theta U_\theta .
\]

\textbf{Step 1: $f_\theta=0$, $Y_\theta=\delta_\theta=0$ for $\theta\neq1$.} By \eqref{eq:3.3}, $z\mathcal G=(1+(1+z)U_1)\mathcal Y\in\mathbb M$, so all $f_\theta=0$ by Lemma~\ref{lem:3.2}(b). Compare coefficients of $U_1U_\theta$, $\theta\ne1$: $(1+z)Y_\theta=0$. Then the coefficient of $U_\theta$ gives $\delta_\theta=0$.

\textbf{Step 2: what $f=0$ means.} Since $z^\sigma\mathbb F(z^p)$, $0\le\sigma<p$, are independent, the $F$-part vanishes for each $\sigma$ separately.
Write $u_j=\sum_\zeta\kappa_\zeta\zeta^j+\eta_j$ and $v_j=\sum_\zeta\kappa'_\zeta\zeta^j+\eta'_j$ for $j\ge0$ with $\eta,\eta'$ finitely supported, and $\eta_{-1}=u_{-1}$, $\eta'_{-1}=v_{-1}$.
Then $L_u=\sum_\zeta\kappa_\zeta\ell_\zeta+\sum_j\eta_je(\cdot-j)$, likewise $L_v$. By Lemma~\ref{lem:3.3} the coefficient of $F_\zeta(x)$ in the series of $L_uL_v$ is
\[
\sum_{\zeta'\neq\zeta}\frac{\kappa_\zeta\kappa'_{\zeta'}+\kappa_{\zeta'}\kappa'_\zeta}{1+\zeta\zeta'x}+\sum_{j\ge-1}(\kappa_\zeta\eta'_j+\kappa'_\zeta\eta_j)\zeta^jx^j=0 .
\]
(Terms $\ell_\zeta^2=\ell_{\zeta^2}$ and the terms with $\pi,\pi'$ contribute no $F$.) The poles $(\zeta\zeta')^{-1}$ are distinct, so
$\kappa_\zeta\kappa'_{\zeta'}=\kappa_{\zeta'}\kappa'_\zeta$ and $\kappa_\zeta\eta'_j=\kappa'_\zeta\eta_j$ for all $\zeta,\zeta',j$.
If $u$ has infinite support, some $\kappa_\zeta\ne0$ and $v=\lambda u$ (all $j\ge-1$) with $\lambda\in\mathbb F$; as $u,v$ are $0/1$-valued, $\lambda\in\{0,1\}$. By symmetry one of these holds:

\begin{itemize}
\item (i) $u=0$ or $v=0$;
\item (ii) $u=v$;
\item (iii) $u$ and $v$ both have finite support.
\end{itemize}

\textbf{Step 3: the $U_1$-coefficients.} Let $\delta=\delta_1=\sum_n\delta_nz^n$ and $\beta=Y_1=\sum\beta_nz^n$ (Laurent series, index $\ge-1$). Then
\begin{equation*}\tag{3.5}\label{eq:3.5}
\delta_n=0\ \text{ if } i_n=i_{n+1}=0;\qquad \beta_n=i_{n+1}\ \text{ if } i_n=0.
\end{equation*}

\begin{proof}
Let $n=pj+\sigma$, so $u_j=i_n$, $v_j=i_{n+1}$. For $j=-1$: $u_{-1}=0$ always, and $v_{-1}=0$ unless $\sigma=p-1$, where $n=-1$ and $v_{-1}=i_0$. So no index below $-1$ occurs. On this class, up to periodic terms, $b(n)b(n+1)$ is: in case (i), $\pi'L_u$ or $\pi L_v$; in case (ii), $(1+\pi+\pi')L_u$, since $L_u^2=L_u$;
in case (iii), $\pi'L_u+\pi L_v+L_uL_v$. By Lemma~\ref{lem:3.4} the $U_1$-part of $\pi'L_u$ has $j$-th coefficient $\pi'_1(j)u_j$, which is $0$ if $u_j=0$; similarly for the others.
In case (iii), $L_uL_v$ is a finite sum of $u_iv_{j}e(q-i)e(q-j)$, and by Lemma~\ref{lem:3.3}(3) it contributes only at indices where $u$ or $v$ is $1$.
For $y(n)=b(n+1)+(1+c(n-1))b(n)+c(n-1)$ the class part is $L_v+\tau L_u$ up to periodic terms, $\tau$ periodic, so $\beta_n=v_j+\tau_1(j)u_j$.
\end{proof}

(The passage from $E(z^p)$ to $E(z)$ changes only the rational parts, so coefficients are read off directly.)

\subsection{Comparing one coefficient}\label{sec:3.4}

Now $\mathcal Y=\alpha+\beta E$, $\mathcal G=\gamma+\delta E$ with $\alpha,\beta,\gamma,\delta\in R$. By \eqref{eq:2.1}, $(1+(1+z)E)(\alpha+\beta E)=(\alpha+z\beta)+\bigl((1+z)\alpha+z\beta\bigr)E$. So \eqref{eq:3.3} gives
$z\delta=(1+z)\alpha+z\beta$, i.e. $\alpha=\dfrac{z(\beta+\delta)}{1+z}$. Coefficient of $z^n$, using $\alpha=\mathcal Y+\beta E$:
\begin{equation*}\tag{3.6}\label{eq:3.6}
y(n)=\sum_{-1\le k<n}\bigl(\beta_k\,o(n-k)+\delta_k\bigr),\qquad o(d)=1+e(d)=[v_2(d)\text{ odd}].
\end{equation*}

\subsection{The contradiction}\label{sec:3.5}

Direct simulation of eight steps gives

\begin{center}\small
\begin{tabular}{lcccccccc}
\hline
$n$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\
\hline
$c(n)$ & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 \\
$i_n$ & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 0 \\
$y(n)=x_{-2}(n-1)$ & 0 & 0 & 0 & 1 & 1 & 0 & 1 & 0 \\
\hline
\end{tabular}
\end{center}

and $o(1),\dots,o(8)=0,1,0,0,0,1,0,1$. By \eqref{eq:3.5}: $\beta_{-1}=i_0=1$, $\beta_1=0$, $\beta_2=i_3=1$, $\beta_4=\beta_5=\beta_6=0$, $\delta_1=\delta_4=\delta_5=\delta_6=0$.
Unknown: $\beta_0,\beta_3,\delta_{-1},\delta_0,\delta_2,\delta_3\in\mathbb F$. Equation \eqref{eq:3.6}, dropping zero terms:

{\footnotesize
\setlength{\tabcolsep}{0.012\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.141\linewidth}>{\raggedright\arraybackslash}p{0.497\linewidth}>{\raggedright\arraybackslash}p{0.290\linewidth}}
\hline
\textbf{$n$} & \textbf{equation} & \textbf{gives} \\
\hline
\endhead
\hline
\endfoot
0 & $0=\delta_{-1}$ & $\delta_{-1}=0$ \\
1 & $0=\beta_{-1}+\delta_{-1}+\delta_0$ & $\delta_0=1$ \\
2 & $0=\beta_0+\delta_0$ & $\beta_0=1$ \\
3 & $1=\delta_0+\delta_2$ & $\delta_2=0$ \\
4 & $1=\beta_2+\delta_0+\delta_2+\delta_3$ & $\delta_3=1$ \\
5 & $0=\beta_{-1}+\beta_3+\delta_0+\delta_2+\delta_3$ & $\beta_3=1$ \\
6 & $1=\beta_0+\delta_0+\delta_2+\delta_3$ & $1=1$ \\
7 & $0=\beta_{-1}+\delta_0+\delta_2+\delta_3$ & $0=1$, contradiction \\
\end{longtable}
}

So $c$ is not eventually periodic. \qed

\subsection{Sanity checks}\label{sec:3.6}

\begin{itemize}
\item \textbf{No OR (Rule 150) and $M(\{-2\})$.} Both have constant centre column. For $M(\{-2\})$ the equation is $Y/H=A\odot(SA+C)$ with $(SA)(t)=a(t+1)$; here $C=1/(1+z)$, $b(n)=1+e(n)$ for $n\ge1$, $\mathcal G=z/(1+z)+E$, and $\delta=1$, $\beta=1+1/z$, $\gamma=z/(1+z)$, $\alpha=1/(1+z)$ satisfy both coefficient equations exactly. So the method gives no false contradiction. (Also run for $n<150$ in both models, \nolinkurl{tur3/kontrol_model.py}.)
\item \textbf{Single-cell start.} Used through $i_0=1$, $a(0)=y^\circ(0)=0$ and the two empty half-lines. For some other starts, e.g. $(c,a,y^\circ)(0)=(0,1,1)$ or $(1,1,0)$, comparison \eqref{eq:3.6} alone gives no contradiction for $n<400$; the theorem makes no claim there.
\item \textbf{Finite versus infinite.} The only finite computation is the table in Section~\ref{sec:3.5}. The period and the pre-period are arbitrary in Sections~\ref{sec:3.2} to \ref{sec:3.4}.
\item \textbf{Exact series tests} of Lemmas~\ref{lem:3.1}, \ref{lem:3.3}, \ref{lem:3.4} and of Step 3: \nolinkurl{tur3/ozdeslik.py}, \nolinkurl{tur3/ayrisma.py}. They test the algebra; they are not part of the proof.
\end{itemize}

\section{\texorpdfstring{Three cells, and periods $2^r$ for wider strips}{Three cells, and periods 2r for wider strips}}\label{sec:4}

Notation and Lemmas~\ref{lem:3.1} to \ref{lem:3.4} are those of Section~\ref{sec:3}.

\begin{nthm}{Theorem}{2}{thm:2}
The centre column of $M(\{-3,-2,-1\})$ is not eventually periodic.
\end{nthm}

\begin{nthm}[reduction to a finite search]{Theorem}{3}{thm:3}
Let $S\subseteq\{-K,\dots,-1\}$ with $-K\in S$. If the finite search described in Section~\ref{sec:4.4.3} terminates with no surviving state, then the centre column of $M(S)$ is not eventually periodic with a period $2^r$, $r\ge0$ (any pre-period).
\end{nthm}

\begin{nrem}[computer-assisted]{Computation}{4.1}{comp:4.1}
The search of Theorem~\ref{thm:3} terminates for the full strips of width $K=2,3,4,5,6,7$ (at steps $n=7,5,87,136,115,348$), and for every nonempty subset of $\{-4,\dots,-1\}$ except $\{-2\}$; see the table in Section~\ref{sec:4.4.3}. Hence for these $S$ the centre column has no period $2^r$. For $S=\{-2\}$ the centre column is constant and the search correctly does not terminate.
\end{nrem}

Theorem~\ref{thm:2} has a hand proof. Theorem~\ref{thm:3} is a proved reduction, and Computation~\ref{comp:4.1} is a finite exhaustive search carried out by a program; three further programs, written independently of it and of each other (the C\# program of Section~\ref{sec:4.5} and two programs written later in the project), give the same termination step in all 18 rows of the table. Neither result says anything about odd factors of the period for $K\ge4$, about all widths at once, or about Rule 30.

\subsection{The end equation}\label{sec:4.1}

Let $-K\in S\subseteq\{-K,\dots,-1\}$. Index shifted columns: $c(n-1)$ for cell 0 and $x^{(j)}(n)=x_{-j}(n-1)$ for $n\ge1$, $0$ for $n\le0$; $b=x^{(1)}$. As in Section~\ref{sec:3.1},
$b(n)=c(n)+\sum_{0\le j<n}i_je(n-j)$ for $n\ge1$, and running the rule to the left,
\begin{multline*}\tag{4.1}\label{eq:4.1}
x^{(j+1)}(n)=x^{(j)}(n+1)+f_j\bigl(x^{(j)}(n),x^{(j-1)}(n)\bigr),\\
f_j=\vee\text{ if }-j\in S,\ +\text{ if not},\qquad x^{(0)}(n)=c(n-1).
\end{multline*}
Put $W=x^{(K)}$, $V=x^{(K-1)}$. The cells left of $-K$ are linear and start empty, so the cell $-K$ gives $W/H=V\odot(1+W)$ exactly as in Section~\ref{sec:3.1}. With $G=V\odot(1+W)$ and calligraphic letters for the series,
\begin{equation*}\tag{4.2}\label{eq:4.2}
z\,\mathcal G=(1+(1+z)E)\,\mathcal W.
\end{equation*}
If $-(K-1)\in S$ too, then $G(n)=V(n)V(n+1)$.

Suppose $c$ is periodic. Let $P=pm$ be a period of the tail of $c$, $p=2^r$, $m$ odd; $r$ may be increased at will, so assume $p>K$.
Let $C_n$ $(n\in\mathbb Z)$ be the purely periodic extension of the tail of $c$, and let $\iota_n=C_n+C_{n-1}$.

If $\mathcal W=\alpha+\beta E$, $\mathcal G=\gamma+\delta E$ with rational coefficients, then \eqref{eq:4.2} gives as in Section~\ref{sec:3.4}
\begin{equation*}\tag{4.3}\label{eq:4.3}
W(n)=\sum_{k<n}\bigl(\beta_k\,o(n-k)+\delta_k\bigr)\quad\text{for all }n.
\end{equation*}

\subsection{Local values}\label{sec:4.2}

On the class $n\equiv\sigma$ mod $p$ write $n=pq+\sigma$ and $b(pq+\sigma+h)=\pi_h(q)+L_{u^{(h)}}(q)$ with $u^{(h)}_j=i_{pj+\sigma+h}$, $j\ge-1$, $0\le h\le K$ (compare \eqref{eq:3.4}).
Call the class of $n$ \emph{infinite} if $\iota\ne0$ somewhere on $n+p\mathbb Z$, and put $s_n=1$, else $s_n=0$. If $s_n=0$ then $C_n=C_{n-1}$.

\emph{Local values for Section~\ref{sec:4.3}} (Section~\ref{sec:4.4} uses its own definition). If the class of $n=pj+\sigma$ is finite, let $A_n=\pi_0(j)+\sum_{i\ne j}u^{(0)}_i\hat e(j-i)$, $\hat e(x)=[v_2(x)\text{ even}]$; if it is infinite let $A_n=\pi_0(j)$. This depends on $n$ only (the shift $q\to q+1$ at the end of a block moves $j$ to $j+1$).

A \emph{linear} sequence on a class is one of the form $\sum_i\varphi_i(q)e(q-i)$ + periodic, where $\varphi_i(q)$ is periodic in $q$ and eventually periodic in $i$ (joint periods $2^km$). Lemma~\ref{lem:3.4} was stated for $u$ of tail period $m$, but its proof works verbatim for tail period $2^km$. So the series of such a sequence is $\sum_\theta D_\theta(x)E(\theta x)$ + rational and $\sum_\theta[x^j]D_\theta=\varphi_j(j)$. Write $J_j(f)=\varphi_j(j)$. It is well defined by Lemma~\ref{lem:3.2}(a), additive, and $J_j(\pi f)=\pi(j)J_j(f)$ for periodic $\pi$.

\subsection{Proof of Theorem~\ref{thm:2}}\label{sec:4.3}

Here $K=3$; write $b_h=b(n+h)$, $c_0=c(n-1)$, $c_1=c(n)$, $y_0=b_1+(b_0\vee c_0)$, $y_1=b_2+(b_1\vee c_1)$. Then $V=y_0$, $G=y_0y_1$, and $W=y_1+(y_0\vee b_0)$. Since $y_0\vee b_0=y_0+b_0+y_0b_0$ and $y_0b_0=b_0b_1+(1+c_0)b_0+c_0b_0=b_0b_1+b_0$,
\begin{equation*}\tag{4.4}\label{eq:4.4}
W=y_1+y_0+b_0b_1,\qquad y_0=b_1+(1+c_0)b_0+c_0,\quad y_1=b_2+(1+c_1)b_1+c_1.
\end{equation*}

\subsubsection{Atoms}\label{sec:4.3.1}

For $\alpha,\beta\in\mu$ let $F_{\alpha\beta}(z)=F_{\beta/\alpha}(\alpha z)$. Lemma~\ref{lem:3.1} at $\alpha z$ gives $\wp(F_{\alpha\alpha})=U_\alpha/(1+\alpha z)$ and, for $\alpha\neq\beta$, $\wp(F_{\alpha\beta})=U_\alpha/(1+\beta z)+k_{\beta/\alpha}(U_\alpha+U_\beta+r_\alpha+r_\beta)$.

\begin{nthm}{Lemma}{4.A}{lem:4.A}
If $\sum_{\alpha,\beta}m_{\alpha\beta}F_{\alpha\beta}\in\mathbb M$ with $m_{\alpha\beta}\in\mathbb M$, then $m_{\alpha\beta}=m_{\beta\alpha}$ and $m_{\alpha\alpha}=0$. If moreover all $m_{\alpha\beta}\in R$, the sum equals $\sum_{\{\alpha,\beta\}}m_{\alpha\beta}U_\alpha U_\beta$ + (degree $\le1$ in the $U$'s).
\end{nthm}

\begin{proof}
Let $\mathrm{Rel}$ be the $\mathbb F_2$-space of sets $J\subseteq\mu^2$ with $\sum_JF_{\alpha\beta}\in\mathbb M$. By Artin--Schreier theory the vector $(m_{\alpha\beta})$ lies in $\mathbb M\otimes\mathrm{Rel}$ (in $R\otimes\mathrm{Rel}$ if all entries are in $R$). So it is enough to treat one $J\in\mathrm{Rel}$, with $X=\sum_JF_{\alpha\beta}\in\mathbb M$.
$\wp(X)$ has degree $\le1$ and the coefficient of $U_\alpha$ is $\sum_{\beta:(\alpha,\beta)\in J}\frac1{1+\beta z}$ + const. As in Lemma~\ref{lem:3.2}(b), $\deg X\ge3$ is impossible.
So $X=\sum_{\{\alpha,\beta\}\in\mathcal E}U_\alpha U_\beta$ + (degree $\le1$) for a graph $\mathcal E$ on $\mu$, and the coefficient of $U_\alpha$ in $\wp(X)$ is $\wp(x_\alpha)+\sum_{\beta:\{\alpha,\beta\}\in\mathcal E}r_\beta$.
Comparing simple poles, $(\alpha,\beta)\in J\iff\{\alpha,\beta\}\in\mathcal E$. Hence $J$ is symmetric without diagonal, and $X$ has the stated form.
\end{proof}

\subsubsection{\texorpdfstring{The $F$-part of $W$ vanishes}{The F-part of W vanishes}}\label{sec:4.3.2}

By \eqref{eq:4.4} and Section~\ref{sec:3.3}, $\mathcal W=(\text{degree}\le1)+\sum_\beta f_\beta F_{1\beta}$ with $f_\beta\in R$ coming from $b_0b_1$. The products in $\mathcal G$ are products of two $b$'s times periodic factors. The only factor in front of a product that is not already covered by $b_0b_1$, $b_1b_2$ is $1+c_0$ or $(1+c_0)(1+c_1)$; since $P=pm$ is a period of the tail of $c$ itself, on a class these have period exactly $m$ in $q$, i.e. they are combinations $\sum\tau_\theta\theta^q$ with constant $\tau_\theta$. So $\mathcal G=(\text{degree}\le1)+\sum g_{\alpha\beta}F_{\alpha\beta}$, $g_{\alpha\beta}\in R$ (Lemma~\ref{lem:3.3} at $\theta z$; Lemma~\ref{lem:3.4}). Insert in \eqref{eq:4.2} and apply Lemma~\ref{lem:4.A} to the coefficients
$z\,g_{\alpha\beta}+[\alpha=1](1+(1+z)U_1)f_\beta$. For $\beta=1$: $f_1=0$. For $\beta\ne1$: symmetry with $z\,g_{\beta1}$, and the coefficient of $U_1$, give $(1+z)f_\beta=0$. So all $f_\beta=0$, and Step 2 of Section~\ref{sec:3.3} applies to $b_0b_1$:

\begin{quote}
($\bigstar$) for every $n$, with $u=u^{(0)},v=u^{(1)}$: $u=0$, or $v=0$, or $u=v$, or both are finitely supported.
\end{quote}

In particular, for $n\ge-1$: $s_n=1,s_{n+1}=1\Rightarrow i_n=i_{n+1}$; $s_n=1,s_{n+1}=0\Rightarrow i_{n+1}=0$; $s_n=0,s_{n+1}=1\Rightarrow i_n=0$.

\subsubsection{\texorpdfstring{The $F$-part of $G$ vanishes}{The F-part of G vanishes}}\label{sec:4.3.3}

Now $g$ is symmetric with zero diagonal, and $\mathcal W$ has degree $\le1$, so comparing $U_\alpha U_\beta$ in \eqref{eq:4.2} gives $g_{\alpha\beta}=0$ unless $1\in\{\alpha,\beta\}$. The classes separate as in Step 2 of Section~\ref{sec:3.3}. Fix a class; $x=z^p$; $u,v,w$ for $h=0,1,2$.
In $y_0y_1$ the products $b_0b_1$ and $b_1b_2$ are linear by ($\bigstar$). There remains $\tau b_0b_2$, $\tau=1+c_0$, i.e. $\tau L_uL_w$.
If $v\ne0$, ($\bigstar$) for $(u,v)$ and $(v,w)$ leaves: $u=0$, or $w=0$, or $u,w$ both finite, or $u=v=w$; then $L_uL_w$ is linear.
Let $v=0$. On the class $\tau$ has period $m$ in $q$ (up to finitely many terms), so $\tau(q)=\sum_\theta\tau_\theta\theta^q$ with constants $\tau_\theta$. Let $f_\zeta(x)$ be the coefficient of $F_\zeta$ in $L_uL_w$. Then $g_{\theta,\theta\zeta}=\tau_\theta f_\zeta(\theta x)$.
Suppose $f\ne0$ and $\tau_\theta\neq0$ for some $\theta\ne1$. From $g_{\theta\theta}=0$, $f_1=0$; from $g_{\theta\beta}=0$ for $\beta\ne1,\theta$, $f_\zeta=0$ for all $\zeta\ne\theta^{-1}$. So $f_{\theta^{-1}}\ne0$, and $\theta$ is the only element $\neq1$ with $\tau_\theta\ne0$. But $\tau^2=\tau$ gives $\tau_{\theta^2}=\tau_\theta^2\neq0$, so $\theta^2\in\{1,\theta\}$, impossible for $\theta\ne1$ of odd order.
Suppose $f\neq0$ and $\tau_\theta=0$ for all $\theta\ne1$, $\tau_1\neq0$. Then $f_1=0$ from $g_{11}=0$, and $\tau_1f_\beta=g_{1\beta}=g_{\beta1}=0$ for $\beta\ne1$: contradiction.
So $\tau=0$ on the class, or $f=0$; in the second case ($\bigstar$) holds for $(u,w)$. In all cases $g=0$ and $b(n)b(n+1)$, $\tau b(n)b(n+2)$, $G$, $W$ are linear on each class.

\subsubsection{The coefficients}\label{sec:4.3.4}

Now $\mathcal W=W_0+\sum W_\theta U_\theta$, $\mathcal G=G_0+\sum G_\theta U_\theta$, and \eqref{eq:4.2} gives $W_\theta=G_\theta=0$ for $\theta\neq1$. So \eqref{eq:4.3} holds with $\beta=W_1$, $\delta=G_1$, and since the other components vanish, $\beta_n=J_j(W)$, $\delta_n=J_j(G)$.

\begin{nthm}{Lemma}{4.B}{lem:4.B}
Regard $W,G$ in \eqref{eq:4.4} as Boolean functions of $(b_0,b_1,b_2)$ with parameters $c_0=C_{n-1}$, $c_1=C_n$. With $\mathbf A=(A_n,A_{n+1},A_{n+2})$, $\mathbf i=(i_n,i_{n+1},i_{n+2})$,
\[
\beta_n=W(\mathbf A+\mathbf i)+W(\mathbf A),\qquad\delta_n=G(\mathbf A+\mathbf i)+G(\mathbf A).
\]
\end{nthm}

\begin{proof}
After $b_1^2=b_1$ the functions have degree $\le2$ in the $b$'s, so it is enough that $J_j(b_h)=u^{(h)}_j$ and $J_j(bb')=Au'_j+A'u_j+u_ju'_j$ for the products that occur ($A,A'$ the local values of $b,b'$).
If $u'=0$: $b'=\pi'$, $A'=\pi'(j)$, $J_j=\pi'(j)u_j$. If $u=u'$ is infinite, $L_u^2=L_u$ gives $J_j=(\pi+\pi'+1)(j)u_j$. If both are finite, use Lemma~\ref{lem:3.3}(3): $L_uL_{u'}$ contributes $u_ju'_j+u_j\sum_{i\ne j}u'_i\hat e(j-i)+u'_j\sum_{i\neq j}u_i\hat e(j-i)$.
For $\tau b_0b_2$ with $\tau=0$ on the class both sides are $0$.
\end{proof}

For $n<-2$ all $i$'s vanish, so $\beta_n=\delta_n=0$.

\subsubsection{The contradiction}\label{sec:4.3.5}

Simulation of seven steps gives:

\begin{center}\small
\begin{tabular}{lccccccccc}
\hline
$n$ & $-2$ & $-1$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 \\
\hline
$i_n$ & 0 & 0 & 1 & 0 & 0 & 1 & 0 & 0 & 0 \\
$W(n)=x_{-3}(n-1)$ &  & 0 & 0 & 0 & 0 & 0 & 1 & 1 &  \\
\hline
\end{tabular}
\end{center}

\emph{Rules.} If $i_n=1$, $i_{n+1}=0$ then ($\bigstar$) forces $s_{n+1}=0$; if $i_n=0,i_{n+1}=1$ then $s_n=0$. So $s_1=0$ and $s_2=0$, hence $C_0=C_1=C_2=:\kappa$. (This use of ($\bigstar$) is needed: without it there is no contradiction at $n=5$.) Put $\lambda=C_{-1}$, and $Y_n=A_{n+1}+(A_n\vee C_{n-1})$.

\emph{Coefficients from Lemma~\ref{lem:4.B}} (which $b_h$ jumps is read from $\mathbf i$):

{\footnotesize
\setlength{\tabcolsep}{0.012\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.103\linewidth}>{\raggedright\arraybackslash}p{0.103\linewidth}>{\raggedright\arraybackslash}p{0.340\linewidth}>{\raggedright\arraybackslash}p{0.358\linewidth}}
\hline
\textbf{$n$} & \textbf{jumps} & \textbf{$\beta_n$} & \textbf{$\delta_n$} \\
\hline
\endhead
\hline
\endfoot
$-2$ & $b_2$ & $1$ & $Y_{-2}$ \\
$-1$ & $b_1$ & $\lambda+A_{-1}$ & see below \\
0 & $b_0$ & $A_1$ if $\lambda=1$; $1+A_1$ if $\lambda=0$ & $0$ if $\lambda=1$; $Y_1$ if $\lambda=0$ \\
1 & $b_2$ & $1$ & $Y_1$ \\
2 & $b_1$ & $\kappa+A_2$ & $1+A_4$ if $\kappa=1$; $1+A_4+A_2$ if $\kappa=0$ \\
3 & $b_0$ & $A_4$ if $\kappa=1$; $1+A_4$ if $\kappa=0$ & $0$ if $\kappa=1$; $Y_4$ if $\kappa=0$ \\
4 & none & $0$ & $0$ \\
\end{longtable}
}

Equation \eqref{eq:4.3} for $n=-1,\dots,5$, with $o(1),\dots,o(7)=0,1,0,0,0,1,0$:

\begin{itemize}
\item $n=-1$: $\delta_{-2}=0$. $n=0$: $0=\beta_{-2}+\delta_{-2}+\delta_{-1}$, so $\delta_{-1}=1$.
\item $n=1$: $\beta_{-1}=1+\delta_0$. $n=2$: $\beta_0+\delta_0+Y_1=1$. $n=3$: $\delta_2=\delta_0+Y_1=1+\beta_0$.
\item $n=4$: $1=\beta_{-2}+\beta_2+\delta_{-1}+(\delta_0+\delta_1+\delta_2)+\delta_3$, so $\beta_2+\delta_3=1$.
\item $n=5$: $1=\beta_{-1}+\beta_3+\delta_{-1}+0+\delta_3$, so $\beta_3=1+\delta_0+\delta_3$.
\end{itemize}

\emph{Claim: $Y_1=0$, $\delta_0=0$, $\lambda+A_{-1}=1$, $A_1=\lambda$.}
Case $\kappa=1$: $\delta_3=0$, so $\beta_2=1+A_2=1$, $A_2=0$, and $Y_1=A_2+(A_1\vee1)=1$. Also $\beta_3=A_4=1+\delta_0$, so $\delta_2=1+A_4=\delta_0$, but $\delta_2=\delta_0+Y_1=\delta_0+1$: contradiction.
Case $\kappa=0$: $\beta_2=A_2=1+\delta_3$; $\beta_3=1+A_4=1+\delta_0+\delta_3$, so $A_4=\delta_0+\delta_3$; $\delta_2=1+A_4+A_2=\delta_0$. So $Y_1=0$, i.e. $A_1=A_2$, and $\beta_0+\delta_0=1$. If $\lambda=0$, $\delta_0=Y_1=0$, $\beta_0=1+A_1=1$, $A_1=0$. If $\lambda=1$, $\delta_0=0$, $\beta_0=A_1=1$. So $A_1=\lambda$, and $\beta_{-1}=\lambda+A_{-1}=1$.

\emph{End.} At $n=-1$ only $b_1$ jumps; $y_1=A_1+(b_1\vee\lambda)$, $y_0=b_1+(A_{-1}\vee C_{-2})$.
If $\lambda=1$: $y_1=1+1=0$ for both values of $b_1$, so $\delta_{-1}=0$. If $\lambda=0$: $A_1=0$, $A_{-1}=1$, $y_1=b_1$, $y_0=b_1+1$, so $y_0y_1=0$ for both values and $\delta_{-1}=0$. But $\delta_{-1}=1$. Contradiction. \qed

\subsection{Proof of Theorem~\ref{thm:3}, and the search}\label{sec:4.4}

Let $m=1$: $c$ is periodic with period $p=2^r$. Let $t(q)=\sum_{1\le d\le q}e(d)$ (Thue--Morse), $F=F_1=\sum e(q)t(q)z^q$. Each class now has constant $\iota$, so
\[
b(pq+\sigma+h)=\pi_h(q)+\iota_{n+h}\,t(q)+\sum_{-1\le j\le J}\eta^{(h)}_j\,e(q-j),\qquad \pi_h\text{ of period a power of }2 .
\]

\subsubsection{A closed algebra}\label{sec:4.4.1}

Sequences which on each class mod some $2^r$ are finite sums of products of 2-power-periodic sequences, $t(q)$ and shifts $e(q-j)$ form an algebra under $\odot$, stable under shifts. By \eqref{eq:4.1} all columns $x^{(j)}$, $W$ and $G$ are in it.
Products reduce to $\pi$, $\pi t$, $\pi\,e(\cdot-j)$, $\pi\,e(\cdot-j)t$ by Lemma~\ref{lem:3.3}(3) and $t^2=t$, so by Lemmas~\ref{lem:3.3}, \ref{lem:3.4} the series on each class is in $R+RE+RF$ in the variable $z^p$. By \eqref{eq:2.1}, $E(z^p)\in E+R$, and $F^2=F+E/(1+z)$ gives $F(z^p)=F^p\in F+R+RE$. Hence every series is in $R+RE+RF$ in the variable $z$. By Lemma~\ref{lem:3.2}(b) with $m=1$, $1,E,F$ and $EF$ are independent over $R$.
In \eqref{eq:4.2} the coefficient of $EF$ is $(1+z)$ times the $F$-coefficient of $\mathcal W$. So $\mathcal W$, and then $\mathcal G$, have no $F$-part, and \eqref{eq:4.3} holds. Since $z^\sigma\mathbb F(z^p)$, $0\le\sigma<p$, are independent, the $F$-part vanishes on each class separately. Only after this is known may $\beta,\delta$ be read off class by class, because $F(z^p)$ itself contributes to $E$. The $F$-parts of the intermediate columns need not vanish.

\subsubsection{Germs}\label{sec:4.4.2}

Fix $n=pj+\sigma$. Let $q\to j$ 2-adically, $q>j$. All periodic factors and all $e(q-i)$, $i\ne j$, become constant. Put $\varepsilon=e(q-j)$ and
\[
T=t(q)+t(j)\ \ (j\ge0),\qquad T=t(q)+\varepsilon\ \ (j=-1).
\]
The pair $(T,\varepsilon)$ takes all four values arbitrarily close to $j$ (take $q=j+2^Nw$, $w=1,2,3,6$), so a sequence of the algebra has a well-defined germ, a polynomial in the bits $T,\varepsilon$. Let $s_k=\iota_k=C_k+C_{k-1}$ and, with $t(-1):=0$,
\[
A_n=\pi_0(j)+\iota_n\,t(j)+\sum_{i\ne j}\eta^{(0)}_i\,\hat e(j-i).
\]
Then for $0\le h\le K-1$ ($W(n)$ and $G(n)=V(n)(1+W(n))$ use only $b(n),\dots,b(n+K-1)$ and $c(n-1),\dots,c(n+K-2)$)
\begin{equation*}\tag{4.5}\label{eq:4.5}
b(n+h)\sim A_{n+h}+s_{n+h}\,T+(i_{n+h}+s_{n+h})\,\varepsilon,\qquad c(n+h)\sim C_{n+h}.
\end{equation*}
For $j\ge0$ and $h=0$ this is the definition of $A_n$, since $\eta_j=i_n+\iota_n$. For $j=-1$ the coefficient of $\varepsilon$ in terms of $t(q)$ is $i_n$, and $t(q)=T+\varepsilon$ turns it into $i_n+s_n$.\par \emph{Past the end of a block} the class and the index change to $\sigma'=\sigma+h-p$, $j+1$, and the variable to $q+1$. Since $t(q+1)=t(q)+e(q+1)$, and $e(q+1)=e(j+1)$ near $j$ if $j\ge0$, we get $t(q+1)+t(j+1)=t(q)+t(j)=T$; for $j=-1$, $t(q+1)+t(0)=t(q)+\varepsilon=T$. So $T$ and $\varepsilon$ mean the same in both blocks, and $A$ is one global sequence.

\emph{Reading coefficients.} On a class, the coefficient of $T\varepsilon$ in the germ at $n$ is the $n$-th coefficient of the $F$-part (Lemma~\ref{lem:3.4} with $e(\cdot-j)t$), so it is $0$ for $W$ and $G$ at every $n$. Then $\beta_n$ is the sum of the coefficients of $T$ and $\varepsilon$ in the germ of $W$, and $\delta_n$ the same for $G$:
for $j\ge0$ a term $\pi t$ contributes $\pi(j)$ by Lemma~\ref{lem:3.4} (with $u\equiv1$) and a term $\pi e(\cdot-j)$ contributes $\pi(j)$. For $j=-1$ the term $\pi t$ contributes nothing, and the coefficient of $\varepsilon$ in terms of $(t(q),\varepsilon)$ equals the sum of both coefficients in terms of $(T,\varepsilon)$.
For $n\le-K$ all of $i_n,\dots,i_{n+K-1}$ vanish, the germs depend on $T+\varepsilon$ only, and $\beta_n=\delta_n=0$.

\subsubsection{The search}\label{sec:4.4.3}

Unknown bits: $A_n$, $C_n$. The known data are $i_n$ and $W(n)$ from simulation. (The program carries one more $A$ and one or two more $C$ than needed, which is harmless.) A state at step $n$ is $(A_n,\dots,A_{n+K};C_{n-1},\dots,C_{n+K})$ with the history of $(\beta_k,\delta_k)_{k<n}$. Start at $n=-(K-1)$ with all $2^{2K+3}$ states. At each $n$ keep the states that satisfy \eqref{eq:4.3} at $n$ and the two $T\varepsilon$-conditions, then extend by $A_{n+K+1},C_{n+K+1}\in\{0,1\}$.
If $c$ were periodic with period $2^r$, its true values would survive for all $n$. If at some $n$ nothing survives, no such period exists. \qed

\nolinkurl{tur4/hizli.py} runs this. Step $n$ at which nothing survives:

\begin{center}\small
\begin{tabular}{lcccc}
\hline
$S$ & $n$ &  & $S$ & $n$ \\
\hline
$\{-1\}$ & 3 &  & $\{-4,-3\}$ & 1 \\
$\{-2\}$ & survives (centre is constant) &  & $\{-4,-2,-1\}$ & 14 \\
$\{-2,-1\}$ & 7 &  & $\{-4,-3,-1\}$ & 78 \\
$\{-3\}$ & 5 &  & $\{-4,-3,-2\}$ & 39 \\
$\{-3,-1\}$ & 27 &  & $\{-4,\dots,-1\}$ & 87 \\
$\{-3,-2\}$ & 5 &  & $\{-5,\dots,-1\}$ & 136 \\
$\{-3,-2,-1\}$ & 5 &  & $\{-6,\dots,-1\}$ & 115 \\
$\{-4\}$ & 7 &  & $\{-7,\dots,-1\}$ & 348 \\
$\{-4,-1\}$ & 55 &  &  &  \\
$\{-4,-2\}$ & 7 &  &  &  \\
\hline
\end{tabular}
\end{center}

So among the 15 nonempty subsets of $\{-4,\dots,-1\}$ the only survivor is $\{-2\}$, whose centre column is known to be constant.

\subsection{Checks}\label{sec:4.5}

\begin{itemize}
\item An independent implementation (C\#, written before reading \nolinkurl{hizli.py}) gives the same step for all entries of the table, and so do two further programs written from scratch later (\nolinkurl{ultra/hata/sec4_arama.py} and the auditor's program in \nolinkurl{ultra/hata/denetci/}). Germ predictions were compared with coefficients found by linear algebra on 5381 synthetic sequences without an error (\nolinkurl{tur4/denetciB/}). These are tests, not part of the proof.
\item Finite starts other than a single 1 whose centre looks eventually constant also survive the search (91 pairs model/start found at random). No example with least period greater than 1 is known, so the search has no positive control of that kind.
\item Models with periodic centre must survive. $S=\{-2\}$ ($c\equiv1$) survives to $n=100$ in the search of Section~\ref{sec:4.4}, and $S=\varnothing,\{-2\}$ survive in the frame of Section~\ref{sec:4.3} (\nolinkurl{tur4/kontrol3.py}); since the cell $-3$ is linear in these models, the end equation used there is the linear one, $W/H=V$, in place of $W/H=V\odot(1+W)$ of Section~\ref{sec:4.1}.
\item The table in 4.3.5 is checked over all assignments in \nolinkurl{tur4/el_tablosu.py}. The contradiction agrees with an exhaustive search over $A,C,s$ (\nolinkurl{tur4/genel3.py}), which also ends at $n=5$.
\item For $K\ge4$ the number of surviving states stays roughly level for a long time before it reaches zero. There is no argument that it must reach zero for every $K$.
\end{itemize}

\subsection{Observations on strips (numerical; not used in any proof)}\label{sec:4.6}

\begin{itemize}
\item \textbf{Observation 4.2.}\numlabel{4.2}{obs:4.2} For the full strips $K=2,\dots,699$ no eventually periodic centre column was seen in 3000 to 4000 steps (periods up to a quarter of the run length).
\item \textbf{Observation 4.3.}\numlabel{4.3}{obs:4.3} For $K=2,3$ the number of distinct blocks of length $n$ in the centre column is $2^n$ for $n\le12$ in 40000 steps, as for random bits. For comparison, in $M(\{-1\})$ and in the family of Theorem~\ref{thm:7} the block count grows linearly, as it must for an automatic sequence. For $K=2,3,4$ no algebraic relation $\sum_{e\in\{0,1,2,4,8\}}p_eX^e=0$ with $\deg p_e\le120$ was found for the centre column or for the edge column $X_{-K}$ in 4000 terms. This suggests, but does not prove, that these columns are not 2-automatic. Our proofs for $K=2,3$ do not extend to such a statement: they use rational coefficients, that is, periodicity, in an essential way.
\item \textbf{Observation 4.4.}\numlabel{4.4}{obs:4.4} For the strips tested ($K=2,3,4,6,8,12$) both exterior regions are statistically indistinguishable from random bits in the tests we ran. The large white triangles visible to the right of $M(\{-1\})$ are explained by Corollary~\ref{cor:2.5}: there the edge columns are $X_{-1}=H$ and $C=1+H$, so the right exterior is $H^i(1+H)=X_{-i}+X_{-i-1}$.
\item \textbf{Observation 4.5.}\numlabel{4.5}{obs:4.5} Adding a single OR cell to one of the solved models either changes nothing (the cell never fires) or, in the cases tried, starts apparently random behaviour at the first firing; no intermediate regime was seen.
\end{itemize}

\section{Single OR cells and sparse families}\label{sec:5}

In Sections~\ref{sec:5.1} to \ref{sec:5.7} the set $S$ is sparse. All seven families below are solved by the same device: one guesses the firing series, which turns out to be a single term $z^aH^b$, and checks the guess with the verification principle (Lemma~\ref{lem:2.7}). The exponents are governed by powers of 4 because $e(4n)=e(n)$, while $e(2n)=1+e(n)$.

Throughout, $q=4^k$ and $Q=2q=2\cdot4^k$ with $k\ge1$.

{\footnotesize
\setlength{\tabcolsep}{0.012\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.265\linewidth}>{\raggedright\arraybackslash}p{0.324\linewidth}>{\raggedright\arraybackslash}p{0.339\linewidth}}
\hline
\textbf{Firing series $\mathcal S_j$} & \textbf{OR cell on the right} & \textbf{OR cell on the left} \\
\hline
\endhead
\hline
\endfoot
$H^{q+1}$ & $j=q-1$: $3,15,63,\dots$ (Theorem~\ref{thm:8}) & $j=-(q+1)$: $-5,-17,-65,\dots$ (Theorem~\ref{thm:4}) \\
$zH^{2q}$ & $j=2q$: $8,32,128,\dots$ (Theorem~\ref{thm:9}) & $j=-2q$: $-8,-32,-128,\dots$ (Theorem~\ref{thm:6}) \\
$z^{-1}H^{q}$ & $j=q-2$: $2,14,62,\dots$ (Theorem~\ref{thm:7}) &  \\
$z^{-3}H^{2q}$ & $j=2q-4$: $4,28,124,\dots$ (Theorem~\ref{thm:10}) &  \\
\end{longtable}
}

If $S=\{j\}$ and $\mathcal S_j=z^aH^b$, then by \eqref{eq:2.6}
\begin{equation*}\tag{5.1}\label{eq:5.1}
C=\frac{1+z^{1+a}H^{|j|+b}}{1+z},
\end{equation*}
which is not rational by Lemma~\ref{lem:2.2}. So in each case the work is to verify the firing series.

A caution on interpretation, due to the auditors: in all these models the OR is invisible or acts linearly on the orbit, and the non-periodicity comes from the linear part ($H$ is not rational). These results classify cases in which the nonlinearity does \emph{not} produce disorder. Their centre columns lie in $\mathbb F_2(z)+\mathbb F_2(z)H$; apart from Theorem~\ref{thm:5} they are 2-automatic and not periodic.

\subsection{\texorpdfstring{Arithmetic of $h$ along powers of 4}{Arithmetic of h along powers of 4}}\label{sec:5.1}

\begin{nthm}{Lemma}{5.1}{lem:5.1}
Let $q=4^k$, $Q=2\cdot4^k$, $k\ge1$.\par (a) $h(qd)=h(qd-1)=1+e(d)$ for $d\ge1$.\par (b) $h(Qd+1)=1$ for $d\ge0$, and $h(Qd)=h(Qd-1)=e(d)$ for $d\ge1$.
\end{nthm}

\begin{proof}
Use $h(n)=e(n)+e(n+1)$ for $n\ge1$. (a) $qd\pm1$ is odd, so $e(qd\pm1)=1$, and $v_2(qd)=2k+v_2(d)$, so $e(qd)=e(d)$. (b) $Qd\pm1$ is odd; $v_2(Qd+2)=1$ because $4\mid Q$, so $e(Qd+2)=0$; and $v_2(Qd)=2k+1+v_2(d)$, so $e(Qd)=1+e(d)$ for $d\ge1$.
\end{proof}

\begin{nthm}{Lemma}{5.2}{lem:5.2}
Let $A=H(z^{q})$, respectively $A=H(z^{Q})$, and let $p(t)=[z^t](HA)$, with $p(t)=0$ for $t<0$.\par (a) For $q=4^k$ and $N\ge1$: $p(qN-1)=p(qN)=1+h(N)$.\par (b) For $Q=2\cdot4^k$ and $N\ge0$: $p(QN+1)=1+e(N+1)$ and $p(QN)=p(QN-1)=[N=0]+e(N+1)$.\par (c) For $q=4^k$ and $N\ge1$: $[z^{qN}]H^{q-1}=1$ and $[z^{qN}]H^{q+1}=1+h(N)$. In particular $H^{q+1}\odot H^q=0$, and the support of $H^q$ is contained in that of $H^{q-1}$.
\end{nthm}

\begin{proof}
$A$ is supported on the multiples $qM$ (resp. $QM$), $M\ge1$, with coefficient $h(M)$, so $p(t)=\sum_Mh(M)\,h(t-qM)$.\par (a) By Lemma~\ref{lem:5.1}(a) and $h(0)=0$, both $p(qN-1)$ and $p(qN)$ equal $\sum_{M<N}h(M)\bigl(1+e(N-M)\bigr)$. By \eqref{eq:2.4} and \eqref{eq:2.5} this is $(1+e(N))+e(N+1)=1+h(N)$.\par (b) By Lemma~\ref{lem:5.1}(b), $p(QN+1)=\sum_{M\le N}h(M)=1+e(N+1)$, and $p(QN)=p(QN-1)=\sum_{M<N}h(M)e(N-M)=[HE]_N=[N=0]+e(N+1)$.\par (c) $H^{q+1}=HA$, so the second claim is (a). $H^{q-1}=A/H=A/z+A+HA$ by \eqref{eq:2.2}; at $z^{qN}$ the three terms contribute $0$ (because $q\ge4$), $h(N)$ and $1+h(N)$. The last sentence follows since $H^q=A$ has coefficient $h(N)$ at $z^{qN}$ and vanishes elsewhere.
\end{proof}

\subsection{\texorpdfstring{Family B1: cells at distance $4^k+1$ on the left}{Family B1: cells at distance 4k+1 on the left}}\label{sec:5.2}

\begin{nthm}[B1]{Theorem}{4}{thm:4}
Let $D=\{1\}\cup\{4^k+1:k\ge1\}=\{1,5,17,65,\dots\}$, let $S$ be a nonempty subset of $-D$ (finite or infinite), and let $m=\min\{|j|:j\in S\}$. Then $X_{-i}=H^i$ for all $i\ge m$,
\[
C=\frac{1+zH^{2m}}{1+z},
\]
and the centre column is not eventually periodic.
\end{nthm}

\begin{proof}
First let $S=\{-m\}$. Apply Lemma~\ref{lem:2.7} with $\mathcal Q_{-m}=H^m$. Then $\tilde X_{-m}=(H^m+zH^m)/(1+z)=H^m$ and, by \eqref{eq:2.3}, $\tilde X_{-m+1}=H^{m-1}(1+zH^2)/(1+z)=H^{m-1}+H^m$. So $\tilde X_{-m}\odot\tilde X_{-m+1}=H^m\odot H^{m-1}+H^m$, and it remains to see that $H^m\odot H^{m-1}=0$. For $m=1$ this is $h(0)=0$. For $m=q+1$ it is Lemma~\ref{lem:5.2}(c). Hence $\mathcal S_{-m}=H^m$, and \eqref{eq:5.1} gives $C$. Moreover $X_{-i}=G_{-i}+zG_{-i+m}H^m=H^i$ for $i\ge m$.
Now let $m'\in D$, $m'>m$. On the orbit of $M(\{-m\})$, $X_{-m'}\odot X_{-m'+1}=H^{m'}\odot H^{m'-1}=0$ by Lemma~\ref{lem:5.2}(c), since $m'-1\ge m$. By Corollary~\ref{cor:2.8} all such cells may be added to $S$ without changing the orbit. Non-periodicity is Lemma~\ref{lem:2.2}.
\end{proof}

For $m=1$ this is the first result obtained in the project: in $M(\{-1\})$, $X_{-1}=H$ and $C=(1+zH^2)/(1+z)=1+H$.

Two consequences: uncountably many sets $S$ give the same centre column, so the centre column does not determine $S$; and the models $M(\{-(4^k+1)\})$ are non-periodic for every $k$ while their pointwise limit $M(\varnothing)$ is periodic, so non-periodicity does not pass to pointwise limits of models (compare Section~\ref{sec:7}).

\subsection{Family B2: a periodic family with arbitrarily many OR cells}\label{sec:5.3}

\begin{nthm}[B2]{Theorem}{5}{thm:5}
Let $S=\{0\}\cup S'$ with $S'$ any subset of $\{-2\cdot4^k,\ 2\cdot4^k-1:k\ge1\}$ (finite or infinite). Then $X_i=(1+z)H^{|i|}$ for all $i$; in particular $C=1+z$: the centre column is $1,1,0,0,0,\dots$
\end{nthm}

\begin{proof}
First $S=\{0\}$. Apply Lemma~\ref{lem:2.7} with $\mathcal Q_0=z$: $\tilde X_i=G_i(1+z^2)=(1+z)H^{|i|}$, so $\tilde X_0=1+z$ and $\tilde X_1=(1+z)H$, whose coefficients at $z^0,z^1$ are $h(0)=0$ and $h(1)+h(0)=1$. Hence $\tilde X_0\odot\tilde X_1=z$, as required.
Now let $Q=2\cdot4^k$ and $A=H^Q$. We claim $(1+z)H^{Q}\odot(1+z)H^{Q-1}=0$. This is the firing series both of the cell $-Q$ (columns $-Q$ and $-Q+1$) and of the cell $Q-1$ (columns $Q-1$ and $Q$) on the orbit of $M(\{0\})$, so by Corollary~\ref{cor:2.8} all cells of $S'$ can be added. The first factor $(1+z)A$ takes the value $h(N)$ at $t=QN$ and at $t=QN+1$ and vanishes elsewhere. By \eqref{eq:2.2}, $(1+z)H^{Q-1}=(1+z)(1/z+1+H)A=(1/z+z)A+(1+z)HA$. At $t=QN$ the term $(1/z+z)A$ vanishes and $(1+z)HA$ gives $p(QN)+p(QN-1)=0$ by Lemma~\ref{lem:5.2}(b). At $t=QN+1$, $N\ge1$, the term $zA$ gives $h(N)$ and $(1+z)HA$ gives $p(QN+1)+p(QN)=1$; the product with $h(N)$ is $h(N)(1+h(N))=0$.
\end{proof}

This family matters as a control: it contains models with as many OR cells as one likes whose centre column is eventually constant. Any heuristic of the form ``many OR cells force disorder'' is refuted by it, and every candidate argument for non-periodicity should be tested on it (requirement (2) of Section~\ref{sec:1.6}).

\subsection{\texorpdfstring{Family B3: cells at distance $2\cdot4^k$ on the left}{Family B3: cells at distance 24k on the left}}\label{sec:5.4}

\begin{nthm}[B3]{Theorem}{6}{thm:6}
Let $S$ be a nonempty subset of $\{-2\cdot4^k:k\ge1\}=\{-8,-32,-128,\dots\}$ and $m=\min\{|j|:j\in S\}$. Then $\mathcal S_{-m}=zH^m$, the other cells of $S$ never fire,
\[
C=\frac{1+z^2H^{2m}}{1+z},
\]
and the centre column is not eventually periodic.
\end{nthm}

\begin{proof}
Let $m=Q=2\cdot 4^k$, $A=H^Q$, first with $S=\{-Q\}$. Apply Lemma~\ref{lem:2.7} with $\mathcal Q_{-Q}=zA$. Then $\tilde X_{-Q}=A(1+z^2)/(1+z)=(1+z)A$, and
\[
\tilde X_{-Q+1}=\frac{H^{Q-1}+z^2H^{Q+1}}{1+z}=A\,\frac{1/z+1+H+z^2H}{1+z}=\frac Az+(1+z)HA .
\]
$\tilde X_{-Q}$ takes the value $h(N)$ at $t=QN$ and $t=QN+1$ and vanishes elsewhere. At these two times $A/z$ vanishes (it lives on $t=QN-1$), and $(1+z)HA$ equals $p(QN)+p(QN-1)=0$ at $t=QN$ and $p(QN+1)+p(QN)=1$ at $t=QN+1$ for $N\ge1$ (Lemma~\ref{lem:5.2}(b)). Hence $\tilde X_{-Q}\odot\tilde X_{-Q+1}=zA$, and \eqref{eq:5.1} gives $C$.
By Corollary~\ref{cor:2.5}, $X_{-i}=H^{i-Q}X_{-Q}=(1+z)H^i$ for $i\ge Q$. For $Q'=2\cdot4^{k'}>Q$ the firing series of the cell $-Q'$ on this orbit is $(1+z)H^{Q'}\odot(1+z)H^{Q'-1}$, which is $0$ by the claim in the proof of Theorem~\ref{thm:5}. Corollary~\ref{cor:2.8} finishes the proof.
\end{proof}

\emph{Remark on the proof.} The source proof of Theorem~\ref{thm:6} goes through a ``half-scale'' reduction: if $S\subseteq2\mathbb Z$, then at even times only even cells are occupied, $c(2t+1)=c(2t)$, and $y_j(t)=x_{2j}(2t)$ evolves by Rule 150 outside $S/2$ and by $y'=l+(r\wedge\neg s)$ (Rule 210) on $S/2$; in the half scale the firing closes with $H^q$ because the support of $H^q$ lies in that of $H^{q-1}$ (Lemma~\ref{lem:5.2}(c)), and $C=(1+z)D(z^2)$ with $D=(1+zH^{2q})/(1+z)$. That argument was judged valid in an independent referee check but is written there only in outline. The direct proof above was assembled for this paper from the firing form $zH^{2q}$ recorded (and numerically confirmed by an auditor) in the later single-cell analysis and from Lemma~\ref{lem:5.2}(b), which is the audited computation of Theorem~\ref{thm:9}. In this exact form it had not been read in a second check when the paper was assembled. The referee check of this paper (2026-12-29) has since re-derived it line by line and tested it numerically (seven sets $S$, 1300 steps).

\subsection{\texorpdfstring{Family B4: $S=\{4^k-2\}$}{Family B4: S=4k-2}}\label{sec:5.5}

\begin{nthm}[B4]{Theorem}{7}{thm:7}
Let $q=4^k$, $k\ge1$, $j=q-2$ ($j=2,14,62,254,\dots$) and $S=\{j\}$. Then\par (1) $x_{j+1}(t)=1\Rightarrow x_j(t)=1$ for all $t$, i.e. the OR at cell $j$ acts as $x_j+x_{j+1}+x_jx_{j+1}=x_j$, linearly, on the orbit;\par (2) $X_j=H^{q-1}/z$, $X_{j+1}=H^q/z$, $\mathcal S_j=H^q/z$;\par (3) $C=\dfrac{1+H^{2q-2}}{1+z}$, and the centre column is not eventually periodic.
\end{nthm}

\begin{proof}
Apply Lemma~\ref{lem:2.7} with $\mathcal Q_j=z^{-1}A$, $A=H^q$. By \eqref{eq:2.3},
\[
\tilde X_j=\frac{H^{q-2}+A}{1+z}=\frac{H^{q-2}(1+H^2)}{1+z}=\frac{H^{q-1}}{z},\qquad \tilde X_{j+1}=\frac{H^{q-1}+H^{q+1}}{1+z}=\frac{H^q(H^{-1}+H)}{1+z}=\frac{H^q}{z}.
\]
$\tilde X_{j+1}$ is supported on $t=qN-1$, $N\ge1$, with value $h(N)$, and $\tilde x_j(qN-1)=[z^{qN}]H^{q-1}=1$ by Lemma~\ref{lem:5.2}(c). So $\tilde X_j\odot\tilde X_{j+1}=\tilde X_{j+1}=\mathcal Q_j$. This proves (1) and (2); (3) is \eqref{eq:5.1} and Lemma~\ref{lem:2.2}.
\end{proof}

Lemma~\ref{lem:5.2}(c) uses that $q$ is an even power of 2. For $q=2^{\text{odd}}$ the inclusion fails: numerically, for $j=6,30,126,510$ it first fails at $t=q-1$. For $k=0$ the cell would be $j=-1$; that model is covered by Theorem~\ref{thm:4} ($m=1$), where the firing series is $H$ and not $z^{-1}H$.

\subsection{\texorpdfstring{Families B5 and B6: $S=\{4^k-1\}$ and $S=\{2\cdot4^k\}$}{Families B5 and B6: S=4k-1 and S=24k}}\label{sec:5.6}

\begin{nthm}[B5]{Theorem}{8}{thm:8}
Let $q=4^k$, $k\ge1$, $j=q-1$ ($3,15,63,\dots$), $S=\{j\}$, $A=H^q$. Then $\mathcal S_j=HA$, $X_j=A/z+HA$, $X_{j+1}=A+HA$, $C=\dfrac{1+zH^{2q}}{1+z}$, and the centre column is not eventually periodic.
\end{nthm}

\begin{proof}
Lemma~\ref{lem:2.7} with $\mathcal Q_j=HA=:P$. By \eqref{eq:2.2} and \eqref{eq:2.3}, $\tilde X_j=A(1/H+zH)/(1+z)=A(1/z+H)$ and $\tilde X_{j+1}=A(1+zH^2)/(1+z)=A(1+H)$. So $\tilde X_j=A/z+P$, $\tilde X_{j+1}=A+P$. $A$ lives on $t=qN$ and $A/z$ on $t=qN-1$, $N\ge1$; these sets are disjoint. At every other $t$ (including $t=0$) both columns equal $p(t)$ and the product is $p(t)$. At $t=qN-1$ the product is $(h(N)+p)\,p$, at $t=qN$ it is $p\,(h(N)+p)$; by Lemma~\ref{lem:5.2}(a) $p=1+h(N)$ at both times, so the product is $p$. Hence $\tilde X_j\odot\tilde X_{j+1}=P$.
\end{proof}

\begin{nthm}[B6]{Theorem}{9}{thm:9}
Let $Q=2\cdot4^k$, $k\ge1$, $j=Q$ ($8,32,128,\dots$), $S=\{j\}$, $A=H^Q$. Then $\mathcal S_j=zA$, $X_j=(1+z)A$, $X_{j+1}=(1+z)HA$, $C=\dfrac{1+z^2H^{2Q}}{1+z}$, and the centre column is not eventually periodic.
\end{nthm}

\begin{proof}
Lemma~\ref{lem:2.7} with $\mathcal Q_j=zA$: $\tilde X_j=A(1+z^2)/(1+z)=(1+z)A$ and $\tilde X_{j+1}=(1+z)HA$. $\tilde X_j$ equals $h(N)$ at $t=QN$ and $QN+1$ and vanishes elsewhere; by Lemma~\ref{lem:5.2}(b), $\tilde x_{j+1}(QN)=p(QN)+p(QN-1)=0$ and $\tilde x_{j+1}(QN+1)=p(QN+1)+p(QN)=1$ for $N\ge1$. So the product is $zA$.
\end{proof}

The cases $k=0$ are correctly excluded: $j=0$ ($S=\{0\}$) has a periodic centre column (Theorem~\ref{thm:5}), and $j=2$ belongs to Theorem~\ref{thm:7}.

\subsection{\texorpdfstring{Family B7: $S=\{2\cdot4^k-4\}$}{Family B7: S=24k-4}}\label{sec:5.7}

\begin{nthm}[B7]{Theorem}{10}{thm:10}
Let $Q=2\cdot4^k$, $k\ge1$, $j=Q-4$ ($4,28,124,508,\dots$), $S=\{j\}$, $A=H^Q$. Then $\mathcal S_j=z^{-3}A$, $X_{j+1}=(z^{-3}+z^{-1})A$, $X_{j+1}=H\,X_j$, $C=\dfrac{1+z^{-2}H^{2Q-4}}{1+z}$, and the centre column is not eventually periodic.
\end{nthm}

\begin{proof}
$z^{-3}A$ is a power series since $A=O(z^Q)$, $Q\ge8$. Lemma~\ref{lem:2.7} with $\mathcal Q_j=z^{-3}A$ gives $\tilde X_j=(H^{Q-4}+z^{-2}A)/(1+z)=A\,B$ with $B=(H^{-4}+z^{-2})/(1+z)$, and $\tilde X_{j+1}=(H^{Q-3}+z^{-2}HA)/(1+z)=H\tilde X_j$. Write $w=1/z$ and $u=1+w=H+1/H$.\par (a) From $H^{-1}=u+H$ and $H^2=uH+1$: $H^{-2}=w^2+uH$ and $H^{-3}=u^3+w^2H$. So $H^{-3}+H/z^2=u^3$ and
\[
\tilde X_{j+1}=A\,\frac{u^3}{1+z}=A\,(z^{-3}+z^{-1}).
\]
Thus $\tilde x_{j+1}(t)=h(N)$ for $t=QN-3$ and $t=QN-1$, $N\ge1$, and $0$ otherwise.\par (b) $H^{-4}=z^{-4}+1+H(z^4)$, so $B=(z^{-4}+z^{-2}+1+H(z^4))/(1+z)$ has coefficients $b(-4)=b(-3)=1$, $b(-2)=b(-1)=0$, $b(n)=0$ for $n<-4$, and for $n\ge0$, by \eqref{eq:2.4}, $b(n)=1+\sum_{M\le n/4}h(M)=e(\lfloor n/4\rfloor+1)$.\par (c) $\tilde x_j(t)=\sum_{N'}h(N')\,b(t-QN')$. Let $t=QM+r$ with $r\in\{Q-3,Q-1\}$, $M\ge0$. For $N'\le M$, $\lfloor (t-QN')/4\rfloor+1=(Q/4)(M-N'+1)$, and since $Q/4=2^{2k-1}$ is an odd power of 2, $b(t-QN')=e\bigl((Q/4)(M-N'+1)\bigr)=1+e(M-N'+1)$. By \eqref{eq:2.4} and \eqref{eq:2.5},
\[
\sum_{N'\le M}h(N')\bigl(1+e(M+1-N')\bigr)=1+e(M+1)+e(M+2)=1+h(M+1).
\]
The term $N'=M+1$ is $h(M+1)\,b(r-Q)$, with $b(-3)=1$ and $b(-1)=0$; terms with $N'\ge M+2$ vanish. Hence, with $N=M+1\ge1$: $\tilde x_j(QN-3)=1$ and $\tilde x_j(QN-1)=1+h(N)$.\par (d) The product $\tilde x_j\tilde x_{j+1}$ is $1\cdot h(N)$ at $t=QN-3$, $(1+h(N))h(N)=0$ at $t=QN-1$, and $0$ elsewhere: $\tilde X_j\odot\tilde X_{j+1}=z^{-3}A$.\par (e) $C$ follows from \eqref{eq:5.1}, and Lemma~\ref{lem:2.2} applies with $n=2Q-4\ge1$.
\end{proof}

Step (a) holds for every $Q$; the hypothesis $Q=2\cdot4^k$ is used only in (c). Before the general proof was found, the cases $k=1,2,3$ had been proved by the computer-assisted exact-algebra prover of Appendix~\ref{sec:A}.

\begin{nrem}[why only B4 and B7 by this mechanism; proof sketch]{Remark}{5.3}{rem:5.3}
Suppose $S=\{j\}$ with $j=b-m$, $m\ge1$, fires as $\mathcal S_j=z^aH^b$ with $A=H^b$, and suppose in addition that $X_{j+1}/A$ is rational, as in Theorems~\ref{thm:7} and \ref{thm:10}. Then $X_{j+1}/A=H(H^{-m}+z^{1+a})/(1+z)$, and the source report shows that rationality forces $\tau_{m-1}$ (Proposition~\ref{prop:2.6}) to be a single monomial in $1/z$, which happens only for $m-1\in\{1,3\}$: $m=2,a=-1$ is Theorem~\ref{thm:7} and $m=4,a=-3$ is Theorem~\ref{thm:10}. The argument is given in the source only in outline, and the referee check accepted it with the explicit caveat that it concerns this mechanism only. It does \textbf{not} say that there are no further solvable single cells.
\end{nrem}

\subsection{Small models, the exact-algebra prover, and unexplained cells}\label{sec:5.8}

\begin{nrem}[computer-assisted, exact algebra]{Computation}{5.4}{comp:5.4}
A program (\nolinkurl{kod/ispatlayici.py}) classifies small models by exact algebra (a Cartier-operator closure). It was audited once; a bug in one routine was fixed at that time. Its internal correctness was not re-audited later. Its output:
\begin{itemize}
\item centre column periodic: $S=\{-2\}$, $\{0\}$, $\{1\}$, $\{-2,1\}$;
\item centre column not periodic: $S=\{-1\}$, $\{2\}$, $\{-1,0\}$, $\{-1,1\}$, $\{0,1\}$, $\{-2,2\}$, and the single cells $j=3,4,8,15,28,32,63,124,128,-5,-8,-17,-32,-128$.
\end{itemize}
\end{nrem}

All single cells in the second item are covered by Theorems~\ref{thm:4} to \ref{thm:10} ($\{-1\}$ by Theorem~\ref{thm:4}, $\{2\}$ by Theorem~\ref{thm:7}), and $\{0\}$ by Theorem~\ref{thm:5}; the cells $\{-2\}$ and $\{1\}$ of the first item are treated by hand below. For $S=\{-2\}$ a direct check is easy: in Rule 150, $x_{-1}(t)=1+e(t+1)$ and $x_{-2}(t)=1+e(t+1)+e(t+2)$ by Lemmas~\ref{lem:2.1} and \ref{lem:2.3}, and their product vanishes for every $t$ (if $e(t+1)=0$ then $t+2$ is odd and $e(t+2)=1$); so the cell $-2$ is transparent in $M(\varnothing)$ and the centre column of $M(\{-2\})$ is the constant 1 of Rule 150. The same check covers $\{1\}$ and $\{-2,1\}$: Rule 150 from a single seed is symmetric, $x_i(t)=x_{-i}(t)$ (Lemma~\ref{lem:2.3}: $G_i=G_{-i}$), so $x_1x_2=x_{-1}x_{-2}$, which vanishes identically as just shown; so the cell 1, and the cells $-2$ and 1 together, are transparent in $M(\varnothing)$, and by Corollary~\ref{cor:2.8} the centre columns of $M(\{1\})$ and $M(\{-2,1\})$ are identically 1. (This short argument was added in the last revision; it was re-derived once in an independent check.) For $\{-1,0\}$, $\{-1,1\}$, $\{0,1\}$, $\{-2,2\}$ the output of the program is proved by hand in Proposition~\ref{prop:5.9} at the end of this section.

\textbf{Observations (numerical).}
\begin{itemize}
\item \textbf{Observation 5.5.}\numlabel{5.5}{obs:5.5} In all single-cell models that look regular, the firing series found numerically is a single term $z^aH^b$ with $b\in\{4^k,\,2\cdot4^k,\,4^k+1\}$, as in the table at the head of this section, with at least seven exceptions: the cells $64$, $-64$, $127$, $-34$, $-130$, $-256$, $256$ look regular (small 2-kernel) but belong to none of the families of Theorems~\ref{thm:4} to \ref{thm:10}. For $64$, $-64$, $127$, $-34$ the centre columns are not of the form $p+qH$ with the simple shapes above, and the prover does not decide them; $-130$, $-256$, $256$ are listed among the cells with small 2-kernel in an earlier project note, and the referee check of this paper measured 2-kernel sizes 13, 12, 12 for them (for comparison: 19, 19, 18, 19 for the first four; 13 for $\{-5\}$; 121 for the cell $126$), with the caveat that for large $|j|$ this measure is lowered by the late onset of the effect. No form of the firing series is recorded for these three. The cells $-3,-10,-16,7,13,16$ are also undecided.
\item \textbf{Observation 5.6.}\numlabel{5.6}{obs:5.6} For distances $m\le1100$, the formula of Theorem~\ref{thm:4} holds for a single cell $-m$ only for $m=1,5,17,65,257,1025$; that of Theorem~\ref{thm:6} for $m\le600$ only for $m=8,32,128,512$. Short windows are misleading here: for $m=261,273,513,517$ the formula of Theorem~\ref{thm:4} holds up to $n$ between 1026 and 4098 and then fails.
\item \textbf{Observation 5.7.}\numlabel{5.7}{obs:5.7} In the strips $K=2,\dots,30$ and $K=60,75,90,100$ no transparent cell was found near the strip (cells $|j|\le K+8$). Adjacent OR cells always make each other fire in these runs. This is why the single-term guess of this section does not enter strips: already for $K=2$, $H^2\odot H\ne0$.
\item \textbf{Observation 5.8.}\numlabel{5.8}{obs:5.8} Other transparent cells seem to exist: for $S=\{2\}$ the cells $-(4^k-2)$ and $4^k-1$, and for $S=\{-1\}$ in addition the cell $+5$, never fired in the runs ($|j|\le300$, $n<2500$). The two-cell model $\{-12,-14\}$ also looks solvable. We have no proofs.
\end{itemize}

\begin{nthm}[four two-cell models, by hand]{Proposition}{5.9}{prop:5.9}
The centre columns of the models $\{0,1\}$, $\{-1,0\}$, $\{-1,1\}$ and $\{-2,2\}$ are
\[
C_{\{0,1\}}=1+\frac{H}{1+z},\qquad C_{\{-1,0\}}=(1+z)^3+z(1+z)H,
\]
\[
C_{\{-1,1\}}=1+\frac{z}{1+z^2}+zH,\qquad C_{\{-2,2\}}=\frac{1+H^6}{1+z}=\frac{z+z^2+H}{z^5},
\]
and none of them is eventually periodic. In coefficients: for $\{0,1\}$, $c(t)=1+e(t+1)$ for $t\ge1$; for $\{-1,0\}$, $c(t)=0$ for odd $t\ge5$ and $c(2m+2)=h(m)$ for $m\ge1$; for $\{-1,1\}$, $c(2m)=e(m)$ and $c(2m+1)=1+e(m)$ for $m\ge1$; for $\{-2,2\}$, $c(t)=h(t+5)$.
\end{nthm}

\begin{proof}

The closed forms were first produced by the program of Computation~\ref{comp:5.4}; here they are verified by hand. Throughout, $h(2m-1)=h(2m)=e(m)$ for $m\ge1$ (Lemma~\ref{lem:2.1}(a), since $e$ is 1 at odd numbers and $e(2m)=1+e(m)$), and $h(0),\dots,h(3)=0,1,1,0$. Once the closed forms hold, the coefficient formulas follow from Lemma~\ref{lem:2.1}(a) and \eqref{eq:2.4}, and non-periodicity follows from Lemma~\ref{lem:2.2}: in each case the centre column, read along an arithmetic progression and shifted, is $e$, $1+e$ or $h$, which are not eventually periodic, while an eventually periodic sequence stays eventually periodic along every arithmetic progression.

(a) $\{-2,2\}$. By \eqref{eq:2.3}, $H^2=1+(1+z)H/z$, hence $H^4=(z+(1+z)^3H)/z^3$, $H^6=H^4H^2=(z+z^3+z^5+(1+z)H)/z^5$ and $(1+H^6)/(1+z)=(z+z^2+H)/z^5$; this is the centre column of $M(\{2\})$ by Theorem~\ref{thm:7} ($k=1$). Since $\{2\}\subseteq[0,\infty)$, Corollary~\ref{cor:2.5} gives $X_{-1}=HC$ and $X_{-2}=H^2C$ in $M(\{2\})$, and with $H^2=1+(1+z)H/z$:
\[
HC=\frac{1+(z^{-1}+1+z+z^2)H}{z^5},\qquad H^2C=\frac{(z^{-1}+1+z+z^2)+(z^{-2}+1+z^2)H}{z^5}.
\]
For $t\ge0$ only the multiples of $H$ contribute, so with $u=t+3\ge3$: $x_{-1}(t)=h(u)+h(u+1)+h(u+2)+h(u+3)$ and $x_{-2}(t)=h(u)+h(u+2)+h(u+4)$. If $u=2m-1$, then $x_{-1}=e(m)+e(m)+e(m+1)+e(m+1)=0$. If $u=2m$, then $x_{-1}=e(m)+e(m+2)$ and $x_{-2}=e(m)+e(m+1)+e(m+2)$; if $x_{-1}=1$, then $m$ is even (for odd $m$ both $e(m)$ and $e(m+2)$ are 1), so $e(m+1)=1$ and $x_{-2}=0$. Hence $x_{-2}x_{-1}\equiv0$ on the orbit of $M(\{2\})$: the cell $-2$ never fires, and by Corollary~\ref{cor:2.8} $M(\{-2,2\})$ has the orbit of $M(\{2\})$.

For (b) to (d) we apply Lemma~\ref{lem:2.7} with $T=S$ and the series $\mathcal Q_j$ given below, each with constant term 0. The $\tilde X_i$ are computed from the definition; for $i\ge\max S$ we use $\tilde X_{i+1}=H\tilde X_i$, which holds by the factorisation in the proof of Corollary~\ref{cor:2.5}. We write $\tilde x_i(t)$ and $q_j(t)$ for the coefficients and use $zH^2=H+z+zH$.

(b) $\{0,1\}$: $\mathcal Q_0=H/(1+z)$, $\mathcal Q_1=z/(1+z)+H$. Then $(1+z)\tilde X_0=1+z\mathcal Q_0+zH\mathcal Q_1=1+zH+zH^2=1+z+H$, $(1+z)\tilde X_1=H+zH\mathcal Q_0+z\mathcal Q_1=z+zH$, and $\tilde X_2=H\tilde X_1=(z+H)/(1+z)$. By \eqref{eq:2.4}, for $t\ge1$: $\tilde x_0=1+e(t+1)$, $\tilde x_1=e(t)$, $\tilde x_2=e(t+1)$, $q_0=1+e(t+1)$, $q_1=1+e(t)+e(t+1)$; at $t=0$, $\tilde x_1=\tilde x_2=q_0=q_1=0$. For $\tilde x_0\tilde x_1=q_0$: if $e(t+1)=0$, then $t+1$ is even, so $t$ is odd and $e(t)=1$. For $\tilde x_1\tilde x_2=q_1$: one of $t,t+1$ is odd, so $e(t)$ and $e(t+1)$ are not both 0, and then $e(t)e(t+1)=1+e(t)+e(t+1)$.

(c) $\{-1,0\}$: $\mathcal Q_{-1}=(z+z^2)(1+H)$, $\mathcal Q_0=z+z^2+z^3+(z+z^2)H$. Here $H\mathcal Q_{-1}=z+z^2+(1+z)H$ and $H\mathcal Q_0=z+z^2+(1+z+z^3)H$, so $(1+z)\tilde X_0=1+z(H\mathcal Q_{-1}+\mathcal Q_0)=1+z^4+z(1+z^2)H$, $(1+z)\tilde X_{-1}=H+z(\mathcal Q_{-1}+H\mathcal Q_0)=(1+z)(1+z^3)H$, and $\tilde X_1=H\tilde X_0=z+z^2+(z+z^3)H$. With $h(n)=0$ for $n<0$: $\tilde x_{-1}=h(t)+h(t-3)$, $\tilde x_0=[t\le3]+h(t-1)+h(t-2)$, $\tilde x_1=[t\in\{1,2\}]+h(t-1)+h(t-3)$, $q_{-1}=[t\in\{1,2\}]+h(t-1)+h(t-2)$, $q_0=[t\in\{1,2,3\}]+h(t-1)+h(t-2)$. For $t=0,1,2,3$: $(\tilde x_{-1},\tilde x_0,\tilde x_1)=(0,1,0),(1,1,1),(1,0,0),(0,1,1)$, $q_{-1}=0,1,0,0$ and $q_0=0,1,0,1$, and both identities hold. For $t\ge4$, $\tilde x_0=q_{-1}=q_0$, so it suffices that $\tilde x_0=1$ implies $\tilde x_{-1}=\tilde x_1=1$. For odd $t$, $\tilde x_0=h(t-1)+h(t-2)=0$; for $t=2m+2$, $m\ge1$, $\tilde x_0=\tilde x_{-1}=\tilde x_1=e(m)+e(m+1)$.
(d) $\{-1,1\}$: $\mathcal Q_{-1}=z/(1+z^2)+zH$, $\mathcal Q_1=z^3/(1+z^2)+z^2H/(1+z)$. With $H^3=H+(1+z)/z+(1+z)^2H/z^2$ (from \eqref{eq:2.3}) one finds $H^2\mathcal Q_1=z^3/(1+z)^2+z+(1+z)H$, hence $\mathcal Q_{-1}+H^2\mathcal Q_1=H$ (as $1+z^2=(1+z)^2$) and $(1+z)\tilde X_{-1}=H+z(\mathcal Q_{-1}+H^2\mathcal Q_1)=(1+z)H$. Next $\mathcal Q_{-1}+\mathcal Q_1=z+zH/(1+z)$, so $(1+z)\tilde X_0=1+zH(\mathcal Q_{-1}+\mathcal Q_1)=1+zH+z^2H+z^2/(1+z)$ and $\tilde X_0=(1+z+z^2)/(1+z)^2+zH$. Further $H^2\mathcal Q_{-1}+\mathcal Q_1=1+(1+z+z^2)H/z$, so $(1+z)\tilde X_1=H+z+(1+z+z^2)H$, $\tilde X_1=z/(1+z)+zH$, and $\tilde X_2=H\tilde X_1=z+H+z^2H/(1+z)$. Coefficients: $\tilde x_{-1}=h(t)$, $\tilde x_0=[t=0]+[t\text{ odd}]+h(t-1)$, $\tilde x_1=[t\ge1]+h(t-1)$, $\tilde x_2=[t=1]+h(t)+[t\ge2](1+e(t-1))$, $q_{-1}=[t\text{ odd}]+h(t-1)$, $q_1=[t\text{ odd},\,t\ge3]+[t\ge2](1+e(t-1))$. For $\tilde x_{-1}\tilde x_0=q_{-1}$: at $t=0$ both sides are 0; for $t\ge1$, $\tilde x_0=q_{-1}$, and $\tilde x_0=1$ implies $h(t)=1$: for $t=2m$, $\tilde x_0=e(m)=h(2m)$; $h(1)=1$; for $t=2m+1$, $m\ge1$, $\tilde x_0=1+e(m)$, and if $e(m)=0$, then $m$ is even and $h(2m+1)=e(m+1)=1$. For $\tilde x_1\tilde x_2=q_1$: at $t=0$ and $t=1$ both sides are 0 ($\tilde x_1(0)=0$, $\tilde x_2(1)=1+h(1)=0$); for $t=2m$, $m\ge1$, $\tilde x_1=1+e(m)$, $\tilde x_2=e(m)$ and $q_1=1+e(2m-1)=0$; for $t=2m+1$, $m\ge1$, $\tilde x_1=1+e(m)$, $\tilde x_2=e(m)+e(m+1)$ and $q_1=e(2m)=1+e(m)$, so if $e(m)=1$ both sides are 0, and if $e(m)=0$, then $m$ is even, $e(m+1)=1$ and both sides are 1.
\end{proof}

\section{\texorpdfstring{The centre column is not eventually constant, and periods $2^r$ with small pre-period}{The centre column is not eventually constant, and periods 2r with small pre-period}}\label{sec:6}

Sections~\ref{sec:6.1} to \ref{sec:6.4} contain the two results of the project that exclude period 1 for infinitely many strip-like models at once (Theorems~\ref{thm:11} and \ref{thm:12}). Both are narrow: they concern period 1 only. Section~\ref{sec:6.5} extends Theorem~\ref{thm:12} to periods $2^r$, with the same restriction on the pre-period (Theorem~\ref{thm:13}), and Section~\ref{sec:6.6} analyses the next pre-period $N=K-1$ and shows where the method stops. For Rule 30 itself, from a single seed, the corresponding statement is elementary (Section~\ref{sec:1.5}), and Condrey \cite{C26} (not refereed) proves it for every column and every nonzero finite configuration. Those arguments need an OR at cell 0 (for the constant 1) and at cell 1 (for the constant 0) and do not apply here, where all OR cells lie to the left of the centre; conversely the arguments of this section use the linear right half and say nothing about Rule 30.

Notation: $x(t,i)=x_i(t)$; $c=x_0$; $S\subseteq\mathbb Z_{<0}$, so the cells $\ge0$ follow Rule 150.

\subsection{Transfer along powers of two}\label{sec:6.1}

\begin{nthm}[transfer]{Lemma}{6.1}{lem:6.1}
Let $S\subseteq\mathbb Z_{<0}$ be arbitrary and suppose $c(t)=\kappa$ for all $t\ge N$. Then
\[
x(t+2^Mw,\,-m)=x(t,-m)\qquad\text{for all }t\ge N,\ m\ge1,\ w\ge0,\ \text{and }M\text{ with }2^M>t+m.
\]
\end{nthm}

\begin{proof}
By \eqref{eq:2.7} and induction on $m$, $x(t,-m)$ is a function (depending on the rules of the cells $-1,\dots,-(m-1)$ only) of $x_{-1}(t),\dots,x_{-1}(t+m-1)$ and $c(t),\dots,c(t+m-2)$. Let $J=\{j:i_j=1\}\subseteq[0,N]$. By \eqref{eq:2.8}, for $s\ge N$, $x_{-1}(s)=\kappa+\sum_{j\in J}e(s+1-j)$, and for $s\in[t,t+m-1]$ the arguments $d=s+1-j$ lie in $[1,t+m]$. If $2^M>t+m$ then $v_2(d+2^Mw)=v_2(d)$ for these $d$, so all inputs are unchanged under $t\mapsto t+2^Mw$.
\end{proof}

\begin{nthm}[the light cone is copied]{Corollary}{6.2}{cor:6.2}
Under the hypotheses of Lemma~\ref{lem:6.1},
\[
x(2^Mw+t,\,-m)=0\qquad\text{for }N\le t<m,\ 2^M>t+m,\ w\ge0.
\]
\end{nthm}

\begin{proof}
From a single seed $x(t,-m)=0$ for $t<m$.
\end{proof}

Both statements hold whatever the rules of the negative cells are; in particular they hold in strips. They use the single-seed start twice: the right half is empty (through \eqref{eq:2.8}) and the left tail is empty.

\subsection{The left edge of a Rule 30 region}\label{sec:6.2}

Let $d_j(t)=x(t,-t+j)$ be the $j$-th left diagonal. Outside the light cone $d_{-1}=d_{-2}=0$, and $d_0\equiv1$ in every $M(S)$ (the rule gives $0+f(0,1)=1$ at the edge). If the cell $-(t+1)+j$ is an OR cell then
\begin{equation*}\tag{6.1}\label{eq:6.1}
d_j(t+1)=d_{j-2}(t)+\bigl(d_{j-1}(t)\vee d_j(t)\bigr).
\end{equation*}
For $L\ge1$ let $F_L$ be the map on $\{d\in\{0,1\}^{L+1}:d_0=1\}$ defined by $F_L(d)_j=d_{j-2}+(d_{j-1}\vee d_j)$ with $d_{-1}=d_{-2}=0$. Note that the coordinates $0,\dots,j$ of $F_L(d)$ depend only on the coordinates $0,\dots,j$ of $d$. That left diagonals of Rule 30 are eventually periodic with period a power of two is known (\cite{R06}; see also \cite{J86}, which we have not read); what we need is the following.

\begin{nthm}[edge lemma]{Lemma}{6.3}{lem:6.3}
Let $N\ge0$, $\Pi\in\{0,1\}^{2N+1}$ with $\Pi_0=1$, and $L\ge 2N+2^{2N}+1$. Then $w=\Pi\,0^{L-2N}$ is not a periodic point of $F_L$.
\end{nthm}

\begin{proof}
Suppose $w$ lies on a cycle and let $v$ be its predecessor on the cycle, $F_L(v)=w$.\par (a) \emph{Tail.} For $k\in[2N+1,L]$, $w_k=0$ means $v_{k-2}=v_{k-1}\vee v_k$. If $(v_{L-1},v_L)=(0,0)$, downward induction gives $v_j=0$ for all $j\in[2N-1,L]$, so $v=\Pi'\,0^{L-2N+2}$ with $\Pi'\in\{0,1\}^{2N-1}$. Otherwise $v_{L-2}=1$, and downward induction gives $v_j=1$ for all $j\in[2N-1,L-2]$.\par (b) \emph{Descent.} $N=0$ is impossible, because every image has $F_L(v)_1=v_{-1}+(v_0\vee v_1)=1$ while $w_1=0$. In the zero-tail case of (a), $v$ is a point of the same cycle of the same form with $N-1$ in place of $N$ (and the same $L$, which still satisfies the hypothesis). Repeating, the cycle contains a point $w^0=\Pi^0\,0^{L-2N_0}$ with $1\le N_0\le N$ whose predecessor $v^0$ on the cycle satisfies $v^0_j=1$ for $j\in[2N_0-1,L-2]$.\par (c) \emph{Resetting and the period.} Let $P_j$ be the period of the projection of the cycle to the coordinates $0,\dots,j$. For $j\in[2N_0,L-1]$ we have $v^0_{j-1}=1$, so by the definition of $F_L$ the next value of the coordinate $j$ is $v^0_{j-2}+1$, independently of its old value. The coordinates $0,\dots,j-1$ have period $P_{j-1}$, so this reset recurs every $P_{j-1}$ steps with the same value, and between resets coordinate $j$ is driven by $P_{j-1}$-periodic inputs. Hence $P_j=P_{j-1}$. Therefore $P:=P_{L-1}=P_{2N_0-1}\le2^{2N_0-1}$.\par (d) \emph{The right end moves.} If the rightmost 1 of $d$ is at position $r\le L-2$, then $F_L(d)_{r+2}=d_r=1$ and $F_L(d)_k=0$ for $k>r+2$: the right end moves by exactly 2 per step. The right end $r_0$ of $w^0$ satisfies $r_0\le2N_0$, and $r_0+2P\le2N_0+2^{2N_0}\le L-1$. So $F_L^P(w^0)$ has a 1 at position $r_0+2P>r_0$ inside $[0,L-1]$. But by (c) $F_L^P(w^0)$ agrees with $w^0$ on $[0,L-1]$, and $w^0$ is $0$ there to the right of $r_0$. Contradiction.
\end{proof}

Lemma~\ref{lem:6.3} is the only place where the OR is used. For a Rule 150 edge it is false: the tail condition in (a) becomes $v_{k-2}=v_{k-1}+v_k$, there is no resetting, and $1\,0^{L}$ is periodic because $(1+x+x^2)^{2^M}=1+x^{2^M}+x^{2^{M+1}}$. The bound $2^{2N}+1$ is very crude; numerically (all $\Pi$ for $N\le5$) at most 4 trailing zeros are possible on a cycle.

\subsection{\texorpdfstring{Left co-finite $S$}{Left co-finite S}}\label{sec:6.3}

\begin{nthm}{Theorem}{11}{thm:11}
Let $\mathbb Z_{\le-K_0}\subseteq S\subseteq\mathbb Z_{<0}$ for some $K_0\ge1$ (for example the half model $S=\mathbb Z_{<0}$: all negative cells Rule 30, all cells $\ge0$ Rule 150). Then, from a single seed, the centre column of $M(S)$ is not eventually constant.
\end{nthm}

\begin{proof}
Suppose $c(t)=\kappa$ for $t\ge N$, and let $L=2N+2^{2N}+1$. A cell with frame index $j\le L$ at time $t+1$ is the cell $-(t+1)+j\le-K_0$ as soon as $t\ge L+K_0-1$; so from that time on the window $(d_0,\dots,d_L)(t)$ evolves autonomously by $F_L$, by \eqref{eq:6.1}. The window takes finitely many values, hence $t\mapsto(d_0,\dots,d_L)(t)$ is eventually periodic, and all its values from some time on are periodic points of $F_L$.
Take $M$ with $2^M>L$ and put $T_M=2^M+N$. By Corollary~\ref{cor:6.2} (with $w=1$, $t=N$), $x(T_M,-m)=0$ for $N<m<2^M-N$, that is, $d_j(T_M)=0$ for $2N<j<2^M$. So the window at time $T_M$ is $\Pi_M\,0^{L-2N}$ with $\Pi_M\in\{0,1\}^{2N+1}$, $(\Pi_M)_0=1$. For $M$ large this is a periodic point of $F_L$, contradicting Lemma~\ref{lem:6.3}.
\end{proof}

\paragraph{Remarks.}

\begin{enumerate}
\item \emph{Two proofs.} A second, separate run of Claude found the same theorem independently, with Lemma~\ref{lem:6.1} in common and a different closing argument (an analysis of the eventual orbit of the edge frame). An independent referee check re-derived both and found them valid (with one small correction to the second, which is not reproduced here).
\item \emph{Scope.} Only period 1. The theorem does not cover finite strips: there the left edge is a Rule 150 region and Lemma~\ref{lem:6.3} fails. It does not cover Rule 30: there the right half is not linear and \eqref{eq:2.8} is not available.
\item \emph{Why periods $2^r$ are not reached.} If $c$ has period $2^r>1$, a pure shift by $2^M$ changes $x_{-1}$ by the sequence $c(n)+c(n-1)$ of the periodic part, so the zero cone is not copied; it is copied by shifts such as $3\cdot2^M$, but then the copied zero block stays at a distance of at least a third of the shift, minus a constant, from the edge (proved in the project as a negative result; not reproduced here), and the edge lemma cannot be applied. Section~\ref{sec:6.5} uses the same shifts in a different way, through the virtual seed of Section~\ref{sec:6.4}, for finite $S$ and small pre-periods.
\item \emph{No positive control.} We know no model with $S\subseteq\mathbb Z_{<0}$ whose OR cells fire and whose centre column is eventually constant with $N>0$; such a model would be a natural test of Lemma~\ref{lem:6.1}. The lemma was therefore tested only on synthetic data and on models where the OR never fires ($S=\{-2\}$, Rule 150).
\end{enumerate}

\subsection{\texorpdfstring{Finite $S$: the virtual seed of the left exterior}{Finite S: the virtual seed of the left exterior}}\label{sec:6.4}

We now turn to finite $S$ and work with rows. Let $\mathrm{Row}_t(y)=\sum_ix(t,i)y^i\in\mathbb F_2[y,y^{-1}]$ and $\Lambda=y^{-1}+1+y$, so that one step of Rule 150 is multiplication by $\Lambda$. Write $\sigma_j(s)=x(s,j)\,x(s,j+1)$ for the firings ($j\in S$). Let $\min S=-K$ and write $W=x_{-K}$, $u_1=x_{-K+1}$, $u_2=x_{-K+2}$.

\begin{nthm}[virtual seed]{Proposition}{6.4}{prop:6.4}
Suppose $S$ has a least element $-K$. Put
\[
\Phi(y)=1+\sum_{j\in S}\sum_{s\ge0}\sigma_j(s)\,\frac{y^{\,j+s+1}}{(1+y+y^2)^{s+1}}\in\mathbb F_2[[y]],
\]
and let $V(t,i)=[y^i]\,\Lambda^t\Phi(y)$ be the pure Rule 150 evolution of $\Phi$ (a configuration supported on cells $\ge0$, infinite to the right). Then
\begin{enumerate}
\item $x(t,i)=V(t,i)$ for all $t\ge0$ and all $i\le-K$;
\item $V(t,-K)\,V(t,-K+1)=0$ for all $t$; \eqanchor{$\ast$}{eq:ast}
\item if $V(t,-K)=0$ then $u_1(t)=V(t,-K+1)$.
\end{enumerate}
\end{nthm}

\begin{proof}
The sum converges in $\mathbb F_2[[y]]$: $\sigma_j(s)\ne0$ requires $j\ge-s$ (light cone), so the exponent $j+s+1$ is $\ge1$, and it is $\ge s+1-K$.
By the Green decomposition in row form, $\mathrm{Row}_{s+1}=\Lambda\,\mathrm{Row}_s+\sum_j\sigma_j(s)y^j$, so $\mathrm{Row}_T=\Lambda^T+\sum_{s<T}\Lambda^{T-1-s}\sum_j\sigma_j(s)y^j$. Multiply by $y^T$: $D_T:=y^T\mathrm{Row}_T=(1+y+y^2)^T\Phi_T$, where $\Phi_T$ is the part of $\Phi$ with $s<T$. Since $\Phi-\Phi_T\in y^{T+1-K}\mathbb F_2[[y]]$, $D_T\equiv(1+y+y^2)^T\Phi\pmod{y^{T+1-K}}$. A cell $i\le-K$ has exponent $i+T\le T-K$ in $D_T$. This proves 1.
The cell $-K$ is an OR cell: $W(t+1)=x_{-K-1}(t)+(W(t)\vee u_1(t))$. $V$ follows Rule 150: $V(t+1,-K)=V(t,-K-1)+V(t,-K)+V(t,-K+1)$. The left sides agree, and $x_{-K-1}=V(\cdot,-K-1)$, $W=V(\cdot,-K)$ by 1. Hence $W\vee u_1=W+V(\cdot,-K+1)$. If $W=1$ this gives $V(t,-K+1)=0$; if $W=0$ it gives $u_1=V(t,-K+1)$.
\end{proof}

So the left exterior of a strip sees all firings only through one virtual initial condition $\Phi$; this is Corollary~\ref{cor:2.5} in row language, with $\Phi$ in closed form and the constraint $(\ast)$. No assumption on the centre column is made, and $S$ need not lie in $\mathbb Z_{<0}$. The constraint $(\ast)$ alone is weak: in a count reproduced in the audit, 130 finite seeds of degree $\le16$ (66 of degree $\le14$) satisfy the analogue of $(\ast)$ for the two edge columns at all times checked (1024 steps), so $(\ast)$ by itself cannot give a contradiction.

\begin{nthm}[constant centre implies a finite seed]{Proposition}{6.5}{prop:6.5}
Let $S\subset\mathbb Z_{<0}$ with $\min S=-K$ and suppose $c(t)=\kappa$ for $t\ge N$. Then
\[
\Pi(y):=(1+y+y^2)^N\,\Phi(y)
\]
is a polynomial of degree $\le2N$ with $\Pi(0)=1$. Consequently, for $t\ge N$, $V(t)=\Lambda^{t-N}\,y^{-N}\Pi(y)$: from time $N$ on the left exterior is the Rule 150 evolution of a finite seed sitting on the cells $[-N,N]$.
\end{nthm}

\begin{proof}
Let $T=2^M+N$. By Corollary~\ref{cor:6.2} the coefficients of $D_T$ at exponents $j\in(2N,2^M)$ vanish. By the proof of Proposition~\ref{prop:6.4}, $D_T\equiv(1+y+y^2)^T\Phi\pmod{y^{T+1-K}}$, and $(1+y+y^2)^{2^M}=1+y^{2^M}+y^{2^{M+1}}\equiv1\pmod{y^{2^M}}$. Hence the coefficients of $(1+y+y^2)^N\Phi$ at exponents in $\bigl(2N,\min(2^M,2^M+N+1-K)\bigr)$ vanish, for every large $M$.
\end{proof}

This is information about the edge column $x_{-K}$ that does not depend on $K$: under the hypothesis, there are at most $2^{2N}$ candidates for the whole left exterior.

\begin{nthm}{Proposition}{6.6}{prop:6.6}
Let $S\subset\mathbb Z_{<0}$, $\min S=-K$, $K\ge2$, and $-K+1\in S$. Suppose $c(t)=\kappa$ for $t\ge N$, and write $\Pi=(1+y+y^2)^s\,\Pi'$ with $(1+y+y^2)\nmid\Pi'$. Then $s\le N-K+1$.
\end{nthm}

\begin{proof}
Put $q=N-K+1$ and suppose $s\ge q+1$. Write $b=\Pi$, $b'=\Pi'$. At time $t=N+\tau$ the value $V(t,-N+i)$ is the coefficient of $y^{\,i+\tau}$ in $(1+y+y^2)^\tau b$ (zero for negative exponents). The cells $-K-1,-K,-K+1,-K+2$ correspond to $i=q-2,q-1,q,q+1$.
\begin{enumerate}
\item Let $\tau_M=2^M-1-s$ with $M$ large. Then $(1+y+y^2)^{\tau_M}b=(1+y+y^2)^{2^M-1}b'=(1+a+a^2)\,g$ with $a=y^{2^M}$ and $g=b'(1+y)/(1+y^3)$. For $\deg b'<e<2^M$ the coefficient at $y^e$ is $\theta_e:=\sigma_{e\bmod3}+\sigma_{(e-1)\bmod3}$, where $\sigma_r=\sum_{d\equiv r\ (3)}b'_d$. Since $b'(\omega)=(\sigma_0+\sigma_2)+(\sigma_1+\sigma_2)\omega$ for a primitive cube root of unity $\omega$, the hypothesis $(1+y+y^2)\nmid b'$ says that $\sigma_0,\sigma_1,\sigma_2$ are not all equal. As $\theta_0+\theta_1+\theta_2=0$, the 3-periodic sequence $\theta$ has exactly two 1's per period.
\item At time $N+\tau_M$ the three columns $-K-1,-K,-K+1$ have exponents $E-2,E-1,E$ with $E=q+2^M-1-s\le2^M-2$. So $\bigl(V_{-K-1},V_{-K},V_{-K+1}\bigr)=(\theta_{E-2},\theta_{E-1},\theta_E)\in\{110,101,011\}$. Since $2^M\bmod3$ alternates with the parity of $M$, if the triple is $(A,B,C)$ for one parity it is $(B,C,A)$ for the other.
\item $(\ast)$ forbids $011$ for both parities. So $(A,B,C)=110$ for one parity and the triple is $101$ for the other.
\item Take $M$ of the parity with triple $101$ and $t_0=N+\tau_M$: $V(t_0,-K)=0$ and $V(t_0,-K+1)=1$, so $u_1(t_0)=1$ by Proposition~\ref{prop:6.4}(3). The cell $-K+1$ is an OR cell: $u_1(t_0+1)=W(t_0)+\bigl(u_1(t_0)\vee u_2(t_0)\bigr)=0+1=1$. On the other hand $V(t_0+1,-K)=1+0+1=0$, so again by Proposition~\ref{prop:6.4}(3), $u_1(t_0+1)=V(t_0+1,-K+1)=V(t_0,-K)+V(t_0,-K+1)+V(t_0,-K+2)=1+V(t_0,-K+2)$. Hence $V(t_0,-K+2)=0$.
\item The cell $-K+2$ has exponent $E+1\le2^M-1$, still in the range of step 1, so $V(t_0,-K+2)=\theta_{E+1}=\theta_{E-2}=1$. Contradiction.
\end{enumerate}
\end{proof}

In the boundary case $s=q$ the exponent $E+1$ equals $2^M$ and the value becomes $\theta_{E+1}+b'_0=0$: no contradiction. The proof stops exactly at this threshold.

\begin{nthm}{Theorem}{12}{thm:12}
Let $S\subset\mathbb Z_{<0}$ with $\min S=-K$, $K\ge2$, and $-K+1\in S$; the other cells of $\{-K+2,\dots,-1\}$ are arbitrary (the full strip is included). From a single seed, the centre column of $M(S)$ is not constant from time $N$ on, for any $N\le K-2$.
\end{nthm}

\begin{proof}
If it were, Proposition~\ref{prop:6.6} would give $0\le s\le N-K+1<0$.
\end{proof}

The complete list of hypotheses used: single seed; cells $\ge0$ follow Rule 150 (for Lemma~\ref{lem:6.1} and Corollary~\ref{cor:6.2}); $-K=\min S$ is an OR cell (for $(\ast)$); $-K+1$ is an OR cell (step 4); $K\ge2$. Nothing is used about $u_2$.

\textbf{Scope of Theorem~\ref{thm:12}.} The argument is one argument for all $K$, and in this sense independent of the width. But the statement excludes only pre-periods $N\le K-2$ and only period 1. Since the pre-period is not bounded a priori, Theorem~\ref{thm:12} does not give ``not eventually constant'' for any single $K$. It says that the time after which the centre column could become constant must grow with the width. The model $S=\{-2\}$ is a genuine control: there $K=2$, $N=0\le K-2$, the centre column is constant, and the hypothesis $-K+1=-1\in S$ fails; in the frame of the proof $b=1$, $q=-1$, steps 1 to 3 hold, and the proof stops exactly at step 4.

\begin{nthm}[necessary conditions for $N=K-1$]{Proposition}{6.7}{prop:6.7}
In the situation of Proposition~\ref{prop:6.6} with $N=K-1$: $(1+y+y^2)\nmid\Pi$; $\Pi_0=\Pi_1=\Pi_2=1$; and $\sigma_0=\sigma_2\ne\sigma_1$ for the class sums $\sigma_r=\sum_{d\equiv r\,(3)}\Pi_d$.
\end{nthm}

\begin{proof}
$s\le q=0$ by Proposition~\ref{prop:6.6}. Here the cells $-K,-K+1$ correspond to $i=-1,0$. At $\tau=1$ their values are $\Pi_0$ and $\Pi_0+\Pi_1$, and $(\ast)$ gives $\Pi_1=1$. At $\tau=2$ they are $\Pi_1$ and $\Pi_0+\Pi_2$, and $(\ast)$ gives $\Pi_2=1$. For the class sums, steps 1 to 3 of the previous proof remain valid for $s=q=0$ (now $E=2^M-1<2^M$); for $M$ even the triple is $(\theta_1,\theta_2,\theta_0)$ and must be $110$, i.e. $\sigma_0=\sigma_2\ne\sigma_1$.
\end{proof}

\begin{nrem}[computer-assisted; $N=K-1$ for $K\le40$]{Computation}{6.8}{comp:6.8}
Every seed $b$ with $b(0)=1$ and degree $\le78$ is inconsistent, within finitely many steps, with the two requirements ``cell $-K$ is an OR cell'' and ``cell $-K+1$ is an OR cell'' (with $u_2$ and the initial state left free); in the language of Section~\ref{sec:6.6}, it is edge-inconsistent at offset 0. Since for $N=K-1$ the seed is $\Pi$, with $\Pi(0)=1$ and degree $\le2K-2$ (Proposition~\ref{prop:6.5}), it follows that for $K\le40$, in the situation of Theorem~\ref{thm:12}, the centre column is not constant from time $N=K-1$ on either. As a column that is constant from an earlier time is also constant from time $K-1$, the computation alone excludes every $N\le K-1$ for these $K$. Five programs were used, each an exhaustive search over prefixes of the seed: the original tree search (\nolinkurl{tur9/fable/sanit.py}, all seeds of degree $\le34$); an independently written tree search by an independent auditor (\nolinkurl{tur9/denetci/d4_agac.py}, run up to degree $\le50$); a tree search written in the referee check of this paper without the earlier code (\nolinkurl{makale/hakem/agac.py}, degree $\le40$); and two later programs restricted to $b(0)=1$, namely \nolinkurl{ultra/sanA/hizli2.py} (degree $\le78$; 188 279 750 nodes; the latest inconsistency occurs at time 191, for degree 64) and the auditor's breadth-first search \nolinkurl{ultra/sanA/denetci/d2_bfs.py} (degree $\le88$; 1 911 764 938 nodes; latest inconsistency at time 191). So the statement rests on five programs for $K\le18$, four for $K\le21$, three for $K\le26$, two for $K\le40$, and on one program only for $41\le K\le45$. A seed-by-seed brute-force cross-check exists for degree $\le14$ only. By Lemma~\ref{lem:6.15} each single seed is decided within $2n$ steps ($n$ the least power of two $\ge\deg b+2$); that the searches cover all seeds rests on the programs.
\end{nrem}

\begin{nrem}[computer-assisted; full strips $K=8,\dots,13$]{Computation}{6.9}{comp:6.9}
For the full strips with $K=8,\dots,13$ a variant of the search of Theorem~\ref{thm:3}, specialised to a constant centre, terminates for both values of the constant (termination steps for $\kappa=0/1$: $K=8$: 34/146; $9$: 44/108; $10$: 270/143; $11$: 147/284; $12$: 426/730; $13$: 610/1002). Hence the centre column of these strips is not eventually constant. $K=8,\dots,12$ were confirmed by a separately written program; $K=13$ was not. Together with Computation~\ref{comp:4.1}, eventual constancy is excluded for the full strips $2\le K\le13$.
\end{nrem}

\textbf{Observations (numerical).} In the 255 models with $K=2,\dots,9$ that satisfy the hypotheses of Theorem~\ref{thm:12}, the centre column changes at some time in $[K-2,18]$ in every case. In the searches of Computation~\ref{comp:6.8} the last inconsistency occurs shortly after the first power of two above the degree (around $2^M+2^{M-1}$). Lemma~\ref{lem:6.15} proves part of this: an inconsistent seed is detected by time $2n$.

\subsection{\texorpdfstring{Periods $2^r$ with small pre-period}{Periods 2r with small pre-period}}\label{sec:6.5}

Theorem~\ref{thm:12} extends to all periods that are powers of two, with the same restriction on the pre-period. Throughout this subsection $S\subset\mathbb Z_{<0}$ has a least element $-K$, the notation is that of Section~\ref{sec:6.4}, and we assume
\begin{equation*}\tag{6.2}\label{eq:6.2}
c(t+p)=c(t)\quad\text{for } t\ge N,\qquad p=2^r,\ r\ge0.
\end{equation*}
Then $i_j=c(j)+c(j-1)$ is periodic for $j\ge N+1$; let $\iota$ be the two-sided $p$-periodic sequence with $\iota_j=i_j$ for $j\ge N+1$. We write $\Delta_M=3\cdot2^M$.

\begin{nthm}[return along $3\cdot2^M$]{Lemma}{6.10}{lem:6.10}
Assume \eqref{eq:6.2} and let $M\ge r+1$. Then $x_{-1}(s+\Delta_M)=x_{-1}(s)$ for $N\le s\le2^{M+1}-2$. Consequently, whatever the rules of the negative cells,
\[
x(t+\Delta_M,-m)=x(t,-m)\qquad\text{for } t\ge N,\ m\ge1,\ t+m\le2^{M+1}-1 .
\]
\end{nthm}

\begin{proof}
By \eqref{eq:2.8}, $x_{-1}(s)=c(s+1)+\sum_{0\le j\le s}i_j\,e(s+1-j)$. The difference $x_{-1}(s+\Delta_M)+x_{-1}(s)$ consists of three parts. The part $c(s+1+\Delta_M)+c(s+1)$ vanishes because $s+1\ge N$ and $p\mid\Delta_M$.\par (a) The part $\sum_{0\le j\le s}i_j\bigl(e(d+\Delta_M)+e(d)\bigr)$ with $d=s+1-j\in[1,2^{M+1}-1]$ vanishes: if $v_2(d)<M$ then $v_2(d+\Delta_M)=v_2(d)$; if $v_2(d)=M$ then $d=2^M$ and $d+\Delta_M=2^{M+2}$, of the same parity of valuation; $v_2(d)>M$ is impossible.\par (b) The part $\sum_{s<j\le s+\Delta_M}i_je(s+\Delta_M+1-j)$ has $j\ge N+1$, so it equals $\sum_{d=1}^{\Delta_M}\iota_{s+1-d}\,e(d)$. On a residue class $d\equiv x\not\equiv0\pmod p$ both $e(d)$ (since $v_2(d)=v_2(x)<r$) and $\iota_{s+1-d}$ are constant, and the class has $\Delta_M/p=3\cdot2^{M-r}$ elements, an even number because $M>r$. On the class $d=pk$, $1\le k\le n:=3\cdot2^{m}$ with $m=M-r\ge1$, the factor $\iota$ is constant and $e(pk)=[v_2(k)\equiv r\ (2)]$. The number of $k\le n$ with $v_2(k)$ even is $\sum_{i\ge0}(-1)^i\lfloor n/2^i\rfloor=3\sum_{i=0}^{m}(-1)^i2^{m-i}+(-1)^{m+1}=2^{m+1}$, and the number with $v_2(k)$ odd is $n-2^{m+1}=2^m$; both are even. So this part vanishes as well.
For the second statement: by \eqref{eq:2.7}, $x(t,-m)$ is a function (depending only on the rules of the cells $-1,\dots,-(m-1)$) of $x_{-1}(t),\dots,x_{-1}(t+m-1)$ and $c(t),\dots,c(t+m-2)$, and all these values are unchanged by $t\mapsto t+\Delta_M$ under the stated bounds.
\end{proof}

\begin{nthm}[one relation per scale]{Lemma}{6.11}{lem:6.11}
Assume \eqref{eq:6.2}, let $\Xi(y)=(1+y+y^2)^N\Phi(y)=\sum_j\xi_jy^j$ ($\xi_j=0$ for $j<0$) and $q^+=\max(1,K-N)$. For every $M\ge r+1$,
\begin{equation*}\tag{$R_M$}\label{eq:RM}
\xi_j=\xi_{j-2^M}\qquad\text{for } 2^M+2N+1\le j\le 3\cdot2^M-q^+.
\end{equation*}
\end{nthm}

\begin{proof}
By the light cone $x(N,-m)=0$ for $m>N$, so by Lemma~\ref{lem:6.10} (with $t=N$) $x(N+\Delta_M,-m)=0$ for $N<m\le2^{M+1}-1-N$. Put $T=N+\Delta_M$. In the notation of the proof of Proposition~\ref{prop:6.4}, the cell $-m$ has exponent $T-m$ in $D_T=y^T\mathrm{Row}_T$, and for $m\ge K$ we have $[y^{T-m}]D_T=[y^{T-m}](1+y+y^2)^T\Phi=[y^{T-m}](1+y+y^2)^{\Delta_M}\,\Xi$. Since $(1+y+y^2)^3=1+y+y^3+y^5+y^6$, we get $(1+y+y^2)^{\Delta_M}=1+u+u^3+u^5+u^6$ with $u=y^{2^M}$, and for $j<3\cdot2^M$ the coefficient of $y^j$ in $(1+y+y^2)^{\Delta_M}\Xi$ is $\xi_j+\xi_{j-2^M}$. So $\xi_j=\xi_{j-2^M}$ for $j=T-m$ with $\max(N+1,K)\le m\le2^{M+1}-1-N$, which is the stated range of $j$.
\end{proof}

\begin{nthm}[the virtual seed is rational]{Proposition}{6.12}{prop:6.12}
Assume \eqref{eq:6.2} and let $P_0=2^{M_0}$ with $M_0\ge r+1$ and $P_0\ge2N+q^+$. Then $\xi_j=\xi_{j-P_0}$ for all $j\ge P_0+2N+1$. Equivalently, $(1+y^{P_0})(1+y+y^2)^N\Phi(y)$ is a polynomial of degree $\le P_0+2N$. So from time $N$ on, the columns $\le-K$ are those of the Rule 150 evolution of $y^{-N}\Xi$, a configuration on the cells $\ge-N$ that consists of a finite part followed by a $P_0$-periodic tail.
\end{nthm}

\begin{proof}
Let $J_M=[2^M+2N+1,\,3\cdot2^M-q^+]$. For $M\ge M_0$ the intervals $J_M$ and $J_{M+1}$ overlap or are adjacent, because $2^M\ge2N+q^+$; hence $\bigcup_{M\ge M_0}J_M=[P_0+2N+1,\infty)$. We prove $\xi_j=\xi_{j-P_0}$ by induction on $j\ge P_0+2N+1$. Let $M\ge M_0$ be least with $j\in J_M$. If $M=M_0$ this is $(R_{M_0})$. Let $M>M_0$.\par (a) If $j\ge2^M+P_0+2N+1$, then $j-P_0\in J_M$, so $\xi_{j-P_0}=\xi_{j-P_0-2^M}$ by $(R_M)$; by induction (as $P_0+2N+1\le j-2^M<j$) $\xi_{j-2^M}=\xi_{j-2^M-P_0}$; and $\xi_j=\xi_{j-2^M}$ by $(R_M)$. Together $\xi_j=\xi_{j-P_0}$.\par (b) If $j\le2^M+P_0+2N$, apply $(R_{M-1}),(R_{M-2}),\dots,(R_{M_0})$ in turn to $j-P_0$: after subtracting $2^{M-1}+\dots+2^{m+1}=2^M-2^{m+1}$ the index lies in $[2^{m+1}-P_0+2N+1,\,2^{m+1}+2N]$, which is contained in $J_m$ (the lower end because $2^m\ge P_0$, the upper end because $2^m\ge2N+q^+$). Hence $\xi_{j-P_0}=\xi_{j-P_0-(2^M-P_0)}=\xi_{j-2^M}$, and $\xi_{j-2^M}=\xi_j$ by $(R_M)$.
\end{proof}

\begin{nthm}{Proposition}{6.13}{prop:6.13}
Let $S\subset\mathbb Z_{<0}$, $\min S=-K$, $K\ge2$, $-K+1\in S$, and $N\ge0$. Suppose $(1+y+y^2)^N\Phi=Q/(1+y^{P_0})$ with $Q\in\mathbb F_2[y]$ and $P_0$ a power of 2, and write $Q=(1+y+y^2)^sQ'$ with $(1+y+y^2)\nmid Q'$ ($Q\ne0$ because $\Phi(0)=1$). Then $s\le N-K+1$.
\end{nthm}

\begin{proof}
Let $\ell=K-N$ and suppose $s+\ell\ge2$. Let $M$ be large (how large is fixed in step 3; $M$ of both parities is used), $\tau=3\cdot2^M-1-s$ and $t_0=N+\tau$. Write $\Xi=(1+y+y^2)^N\Phi$; then $V(t,i)=[y^{\,i+t}](1+y+y^2)^{t-N}\,\Xi$ for $t\ge N$.
\begin{enumerate}
\item $(1+y+y^2)^\tau\,\Xi=(1+y+y^2)^{\Delta_M}\,G$ with $G=Q'/\bigl((1+y^{P_0})(1+y+y^2)\bigr)\in\mathbb F_2[[y]]$. Since $1+y^{P_0}=(1+y)^{P_0}$ is prime to $1+y+y^2$, partial fractions give $G=g+\alpha/(1+y^{P_0})+\beta/(1+y+y^2)$ with polynomials $g,\alpha,\beta$, $\deg\beta\le1$. So there is $e^*$ such that for $e>e^*$ the coefficient $G_e$ equals $A_e+B_e$, where $A$ is $P_0$-periodic and $B$ is the coefficient sequence of $\beta/(1+y+y^2)$. Here $\beta\ne0$ because $(1+y+y^2)\nmid Q'$, and for each of $\beta=1,y,1+y$ the 3-periodic sequence $B$ has exactly two ones per period; in particular $B_e+B_{e+1}+B_{e+2}=0$.
\item For $2^M+e^*<e<3\cdot2^M$ the coefficient of $y^e$ in $(1+u+u^3+u^5+u^6)G$ is $G_e+G_{e-2^M}=B_e+B_{e-2^M}$: the periodic part $A$ cancels because $P_0\mid2^M$. As $2^M\not\equiv0\pmod 3$, the indices $e,e-2^M,e+2^M$ represent the three classes modulo 3, so this coefficient equals $\theta_e:=B_{e+2^M}$. The sequence $\theta$ is 3-periodic with two ones per period, and it depends on $M$ only through $2^M$ mod 3, that is, through the parity of $M$; changing the parity shifts $\theta$ by one place.
\item At time $t_0$ the cells $-K-1,-K,-K+1,-K+2$ have exponents $E-2,E-1,E,E+1$ in $(1+y+y^2)^\tau\Xi$, where $E=3\cdot2^M-s-\ell$. The hypothesis $s+\ell\ge2$ gives $E+1<3\cdot2^M$; choose $M$ so large that also $E-2>2^M+e^*$, i.e. $2^{M+1}>s+\ell+e^*+2$. Then $\bigl(V(t_0,-K-1),V(t_0,-K),V(t_0,-K+1)\bigr)=(\theta_{E-2},\theta_{E-1},\theta_E)\in\{110,101,011\}$. Since $E$ mod 3 does not depend on $M$, the two parities of $M$ give two different triples (which rotation occurs depends on $2^M$ mod 3; only the difference is used).
\item By $(\ast)$ the triple $011$ is excluded for both parities. Hence one parity gives $110$ and the other gives $101$. Take $M$ of the parity giving $101$. Then $V(t_0,-K)=0$ and $V(t_0,-K+1)=1$, so $u_1(t_0)=1$ by Proposition~\ref{prop:6.4}(3), and since $-K+1$ is an OR cell, $u_1(t_0+1)=W(t_0)+\bigl(u_1(t_0)\vee u_2(t_0)\bigr)=0+1=1$. On the other hand $V(t_0+1,-K)=1+0+1=0$, so by Proposition~\ref{prop:6.4}(3) again $u_1(t_0+1)=V(t_0+1,-K+1)=V(t_0,-K)+V(t_0,-K+1)+V(t_0,-K+2)=1+\theta_{E+1}$, and $\theta_{E+1}=\theta_{E-2}=1$. So $u_1(t_0+1)=0$, a contradiction.
\end{enumerate}
\end{proof}

For a polynomial seed $\Xi=\Pi$ (take $P_0=1$ and $Q=(1+y)\Pi$) Proposition~\ref{prop:6.13} reproves Proposition~\ref{prop:6.6}. The difference lies in the time used: at the time $2^M-1-s$ of Proposition~\ref{prop:6.6} a periodic background would not cancel, at the time $3\cdot2^M-1-s$ it does.

\begin{nthm}{Theorem}{13}{thm:13}
Let $S\subset\mathbb Z_{<0}$ with $\min S=-K$, $K\ge2$, and $-K+1\in S$; the other cells of $\{-K+2,\dots,-1\}$ are arbitrary (the full strip is included). From a single seed, for no $r\ge0$ and no $N\le K-2$ is the centre column of $M(S)$ periodic with period $2^r$ from time $N$ on.
\end{nthm}

\begin{proof}
Suppose it were. Proposition~\ref{prop:6.12} gives $(1+y+y^2)^N\Phi=Q/(1+y^{P_0})$ with $Q$ a polynomial, and Proposition~\ref{prop:6.13} gives $0\le s\le N-K+1\le-1$.
\end{proof}

\paragraph{Remarks.}

\begin{enumerate}
\item \emph{The case $r=0$} is Theorem~\ref{thm:12}; the proof above is different (it uses the time $3\cdot2^M-1-s$).
\item \emph{Scope.} As for Theorem~\ref{thm:12}, only pre-periods $N\le K-2$ are excluded. What the theorem says is that a centre column that is $2^r$-periodic from time $N$ on must have $N\ge K-1$. Since the pre-period is not bounded a priori, it does not exclude a period $2^r$ for any single $K$; it does not replace Computation~\ref{comp:4.1}, and it does not remove the main obstacle of Section~\ref{sec:9}, item 1.
\item \emph{Hypotheses used:} single seed (the empty right half through \eqref{eq:2.8} in Lemma~\ref{lem:6.10}, the empty left tail through the light cone and through $\Phi$), cells $\ge0$ follow Rule 150, OR cells at $-K$ and $-K+1$. Nothing is used about $u_2$.
\item \emph{Only powers of two.} Lemma~\ref{lem:6.10} fails for periods with an odd factor: in a numerical test with $p=3,5,6,7$ the return identity failed in 54 496 of 111 100 instances (\nolinkurl{ultra/serit/denetci/}). For periods with an odd factor we do not know whether $\Phi$ is rational.
\item \emph{No positive control.} No model with $S\subset\mathbb Z_{<0}$, firing OR cells and a centre column of period $2^r>1$ is known, so Lemmas~\ref{lem:6.10}, \ref{lem:6.11} and Proposition~\ref{prop:6.12} could be tested only on synthetic data (Appendix~\ref{sec:B}), not end to end on a real example. In $M(\{-2\})$ (centre constant, $K=2$, $N=0$, $-1\notin S$) steps 1 to 3 of the proof of Proposition~\ref{prop:6.13} run as described and the proof stops at step 4.
\item \emph{Sources and literature.} Lemma~\ref{lem:6.10} re-derives the return identity of an earlier stage of the project (the conditional chain mentioned in Section~\ref{sec:9}, item 3); Proposition~\ref{prop:6.13} adapts Proposition~\ref{prop:6.6}. Proposition~\ref{prop:6.12} and the cancellation at time $3\cdot2^M-1$ were not searched for specifically (see Section~\ref{sec:1.5}); the closest item we know, \cite{Ka26}, which we read later, contains neither.
\end{enumerate}

\subsection{\texorpdfstring{The pre-period $N=K-1$ and beyond: a block lemma and an obstruction}{The pre-period N=K-1 and beyond: a block lemma and an obstruction}}\label{sec:6.6}

In this subsection we isolate what the two OR cells at the edge can and cannot give after time $N$. Fix a finite seed $b\in\mathbb F_2[y]$ (in the applications $b=\Pi$ of Proposition~\ref{prop:6.5}) and an integer offset $q$ (in the applications $q=N-K+1$, as in Proposition~\ref{prop:6.6}). For $\tau\ge0$ put
\[
W(\tau)=[y^{\,q-1+\tau}](1+y+y^2)^\tau b,\qquad V_1(\tau)=[y^{\,q+\tau}](1+y+y^2)^\tau b;
\]
by Proposition~\ref{prop:6.5} these are the values $V(N+\tau,-K)$ and $V(N+\tau,-K+1)$. We call $b$ \emph{edge-consistent at offset $q$} if there are bits $u_1(\tau),u_2(\tau)$, $\tau\ge0$, such that for all $\tau$: (i) $W(\tau)V_1(\tau)=0$; (ii) if $W(\tau)=0$ then $u_1(\tau)=V_1(\tau)$; (iii) $u_1(\tau+1)=W(\tau)+\bigl(u_1(\tau)\vee u_2(\tau)\bigr)$. By Proposition~\ref{prop:6.4}(2),(3) and the rule of the OR cell $-K+1$, in the situation of Theorem~\ref{thm:12} ($S\subset\mathbb Z_{<0}$, $\min S=-K$, $-K+1\in S$), if the centre column is constant from time $N$ on, then $\Pi$ is edge-consistent at offset $N-K+1$ (with $u_1,u_2$ the true columns $-K+1,-K+2$). This is the notion used in Computation~\ref{comp:6.8}. Since $u_2$ is free, (iii) only says that $u_1(\tau)=1$ implies $u_1(\tau+1)=W(\tau)+1$. Eliminating $u_1$: \emph{$b$ is edge-consistent if and only if the word $(W,V_1)(0)\,(W,V_1)(1)\cdots$ over the alphabet $\{00,01,10,11\}$ contains none of the factors $11$, $01\cdot00$, $01\cdot10\cdot01$.} (A symbol $01$ forces $u_1=1$ and then $u_1=1$ at the next time; a following $00$ contradicts (ii); a following $10$ forces $u_1=0$ at the time after, and a $01$ there contradicts (ii). In every other situation $u_1$ can be chosen so that the next value is free.)

\begin{nthm}[block lemma]{Lemma}{6.14}{lem:6.14}
Let $q=0$, $b(0)=1$, $d=\deg b$, and let $n=2^k\ge d+2$. Let $(A,B)(j)=(W,V_1)(j)$, which is the pair of columns $(-1,0)$ at time $j$ of the Rule 150 evolution of $b$ (seed on the cells $0,\dots,d$), and let $R(j)$ be the pair of columns $(n-1,n)$ of the same evolution. Then for all $m\ge0$ and $0\le j<n$,
\[
(A,B)(mn+j)=(A,B)(j)+o(m+1)\,R(j),
\]
where $o(m+1)=1+e(m+1)$ is the value at time $m$ of the column $-1$ of single-seed Rule 150 (by \eqref{eq:2.4}, since that column is $G_1=H/(1+z)$).
\end{nthm}

\begin{proof}
By Frobenius, $\Lambda^{mn}b=\sum_\ell x_\ell(m)\,y^{\ell n}b$, where $x_\ell(m)$ are the values of single-seed Rule 150. After $j<n$ further steps the copy $y^{\ell n}b$ occupies $[\ell n-j,\ell n+d+j]$. The columns $-1,0$ are reached only by $\ell=0$, with coefficient $x_0(m)=1$ (the centre column of Rule 150 is identically 1), contributing $(A,B)(j)$; and by $\ell=-1$, with coefficient $x_{-1}(m)=o(m+1)$, contributing the columns $(n-1,n)$ of the evolution of $b$ at time $j$, that is $R(j)$. The copy $\ell=1$ starts at $n-j\ge1$, and the copy $\ell=-2$ ends at $-2n+d+j\le d-n-1\le-3$.
\end{proof}

\begin{nthm}[exact decision]{Lemma}{6.15}{lem:6.15}
In the situation of Lemma~\ref{lem:6.14} let $X=\bigl((A,B)(j)\bigr)_{0\le j<n}$ and $Y=\bigl((A,B)(j)+R(j)\bigr)_{0\le j<n}$. The word $(A,B)(0)(A,B)(1)\cdots$ is the concatenation of blocks $Z_0Z_1Z_2\cdots$ with $Z_m=X$ if $o(m+1)=0$ and $Z_m=Y$ if $o(m+1)=1$; in particular $Z_0=X$, $Z_1=Y$. The seed $b$ is edge-consistent if and only if $X$ and $Y$ contain no forbidden factor and neither of them ends with $01\cdot10$; equivalently, if and only if the forbidden factors do not occur up to time $2n$. Every edge-inconsistent seed of degree $d$ is therefore detected by time $2n$. Moreover $Y^\infty$ is the pair of columns $(n-1,0)$ of the cyclic Rule 150 on $\mathbb Z/n$ started from $b$.
\end{nthm}

\begin{proof}
The block structure is Lemma~\ref{lem:6.14}. Every block begins with the symbol $01$: $A(0)=0$, $B(0)=b(0)=1$ and $R(0)=0$ because $d\le n-2$. A forbidden factor that crosses a block boundary must therefore end with the first symbol $01$ of the next block, and the only such factor is $01\cdot10\cdot01$ with $01\cdot10$ at the end of the previous block; the symbol $01$ forces $u_1=1$, so the constraints inside a block do not depend on the past. Both block types occur ($Z_0=X$, $Z_1=Y$), and each is followed by a further block (at times $n$ and $2n$), so the conditions are all checked by time $2n$. For the last statement: the cyclic evolution is the sum of all translates $y^{\ell n}b$, at times $j<n$ only $\ell=0,-1$ reach the columns $-1\equiv n-1$ and $0$, and $(1+y+y^2)^n\equiv1\pmod{y^n-1}$, so the cyclic evolution is $n$-periodic in time.
\end{proof}

Lemma~\ref{lem:6.14} is an application of the classical self-similarity of Rule 150 under Frobenius (and the last statement of Lemma~\ref{lem:6.15} is an application of the classical description of additive automata on a ring \cite{MOW84}); what is specific here is its use for the forbidden factors. Lemma~\ref{lem:6.15} decides consistency seed by seed with at most $2n$ steps, but it does not decide Conjecture A (Section~\ref{sec:9}, item 2) and says nothing new about any $K$.

\begin{nthm}{Corollary}{6.16}{cor:6.16}
(a) Conjecture A holds if and only if there is no $k$ and no seed $b$ with $b(0)=1$ and $\deg b\le2^k-2$ such that both (X) the free evolution is free of forbidden factors for $n=2^k$ steps and $X$ does not end with $01\cdot10$, and (Y) the $n$-periodic word $Y^\infty$ is free of forbidden factors.\par (b) A seed with $b(0)=1$ and degree $2^k-1$ is edge-inconsistent at offset 0 by time $2^k$. A seed with $b(0)=b_1=1$ (as required by Proposition~\ref{prop:6.7}) and degree $2^k-2$ is edge-inconsistent at offset 0 by time $2^k+1$.
\end{nthm}

\begin{proof}
(a) is Lemma~\ref{lem:6.15} with $n$ the least power of two $\ge\deg b+2$. (b) For $d=2^k-1$: at time $2^k$ the row is $(y^{-2^k}+1+y^{2^k})b$; the copy $y^{-2^k}b$ occupies $[-2^k,-1]$ and gives $A(2^k)=b_d=1$, the copy $b$ gives $B(2^k)=b_0=1$, and the factor $11$ occurs. For $d=2^k-2$ take $n=2^k=d+2$ in Lemma~\ref{lem:6.14}: $Y(0)=01$, and $Y(1)=(A,B)(1)+R(1)=(b_0,\,b_0+b_1)+(b_{d},0)=(0,b_1+1)=(0,0)$, so the factor $01\cdot00$ occurs at the times $2^k,2^k+1$.
\end{proof}

Neither condition in (a) suffices alone (numerical, \nolinkurl{ultra/sanA/}, reproduced by the auditor): the seed $1+y+y^2$ gives a word $Y^\infty$ on $\mathbb Z/8$ free of forbidden factors but is inconsistent in the free evolution at time 5, and among the seeds of degree 30 there are 152 that satisfy (X).

\begin{nrem}[exact decision at any depth; an obstruction for $N\ge K$]{Remark}{6.17}{rem:6.17}
\par (a) \emph{Exact decision.} For any finite seed $b$ and any offset $q$, Lemmas~\ref{lem:2.1} and \ref{lem:2.3} show that every column of the Rule 150 evolution of $b$ is, for $\tau\ge0$, a constant plus $\sum_{r\in R}e(\tau+r)$ over a finite set $R\subset[1,R_{\max}]$ (write $H^k=P_k+Q_kF$ with $F=(1+z)E/z$, $F^2=(1+z^{-1})(F+1)$ and $P_k,Q_k\in\mathbb F_2[z^{-1}]$). Hence, on blocks of length $L_0=2^m>R_{\max}+1$, the edge data consist of two fixed block words arranged according to $e(L_0u)$, and consistency with OR cells at $-K,\dots,-K+j$ (``depth $j$''; $u_{j+1}$ free; depth $j$ requires $K\ge j+1$) is decided exactly by composing relations on $2^j$ states along the recursion $e(2^k(r-1)+s)=e(s)$ $(0<s<2^k)$, $e(2^kr)=e(r)+[k\text{ odd}]$, until the data repeat, which happens because the data range over a finite set (the pairs of relations on $2^j$ states together with $k$ mod 2). For $q=0$ and depth 1 this is Lemma~\ref{lem:6.15}. This is an application of the standard fact that columns of linear cellular automata are automatic \cite{AHPPS97,RY15}, used here only as a tool (\nolinkurl{ultra/kopru}, audited).\par (b) \emph{Obstruction.} For $N\ge K$ the two OR cells at the edge cannot give a contradiction after time $N$. Take $N=K$ (offset $q=1$) and $\Pi=1+y^2$, which satisfies the conditions of Propositions~\ref{prop:6.5} and \ref{prop:6.6} ($\deg\Pi\le2N$, $\Pi(0)=1$, $(1+y+y^2)\nmid\Pi$). Then $W=G_0+G_2=(1+H^2)/(1+z)=H/z$ by \eqref{eq:2.3} and $V_1=G_1+G_1=0$, and $u_1\equiv0$, $u_2=W$ satisfy (i) to (iii) for all $\tau$. For $N>K$ the seed $(1+y+y^2)^{N-K}(1+y^2)$, which is the same orbit started $N-K$ steps later, does the same. This uses neither the constancy of the centre column nor the linear right half, so it does \textbf{not} say that $\Pi=1+y^2$ can occur in an actual model; it says that an argument confined to the two edge cells after time $N$ is insufficient for $N\ge K$. Deeper OR cells eliminate more seeds but, in the computations, not all: by the procedure of (a), $1+y^2$ ($q=1$) is consistent at depths $1,\dots,9$ and inconsistent at depth 10 (at time 43), and $1+y^2+y^4+y^6+y^8$ ($q=3$) is consistent at depths $\le11$ (two programs) and $\le12$ (one program); for degree $\le9$ and depth 1 the numbers of consistent seeds for $q=-1,0,1,2,3,4$ are $0,0,2,4,13,23$ (two programs; with $b(0)=1$, for $q=1,2,3,4$: $2,3,9,11$; for $q\ge2$ the conditions at times before $N$ were not checked). Whether some seed is consistent at every depth is not known.
\end{nrem}

\section{The limit of the strips}\label{sec:7}

Let $c_K$ be the centre column of the full strip $\{-K,\dots,-1\}$, $c_\infty$ that of the half model $M(\mathbb Z_{<0})$, $c_{\pm K}$ that of the two-sided strip $\{-K,\dots,K\}$, and $c_R$ that of Rule 30.

\begin{nthm}{Proposition}{7.1}{prop:7.1}
For every $K\ge1$:\par (a) $c_K(t)=c_\infty(t)$ for $t\le2K+2$, and $c_K(2K+3)=1+c_\infty(2K+3)$;\par (b) $c_{\pm K}(t)=c_R(t)$ for $t\le2K+2$, and $c_{\pm K}(2K+3)=1+c_R(2K+3)$.
\end{nthm}

\begin{proof}
Two models $M(S)$, $M(S')$ can produce different values only at a cell $j\in S\triangle S'$ at which $x_j=x_{j+1}=1$.\par (a) The two models have the same rule at the cells $\ge-K$ and differ at every cell $\le-K-1$.
\begin{enumerate}
\item \emph{Left edge.} In every model $x(t,-t)=1$. Let $d_1(t)=x(t,-t+1)$; $d_1(1)=x(1,0)=1$, and $d_1(t+1)$ is computed by the rule of the cell $-t$ as $0+f_{-t}(1,d_1(t))$, which is $1$ if $-t$ is an OR cell.
\item Up to time $K$ the neighbourhoods of the cells $\le-K-1$ are empty or $(0,0,1)$, on which the two rules agree. So the two orbits coincide up to time $K+1$.
\item At time $K+1$ the cell $-K-1$ is 1 (edge) and the cell $-K$ is $d_1(K+1)=1$, because $-K$ is an OR cell in both models. At time $K+2$ the cell $-K-1$ is $0+(1\vee1)=1$ in the half model and $0+1+1=0$ in the strip; the cell $-K-2$ is 1 in both, and the cells further left are 0 in both. So at time $K+2$ the set of cells where the two orbits differ is exactly $\{-K-1\}$.
\item \emph{Propagation.} If $r$ is the rightmost cell where the orbits differ at some time and $r+1\ge-K$, then the cell $r+1$ has the same rule in both models and sees a difference only in its left input, in which both rules are linear; so at the next time the orbits differ at $r+1$ and agree to the right of it. The front moves right by exactly one cell per step and reaches the centre at time $(K+2)+(K+1)=2K+3$, where it flips the centre bit; before that the centre columns agree.
\end{enumerate}
(b) On the left the argument is the same (the models differ at the cells $\le-K-1$ and agree on $[-K,K]$). On the right they differ at the cells $\ge K+1$; there $x_j=x_{j+1}=1$ happens at time $K+2$ at the earliest, so a difference appears at time $K+3$ at the earliest, at cells $\ge K+1$, and moves left at speed at most 1; at time $2K+2$ it is confined to cells $\ge2$. So at time $2K+3$ the centre cell, which has the same rule in both models, sees a difference in its left input only, and the centre bit is flipped.
\end{proof}

\paragraph{Remarks.}

\begin{enumerate}
\item The proof of (a) uses only $-K\in S$, not that the strip is full; and the statement also holds for $K=0$ (noted in the audit, which checked $K=0,\dots,150$ and 256 random sets with gaps numerically).
\item \emph{The limit of one-sided strips is the half model, not Rule 30.} The centre columns of Rule 30 and of the half model differ already at $t=2$ (the row at $t=1$ is $111$; the centre becomes $1+(1\vee1)=0$ in Rule 30 and $1+1+1=1$ in the half model). Rule 30 is the limit of the two-sided strips.
\item The complementation occurs at the single time $2K+3$; afterwards the two centre columns agree about half of the time (numerical).
\item \emph{No transfer of non-periodicity.} The convergence is pointwise, and ``not eventually periodic'' is not preserved under pointwise limits: every finite prefix can be continued periodically. (Section~\ref{sec:5.2} contains an explicit example of non-periodic models with a periodic limit.) So results for individual widths $K$, such as Theorems~\ref{thm:1} and \ref{thm:2}, cannot reach the half model or Rule 30 by letting $K\to\infty$. An argument that is uniform in $K$ would be needed, and even that would have to be of a kind that survives the limit.
\item Proposition~\ref{prop:7.1} is a light-cone and permutivity argument. It is very likely known; we did not find it stated (short search).
\end{enumerate}

\section{An OR cell at cell 1 with a linear left half}\label{sec:8}

In Sections~\ref{sec:3}, \ref{sec:4} and \ref{sec:6} the right half is linear and all OR cells lie to the left of the centre. Here the roles are exchanged: the left half is linear, and the OR sits at the right neighbour of the observed cell, where the ``latch'' of Condrey's argument \cite{C26} is available (Section~\ref{sec:1.5}; the latch is not specific to the OR, see Remark 8 below); the same property of the OR, read at cell 0, is the ``echo law'' of \cite{Ka26} (Lemma~\ref{lem:3.1} there, attributed to an earlier source). Because Rule 30 is not mirror symmetric, this class is not the mirror image of the classes treated before, and the results of the two sides do not imply each other. We work with the following hypothesis.

\textbf{(H)} The cells $i\le0$ follow Rule 150, the cell 1 follows Rule 30, and the cells $i\ge2$ follow arbitrary rules (they are used only in Corollary~\ref{cor:8.7} and, from Lemma~\ref{lem:8.16} on, in Section~\ref{sec:8.1}). Initially $x_i(0)=0$ for $i<0$ and $x_0(0)=1$; the values $x_i(0)$, $i\ge1$, are arbitrary.

Every $M(S)$ with $1\in S\subseteq\mathbb Z_{\ge1}$, started from a single seed, satisfies (H).

\begin{nthm}{Theorem}{14}{thm:14}
Assume (H), and let the centre column $c=x_0$ be eventually periodic: $c(t+p)=c(t)$ for $t\ge T$. If $8\nmid p$, then $c$ is eventually constant 1. More precisely, if $p=2^ab$ with $b$ odd and the tail of $c$ is not constant, then $a\ge3$, and the tail changes (defined below) do not meet every residue class modulo $2^a$.
\end{nthm}

\emph{Notation.} $c(t)=x_0(t)$, $d(t)=x_1(t)$, $i_t=c(t)+c(t-1)$ with $c(-1)=0$ (so $i_0=1$), $I=(1+z)C$; $o(n)=1$ if $n\ge1$ and $v_2(n)$ is odd, $o(n)=0$ otherwise, as in \eqref{eq:3.6}, so that $\sum_n o(n)z^n=E^2$ (Section~\ref{sec:2.1}). For $t\ge1$ put $s(t)=d(t-1)$.

\begin{nthm}[side equation]{Lemma}{8.1}{lem:8.1}
Under (H), $zX_1=1+(1+E^2)\,I$, that is,
\begin{equation*}\tag{8.1}\label{eq:8.1}
s(t)=i_t+\sum_{0\le j<t}i_j\,o(t-j)\qquad(t\ge1).
\end{equation*}
\end{nthm}

\begin{proof}
The cells $\le-1$ are linear, start empty and are driven only by $c$; their columns are $X_{-i}=H^iC$, because these series satisfy the recursion $X_{-i}=z(X_{-i-1}+X_{-i}+X_{-i+1})$ ($i\ge1$, $X_0=C$) by $H=z(1+H+H^2)$, and the recursion determines the columns from the empty initial state. Cell 0 follows Rule 150 and $c(0)=1$, so $C=1+z(HC+C+X_1)$. As in the proof of Lemma~\ref{lem:2.9}, $HC=C+IE/z$, hence $zX_1=1+C+IE$. Finally $C=I/(1+z)=I(1+E+E^2)$ by \eqref{eq:2.1}.
\end{proof}

This is the mirror image of \eqref{eq:2.8}; it uses the empty left tail and $x_0(0)=1$.

\begin{nthm}[latch]{Lemma}{8.2}{lem:8.2}
If $d(t)=1$ then $d(t+1)=1+c(t)$. Equivalently, $s(t)=1$ implies $s(t+1)=1+c(t-1)$.
\end{nthm}

\begin{proof}
$d(t+1)=c(t)+\bigl(1\vee x_2(t)\bigr)$.
\end{proof}

\begin{nthm}{Lemma}{8.3}{lem:8.3}
Let $A\subset\mathbb Z_{\ge0}$ be finite.\par (a) (Translation.) If $j^*\in A$, $2^M>\max A$ and $u\ge1$ is odd, then $\sum_{j\in A}o(j^*+2^Mu-j)=\gamma+[M\text{ odd}]$ with $\gamma$ independent of $M$ and $u$.\par (b) (Local constancy.) If $t_0>\max A$ and $2^M>t_0$, then $\sum_{j\in A}o(t_0+2^Mn-j)$ does not depend on $n\ge0$.
\end{nthm}

\begin{proof}
(a) For $j\ne j^*$, $0<|j^*-j|<2^M$, so $v_2(j^*-j+2^Mu)=v_2(j^*-j)$; the term $j=j^*$ is $o(2^Mu)=[M\text{ odd}]$. (b) $1\le t_0-j\le t_0<2^M$, so $v_2(t_0-j+2^Mn)=v_2(t_0-j)$.
\end{proof}

\emph{Setting for the proof of Theorem~\ref{thm:14}.} Let $c(t+p)=c(t)$ for $t\ge T$, $p=2^ab$, $b$ odd. Then $i_t$ is $p$-periodic for $t\ge T+1$; let $\tilde\imath$ be the two-sided $p$-periodic sequence with $\tilde\imath_t=i_t$ for $t\ge T+1$. An integer $j$ with $\tilde\imath_j=1$ is a \emph{tail change}. A residue class modulo $2^a$ is \emph{wild} if it contains a tail change and \emph{rigid} otherwise; $\mathcal W\subseteq\mathbb Z/2^a$ denotes the set of wild classes, and we speak of the class of an integer $t$ (its residue mod $2^a$). Let $J=\{j\le T:i_j=1\}$, so $0\in J$, and $\kappa(t)=\sum_{j\in J}o(t-j)$. For $t>T$, \eqref{eq:8.1} reads
\begin{equation*}\tag{8.2}\label{eq:8.2}
s(t)=\tilde\imath_t+\kappa(t)+F(t),\qquad F(t)=\sum_{T<j<t}\tilde\imath_j\,o(t-j).
\end{equation*}
Let $\Pi_p=(1+z^p)I$; it is a polynomial of degree $\le T+p$, nonzero because its constant term is $i_0=1$. Let $J'$ be its support and $\kappa'(t)=\sum_{j\in J'}o(t-j)$. Multiplying $zX_1=1+(1+E^2)I$ by $1+z^p$ and comparing coefficients of $z^t$, $t>T+p$:
\begin{equation*}\tag{8.3}\label{eq:8.3}
s(t)+s(t-p)=\kappa'(t)\qquad(t>T+p).
\end{equation*}
By Lemma~\ref{lem:8.3}(a), applied to $J$ and to $J'$, neither $\kappa$ nor $\kappa'$ is eventually constant.

\begin{nthm}[rigid and wild classes]{Lemma}{8.4}{lem:8.4}
Let $t_1>T$, $M>a$ with $2^M>t_1$, $L=2^Mb$, and $f(n)=s(t_1+Ln)$, $n\ge0$. If the class of $t_1$ is rigid, $f$ is constant; if it is wild, $f$ is not constant.
\end{nthm}

\begin{proof}
Along $t=t_1+Ln$ the term $\tilde\imath_t$ is constant ($p\mid L$) and $\kappa(t)$ is constant by Lemma~\ref{lem:8.3}(b). In $F(t)$ substitute $k=t-j$: $F(t)=\sum_{k=1}^{t-T-1}w(k)\,o(k)$ with $w(k)=\tilde\imath_{t_1-k}$, a $p$-periodic sequence independent of $n$. Hence $f(n+1)+f(n)=\Delta_n:=\sum_{k\in B_n}w(k)\,o(k)$, where $B_n$ is a block of $L$ consecutive integers. Fix a residue $x$ mod $p$ with $w(x)=1$; the block contains $L/p=2^{M-a}$ integers $k\equiv x$. If $2^a\nmid x$, then $v_2(k)=v_2(x)$ for all of them and their contribution is $2^{M-a}o(x)$, which is even. If $2^a\mid x$, then $k/2^a$ runs through a complete residue system modulo $2^{M-a}$ (because $b$ is odd); in such a system the number of elements with $v_2=i$ is $2^{M-a-i-1}$ for $i<M-a$, which is even except for $i=M-a-1$, and one element is divisible by $2^{M-a}$. So the contribution is $[M\text{ even}]+o(k_x(n))$, where $k_x(n)$ is the unique element of $B_n$ with $k\equiv x\pmod p$ and $2^M\mid k$; as $B_n$ moves by $L=2^Mb$, $k_x(n)=2^M(g_x+bn)$ with integers $g_x$ that are distinct for distinct $x$. Therefore
\[
\Delta_n=|X|\,[M\text{ even}]+\sum_{x\in X}o\bigl(2^M(g_x+bn)\bigr),\qquad X=\{x\bmod p:\ 2^a\mid x,\ w(x)=1\}.
\]
Now $X=\varnothing$ if and only if no tail change is congruent to $t_1$ modulo $2^a$, i.e. if and only if the class of $t_1$ is rigid; then $\Delta_n=0$ for all $n$. If $X\ne\varnothing$, pick $x^*\in X$ and, for large $N'$, choose $n$ with $v_2(g_{x^*}+bn)=N'$ (possible since $b$ is odd). For $x\ne x^*$, $v_2(g_x+bn)=v_2(g_x-g_{x^*})$ once $2^{N'}>|g_x-g_{x^*}|$, while the term of $x^*$ is $[M+N'\text{ odd}]$. So $\Delta_n$ takes different values for $N'$ and $N'+1$, and $f$ is not constant.
\end{proof}

\begin{nthm}[two prohibitions]{Lemma}{8.5}{lem:8.5}
Let $t_0>T+p$.\par (C1) If the class of $t_0$ is wild, then $(\kappa'(t_0),\kappa'(t_0+1))\ne(0,1)$.\par (C2) If the class of $t_0+1$ is wild, then $(\kappa'(t_0),\kappa'(t_0+1))\ne(1,0)$.
\end{nthm}

\begin{proof}
Take $M>a$ with $2^M>t_0+1$, $L=2^Mb$ and $t=t_0+Ln$. By Lemma~\ref{lem:8.3}(b) (with $A=J'$, $\max J'\le T+p<t_0$) the values $\kappa'(t),\kappa'(t+1)$ do not depend on $n$; neither does $\lambda:=1+c(t-1)$, and $c(t-1)=c(t-1-p)$.\par (C1) Suppose $(\kappa'(t_0),\kappa'(t_0+1))=(0,1)$. By \eqref{eq:8.3}, $s(t)=s(t-p)$ and $s(t+1)\ne s(t+1-p)$. If $s(t)=1$, then $s(t-p)=1$ and the latch gives $s(t+1)=\lambda=s(t+1-p)$, which is false. So $s(t_0+Ln)=0$ for all $n$, contradicting Lemma~\ref{lem:8.4} for the wild class of $t_0$.\par (C2) Suppose $(\kappa'(t_0),\kappa'(t_0+1))=(1,0)$. Then exactly one of $s(t),s(t-p)$ is 1, and the latch makes the following value of that one equal to $\lambda$; since $\kappa'(t+1)=0$, $s(t+1)=s(t+1-p)$, so both equal $\lambda$. Thus $s(t_0+1+Ln)$ is constant in $n$, contradicting Lemma~\ref{lem:8.4} for the wild class of $t_0+1$.
\end{proof}

\begin{nthm}[three helpers]{Lemma}{8.6}{lem:8.6}
Let $\varepsilon$ be a rigid class.\par (B) If $\varepsilon+1$ is wild, then $s(t)=0$ for all $t>T$ in the class $\varepsilon$.\par (A) If $\varepsilon-1$ is wild, then $s(t)=1+c(t-2)$ for all $t\ge T+2$ in the class $\varepsilon$.\par (N) If (A) or (B) applies, then the class $\varepsilon$ contains no change at all: $i_j=0$ for every $j\ge0$ in the class $\varepsilon$, the pre-period included.
\end{nthm}

\begin{proof}
Throughout take $M>a$ large and $L=2^Mb$.\par (B) Suppose $s(t_0)=1$ with $t_0>T$ in the class $\varepsilon$. By Lemma~\ref{lem:8.4} (rigid), $s(t_0+Ln)=1$ for all $n$, and by the latch $s(t_0+1+Ln)=1+c(t_0-1+Ln)=1+c(t_0-1)$ for all $n$. This contradicts Lemma~\ref{lem:8.4} for the wild class of $t_0+1$.\par (A) The class of $t-1$ is wild, so by Lemma~\ref{lem:8.4} there is $n$ with $s(t-1+Ln)=1$, and the latch gives $s(t+Ln)=1+c(t-2+Ln)=1+c(t-2)$. By Lemma~\ref{lem:8.4} (rigid), $s(t)=s(t+Ln)$.\par (N) A rigid class contains no tail change, so only $j\le T$ need to be considered. Suppose $j^*\in J$ lies in the class $\varepsilon$, and consider $t=j^*+2^Mbu$ with $u\ge1$ odd; $t$ lies in the class $\varepsilon$, and $t\equiv j^*\pmod p$. By (A) or (B), $s(t)$ is $0$ or $1+c(t-2)$, in either case independent of $M$ and $u$ (for $M$ large), because $c(t-2)=c(j^*-2+\text{multiple of }p)$ is a value of the periodic tail. We compute the three terms of \eqref{eq:8.2}. First, $\tilde\imath_t=\tilde\imath_{j^*}$ is independent of $M,u$. Second, $\kappa(t)=\gamma+[M\text{ odd}]$ by Lemma~\ref{lem:8.3}(a). Third, $F(t)=\sum_{k=1}^{t-T-1}h(k)$ with $h(k)=\tilde\imath_{t-k}\,o(k)$. If $\tilde\imath_{t-k}=1$, then $t-k$ is a tail change, so its class is wild and $k\not\equiv0\pmod{2^a}$; then $v_2(k)<a$ and $o(k)$ depends only on $k$ mod $2^a$. So $h$ is a $p$-periodic sequence, independent of $M,u$ (as $t$ mod $p$ is fixed). Write $t-T-1=2^Mbu-c_0$ with $c_0=T+1-j^*\ge1$. The sum of $h$ over $1\le k\le2^Mbu$ is $2^{M-a}u$ times the sum over one period, hence even; the remaining $c_0$ terms $h(2^Mbu-r)=h(-r)$, $0\le r<c_0$, do not depend on $M,u$. So $F(t)$ is independent of $M,u$, and $s(t)=\text{const}+[M\text{ odd}]$, which contradicts the constancy of $s(t)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:14}]
We show that a tail that is constant 0, or non-constant with $a\le2$ or with every class wild, is impossible.\par \emph{Tail constant 0.} Then $J$ contains all changes, $s(t)=\kappa(t)$ for large $t$, and the latch gives: $\kappa(t)=1\Rightarrow\kappa(t+1)=1+c(t-1)=1$. So $\kappa$ is eventually constant, contradicting Lemma~\ref{lem:8.3}(a).
From now on the tail is not constant, so $\mathcal W\ne\varnothing$.\par \emph{Every class wild} (this includes $a=0$, and $p=2$ with an alternating tail). Then (C1) and (C2) apply at every $t_0>T+p$: $\kappa'(t_0)=0\Rightarrow\kappa'(t_0+1)=0$ and $\kappa'(t_0)=1\Rightarrow\kappa'(t_0+1)=1$. So $\kappa'$ is eventually constant, contradicting Lemma~\ref{lem:8.3}(a).\par \emph{$a=1$, one rigid class $\varepsilon$.} Both neighbours $\varepsilon\pm1$ form the other class, which is wild, so (A), (B), (N) apply. By (N) the class $\varepsilon$ contains no change; since $i_0=1$, $\varepsilon$ is the odd class. So all changes are at even times and $c(2m+1)=c(2m)$. By (A) and (B), $0=1+c(t-2)$ for all large odd $t$; so $c=1$ at large odd times, hence at all large times: the tail is constant, a contradiction.\par \emph{$a=2$, some class rigid.} Choose a rigid $\varepsilon$ with $\varepsilon+1$ wild. By (B) and (N), $s(t)=0$ for large $t\equiv\varepsilon$ and the class $\varepsilon$ contains no change. In \eqref{eq:8.1} for such $t$: $i_t=0$; $o(t-j)=0$ if $t-j$ is odd; no change $j$ has $t-j\equiv0\pmod4$; and $o(t-j)=1$ if $t-j\equiv2\pmod4$. Hence $0=s(t)=\#\{j<t:\ i_j=1,\ j\equiv\varepsilon+2\ (4)\}\bmod2$ for all large $t\equiv\varepsilon$. Comparing $t$ and $t+4$ gives $i_{t+2}=0$, so the class $\varepsilon+2$ is rigid, and $\mathcal W\subseteq\{\varepsilon+1,\varepsilon+3\}$ with $\varepsilon+1\in\mathcal W$.
\begin{itemize}
\item If $\mathcal W=\{\varepsilon+1,\varepsilon+3\}$, then (A), (B), (N) apply also to $\varepsilon+2$. All changes lie in the classes $\varepsilon+1,\varepsilon+3$, which have the parity of $0$; so $\varepsilon$ is odd, all changes are at even times and $c(2m+1)=c(2m)$. By (A) and (B) for $\varepsilon$ and $\varepsilon+2$, $c(t-2)=1$ for all large odd $t$, so $c=1$ at all large times: contradiction.
\item If $\mathcal W=\{\varepsilon+1\}$, then (A) and (N) apply to $\varepsilon+2$ (its left neighbour $\varepsilon+1$ is wild), so $\varepsilon+2$ contains no change. All changes lie in $\varepsilon+1$ and (before $T$) in $\varepsilon+3$; as $i_0=1$, $\varepsilon$ is odd, all changes are at even times, $c(2m+1)=c(2m)$, and by \eqref{eq:8.1} $s(t)=0$ at every odd $t$ (all $t-j$ are odd). Then (A) for $\varepsilon+2$ gives $c(t-2)=1$ for large $t\equiv\varepsilon+2$, i.e. $c=1$ on the class $\varepsilon$. Since $c(2m)=c(2m+1)$, $c=1$ on the class $\varepsilon+3=\varepsilon-1$. This class is rigid, so $i_t=0$ there in the tail, i.e. $c(t)=c(t-1)$, and $c=1$ on the class $\varepsilon+2$; using $c(2m)=c(2m+1)$ once more, $c=1$ on the class $\varepsilon+1$. So the tail is constant 1: contradiction.
\end{itemize}
Hence a non-constant tail forces $a\ge3$ and $\mathcal W\ne\mathbb Z/2^a$; in particular, if $8\nmid p$ the tail is constant, and by the first case it is constant 1.
\end{proof}

\begin{nthm}{Corollary}{8.7}{cor:8.7}
Assume (H) and that the cell 2 also follows Rule 30 (for example $M(S)$ with $\{1,2\}\subseteq S\subseteq\mathbb Z_{\ge1}$ from a single seed, in particular $M(\{1,2\})$). Then the centre column is not eventually 1. Consequently, if it is eventually periodic, its least period is divisible by 8.
\end{nthm}

\begin{proof}[Proof of Corollary~\ref{cor:8.7}]
Suppose $c(t)=1$ for $t\ge T$. For $t\ge T$ the latch gives $d(t)=1\Rightarrow d(t+1)=0$: the word $d$ contains no $11$. If $d(t)=0$, then $d(t+1)=1+x_2(t)$ by the rule of cell 1. If $d(t)=d(t+1)=0$, then $x_2(t)=1$; cell 2 is an OR cell, so $x_2(t+1)=d(t)+\bigl(1\vee x_3(t)\bigr)=1$, and $d(t+1)=0$ gives $d(t+2)=1+x_2(t+1)=0$. By induction, after a factor $00$ the word $d$ is $0$ forever. So $d$ is eventually $0$ or eventually alternating, and the same holds for $s$. But all changes of $c$ lie in $J$, so $s(t)=\kappa(t)$ for large $t$, and by Lemma~\ref{lem:8.3}(a) $\kappa$ takes both values along $t=j^*+2^Mu$ ($u$ odd, $M$ large), times which all have the parity of $j^*$. An eventually $0$ or eventually alternating sequence is constant on large times of fixed parity: contradiction. The last sentence of the corollary follows by applying Theorem~\ref{thm:14} to the least period.
\end{proof}

\paragraph{Remarks.}

\begin{enumerate}
\item \emph{Sanity requirements.} Without a latch at cell 1 the argument does not start; this is the case for the linear Rules 90 and 150 there, and Rule 150 ($S=\varnothing$) has centre column identically 1, consistent with the conclusion. The latch is not specific to the OR: Rule 210 at cell 1 has the latch $d(t)=1\Rightarrow d(t+1)=c(t)$, and with it the same proof runs and gives the mirror statement (eventually 0 instead of eventually 1), which is true and attained (Remark 8). So Theorem~\ref{thm:14} does not meet the Rule 210 part of requirement (1) of Section~\ref{sec:1.6} (it does not fail there), but it gives no false conclusion there. The only model of the class with a proved periodic centre column is $M(\{1\})$ (centre identically 1: Rule 150 from a single seed is symmetric, so $x_1x_2=x_{-1}x_{-2}$, which vanishes by Section~\ref{sec:5.8}; by Corollary~\ref{cor:2.8} the cell 1 is transparent), which Theorem~\ref{thm:14} allows and to which Corollary~\ref{cor:8.7} does not apply ($2\notin S$). The models $\{-2\},\{0\},\{-2,1\}$ and the family of Theorem~\ref{thm:5} are outside the class. The empty left tail and $x_0(0)=1$ are used in Lemma~\ref{lem:8.1}. Whether the empty left tail is \emph{necessary} has not been shown. No finite computation is used in the proofs.
\item \emph{Generality.} The proof uses only \eqref{eq:8.1} and the latch. So the conclusions of Theorem~\ref{thm:14} hold for every 0/1 sequence $c$ with $c(0)=1$ for which some 0/1 sequence $d$ satisfies \eqref{eq:8.1} (with $s(t)=d(t-1)$) and Lemma~\ref{lem:8.2}. This class of sequences is larger than the class of centre columns of models $M(S)$, but it is exactly the class of centre columns of the automata allowed by (H): with Rule 170 ($x_i(t+1)=x_{i+1}(t)$) at the cells $\ge2$, the value $x_2(t)=x_{t+2}(0)$ can be chosen freely; putting $x_1(0)=d(0)$ and choosing $x_{t+2}(0)=d(t+1)+c(t)$ whenever $d(t)=0$ realises $d$ at cell 1 (when $d(t)=1$ the latch gives $d(t+1)$), and \eqref{eq:8.1}, read backwards, gives back $c$ at cell 0. So whether a period divisible by 16 occurs under (H) is the question whether some sequence satisfies \eqref{eq:8.1} and the latch at all times $t\ge1$ (Section~\ref{sec:8.1}).
\item \emph{Relation to Section~\ref{sec:1.5}.} Theorem~\ref{thm:14} extends the case $i=0$, $1\in S$ of the Remark on $M(S)$ in Section~\ref{sec:1.5} (``column 0 is not eventually 0'') from period 1 to all periods not divisible by 8, at the price of a linear left half and an empty left tail. Unlike the single-cell families of Theorems~\ref{thm:7} to \ref{thm:10}, which also have their OR cell to the right of the centre, it concerns a wide class: it suffices that cell 1 is an OR cell (or carries another rule with the same latch, Remark 8), the cells further right are arbitrary, and the OR need not act linearly on the orbit. It was not searched for specifically (see Section~\ref{sec:1.5}); Condrey \cite{C26} treats period 1 only.
\item \emph{Periods divisible by 8.} They are treated in Section~\ref{sec:8.1}: there $16\mid p$ is proved for non-constant tails (Theorem~\ref{thm:15}), and with cell 2 also following Rule 30 the periods $16b$, $32b$ ($b$ odd) and 64 are excluded (Theorem~\ref{thm:16}); what remains open is listed in Remark 6. Before that, the following numerical test was made (the case $p=8$ is now covered by Theorem~\ref{thm:15}(a)): for $p=8$ and pre-period $\le7$, all $16\,384=2^{14}$ candidate sequences of this form were tested against \eqref{eq:8.1} and the latch for 1200 steps: all but two reach a contradiction, the last of them at about step 100, and the two survivors ($1,1,0,0,1,1,1,\dots$ and the constant 1) are eventually 1 (two independent programs; Appendix~\ref{sec:B}). This is evidence, not proof.
\item \emph{Not Rule 30.} The left half of Rule 30 is not linear, so Lemma~\ref{lem:8.1} has no analogue there, and Theorem~\ref{thm:14} says nothing about Rule 30.
\end{enumerate}

\subsection{Periods divisible by 8}\label{sec:8.1}

Theorem~\ref{thm:14} leaves the periods $p=2^ab$ with $a\ge3$ ($b$ odd). Here they are treated in part. Theorem~\ref{thm:15} uses only \eqref{eq:8.1} and the latch, as Theorem~\ref{thm:14} does; Theorem~\ref{thm:16} also uses cell 2. Classes, \emph{wild} and \emph{rigid} are as in the proof of Theorem~\ref{thm:14}. Further notation: $o_a(k)=o(2^ak)=[a+v_2(k)\text{ odd}]$ for $k\ge1$, and $\mu_m(\tau)=\sum_{0\le j\le\tau,\ j\equiv\tau\ (m)}i_j$, with $\mu_m(\tau)=0$ for $\tau<0$.

\emph{The case $b=1$.} Let $p=2^a$. For a class $\rho\in\{0,\dots,p-1\}$ let $w_\rho=\tilde\imath_\rho$ (so $\rho$ is wild if and only if $w_\rho=1$), $D_\rho=\{l\ge0:\ i_{pl+\rho}\ne w_\rho\}$ (a finite set), $\delta_\rho=|D_\rho|\bmod2$, $\Delta=\sum_\rho\delta_\rho$, $\tilde c_\rho=\sum_{\sigma\le\rho}w_\sigma+\Delta$ and $\Gamma(m)=\sum_{k=1}^m o_a(k)$. Since $i_0=1$, we have $0\in D_0$ if and only if $w_0=0$. Indices of $w,\delta,\alpha,\beta,\tilde c$ are taken mod $p$.

\begin{nthm}[tail formula]{Lemma}{8.8}{lem:8.8}
Let $p=2^a$. For all large $m$ and $0\le\rho<p$,
\[
s(pm+\rho)=\alpha_\rho+\beta_\rho m+w_\rho\Gamma(m)+\sum_{l\in D_\rho}o_a(m-l),
\]
\[
\alpha_\rho=w_\rho+\sum_{x=1}^{p-1}o(x)\bigl([x\le\rho]\,w_{\rho-x}+\delta_{\rho-x}\bigr),\qquad\beta_\rho=\sum_{x=1}^{p-1}o(x)\,w_{\rho-x}.
\]
Moreover $\sum_\rho w_\rho$ is even and $c(pm+\rho)=\tilde c_\rho$.
\end{nthm}

\begin{proof}
In \eqref{eq:8.1} put $t=pm+\rho$ and $x=t-j$. If $p\nmid x$, then $o(x)=o(\bar x)$ with $\bar x=x\bmod p$, and the terms with a given $\bar x$ add up to $o(\bar x)$ times a partial sum $\sum_{l\le n}i_{pl+\sigma}=w_\sigma(n+1)+\delta_\sigma$ ($n\ge\max D_\sigma$) of the class $\sigma=\rho-\bar x$, with $n=m$ if $\bar x\le\rho$ and $n=m-1$ otherwise. If $x=pk$, then $o(x)=o_a(k)$ and $j=p(m-k)+\rho$; these terms give $w_\rho\Gamma(m)+\sum_{l\in D_\rho}o_a(m-l)$. The same partial sums give $c(pm+\rho)=m\sum_\sigma w_\sigma+\tilde c_\rho$, and the periodicity of $c$ forces $\sum_\sigma w_\sigma$ to be even.
\end{proof}

\begin{nthm}[shift and oscillation]{Lemma}{8.9}{lem:8.9}
(a) If $2^N>m\ge1$, then $\Gamma(m+2^N)=\Gamma(m)+1$, and $o_a(m+2^N-l)=o_a(m-l)$ whenever $0<m-l<2^N$. (b) If $D\subset\mathbb Z$ is finite (multiplicities counted mod 2) and $\alpha+\beta m+\sum_{l\in D}o_a(m-l)$ is constant for all large $m$, then $D=\varnothing$ and $\beta=0$.
\end{nthm}

\begin{proof}
(a) In $(m,m+2^N]$ the number of integers with $v_2=i$ is $2^{N-1-i}$ for $i<N$, which is odd only for $i=N-1$, and exactly one integer, namely $2^N$ (as $m<2^N$), is divisible by $2^N$; their values of $o_a$ add up to $[a+N-1\text{ odd}]+[a+N\text{ odd}]=1$. The second claim holds because $v_2(m-l+2^N)=v_2(m-l)$. (b) For $l^*\in D$ and $m=l^*+2^K$ only the term $o_a(2^K)=[a+K\text{ odd}]$ depends on $K$; so $D=\varnothing$, and then $\beta=0$.
\end{proof}

So replacing $m$ by $m+2^N$ ($N$ large) changes $s(pm+\rho)$ in every wild class, leaves it unchanged in every rigid class, and leaves $c$ unchanged. Together with the latch this gives:

\begin{nthm}[neighbouring classes]{Lemma}{8.10}{lem:8.10}
Let $p=2^a$ and let the tail of $c$ be non-constant. Write $s_\rho\equiv v$ if $s(pm+\rho)=v$ for all large $m$.\par (i) The class $p-1$ is rigid.\par (ii) If $\rho\le p-2$ and the classes $\rho,\rho+1$ are wild, then $D_\rho=D_{\rho+1}$, $\beta_\rho=\beta_{\rho+1}$ and $\alpha_\rho+\alpha_{\rho+1}=\tilde c_{\rho-1}$.\par (iii) Let $[\gamma,\zeta]$ be a maximal run of consecutive rigid classes. Then $\gamma\ne0$ and $\tilde c$ is constant on $[\gamma-1,\zeta]$; call its value $\chi$. If $\chi=0$, then $s_\rho\equiv0$ for every $\rho$ in the run. If $\chi=1$, then $\gamma<\zeta$, $s_\gamma\equiv1$, $s_{\gamma+1}\equiv0$ and $s_\zeta\equiv0$.
Whenever $s_\rho\equiv v$, Lemma~\ref{lem:8.9}(b) gives $D_\rho=\varnothing$, $\beta_\rho=0$ and $\alpha_\rho=v$; since $0\in D_0$ when $w_0=0$, the class 0 is never such a class.
\end{nthm}

\begin{proof}
Compare $m$ with $m+2^N$, $N$ large. (ii) The sum $s_\rho+s_{\rho+1}$ is not changed by the shift, and at a time where $s_\rho=1$ the latch makes it equal to $\tilde c_{\rho-1}$; expand it with Lemma~\ref{lem:8.8} and apply Lemma~\ref{lem:8.9}(b). (iii) By (i), $\gamma\ne0$; and $\tilde c_\rho=\tilde c_{\rho-1}+w_\rho$ is constant on rigid classes. Inside the run the latch gives $s_\rho=1\Rightarrow s_{\rho+1}=1+\chi$. At the left end a shift makes $s_{\gamma-1}=1$, and the latch gives $s_\gamma\equiv1+\tilde c_{\gamma-2}=\chi$. At the right end, $s_\zeta=1$ would survive the shift while $s_{\zeta+1}$ changes, against the latch; so $s_\zeta\equiv0$. If $\chi=0$, the chain $s_\rho=1\Rightarrow s_{\rho+1}=1$ and $s_\zeta\equiv0$ give $s\equiv0$ on the run; if $\chi=1$, then $\gamma=\zeta$ would give both $s_\gamma\equiv1$ and $s_\gamma\equiv0$, and the latch inside the run gives $s_{\gamma+1}\equiv1+\chi=0$. (i) If $w_{p-1}=1$ and $w_0=0$, the left-end argument across the block boundary makes $s(p(m+1))$ constant, but $0\in D_0$, against Lemma~\ref{lem:8.9}(b). If $w_{p-1}=w_0=1$, the version of (ii) across the block boundary leaves one unmatched term $o_a(m+1)$, which comes from $i_0=1$ and $c(-1)=0$; again Lemma~\ref{lem:8.9}(b) gives a contradiction.
\end{proof}

\begin{nthm}{Theorem}{15}{thm:15}
Assume (H), and let the centre column be eventually periodic and not eventually constant. Then 16 divides every period. Equivalently: if $c(t+8b)=c(t)$ for $t\ge T$ with $b$ odd, then $c$ is eventually 1.\par (a) For $b=1$ (period 8) the proof is by hand.\par (b) For odd $b>1$ the proof is computer-assisted.
\end{nthm}

The two forms are equivalent: if $16\nmid p$, then $p$ divides $8b$ for the odd part $b$ of $p$; by Theorem~\ref{thm:14} a constant tail is constant 1.

\begin{proof}[Proof of (a)]
Let $a=3$. Among $1\le x\le7$ only $o(2)=o(6)=1$, so $\beta_\rho=w_{\rho-2}+w_{\rho+2}$ and $\alpha_\rho=w_\rho+[\rho\ge2]\,w_{\rho-2}+[\rho\ge6]\,w_{\rho-6}+\delta_{\rho-2}+\delta_{\rho+2}$. Suppose the tail is not constant; then $w_7=0$ by Lemma~\ref{lem:8.10}(i).
\begin{enumerate}
\item A rigid run $[\gamma,\zeta]$ with $\chi=1$ has $\beta_{\gamma+1}=0$, that is $w_{\gamma-1}=w_{\gamma+3}$; as $w_{\gamma-1}=1$, the class $\gamma+3$ is wild, so the run has length 2 or 3 and consists of $\gamma,\gamma+1,\zeta$. By Lemma~\ref{lem:8.10}(iii) every rigid class therefore has $D_\rho=\varnothing$, $\delta_\rho=0$ and $\beta_\rho=0$, and the class 0 is wild: $w_0=1$.
\item $\beta_\rho=0$ on rigid classes means $w_{\rho-2}=w_{\rho+2}$ for rigid $\rho$. With $w_0=1$, $w_7=0$ and $\sum w$ even, the odd wild classes form $\varnothing$, $\{1,5\}$ or $\{1,3,5\}$, the even ones $\{0,4\}$, $\{0,2,4,6\}$, $\{0,2,6\}$, $\{0,2,4\}$ or $\{0,4,6\}$, and seven sets of wild classes remain: $\{0,4\}$, $\{0,2,4,6\}$, $\{0,1,4,5\}$, $\{0,1,2,4,5,6\}$, $\{0,1,2,3,5,6\}$, $\{0,1,2,3,4,5\}$, $\{0,1,3,4,5,6\}$.
\item The last three violate $\beta_\rho=\beta_{\rho+1}$ on a wild run (Lemma~\ref{lem:8.10}(ii)): $\beta_0\ne\beta_1$, $\beta_1\ne\beta_2$ and $\beta_3\ne\beta_4$, respectively.
\item A rigid run of length 1 has $\chi=0$. In $\{0,2,4,6\}$ the runs $\{1\}$ and $\{3\}$ have values of $\chi$ that differ by $w_2+w_3=1$; in $\{0,1,2,4,5,6\}$ the runs $\{3\}$ and $\{7\}$ differ by $w_4+w_5+w_6+w_7=1$. Contradiction.
\item $\{0,1,4,5\}$: the rigid runs are $[2,3]$ and $[6,7]$; by Lemma~\ref{lem:8.10}(ii), $\delta_0=\delta_1=u$ and $\delta_4=\delta_5=v$, so $\Delta=0$, $\chi=\tilde c_2=\tilde c_6=0$, and $\alpha_2=\alpha_6=0$. But $\alpha_2=1+u+v$ and $\alpha_6=u+v$.
\item $\{0,4\}$: the rigid runs are $[1,3]$ and $[5,7]$, with $\chi=1+\Delta$ and $\chi=\Delta$, where $\Delta=\delta_0+\delta_4$. The run with $\chi=1$ needs $\alpha_\gamma=1$, but $\alpha_1=w_1+\delta_7+\delta_3=0$ and $\alpha_5=w_5+w_3+\delta_3+\delta_7=0$.
\end{enumerate}
\end{proof}

\emph{The case of odd $b$.} Let $p=2^ab$, $a\ge3$, $b$ odd. Classes are taken mod $2^a$; on a class $\bar\rho$ the sequence $n\mapsto i_{2^an+\bar\rho}$ is eventually $b$-periodic, $\tilde\imath_{\bar\rho}$ denotes its two-sided $b$-periodic extension, and $D_{\bar\rho}=\{n\ge0:\ i_{2^an+\bar\rho}\ne\tilde\imath_{\bar\rho}(n)\}$.

\begin{nthm}[decomposition]{Lemma}{8.11}{lem:8.11}
For $a\ge1$ and $t=2^an+\bar\rho$, $s(t)=\mathrm{Sp}(t)+\Phi_a(t)$ with
\[
\mathrm{Sp}(t)=i_t+\sum_{k\text{ odd},\ k<a}\mu_{2^{k+1}}(t-2^k),\qquad\Phi_a(t)=\sum_{0\le l<n}i_{2^al+\bar\rho}\,o_a(n-l).
\]
For $a=3$: $\mathrm{Sp}(t)=i_t+\mu_4(t-2)$.
\end{nthm}

\begin{proof}
In \eqref{eq:8.1}, the $x=t-j$ with $v_2(x)=k<a$ have $o(x)=[k\text{ odd}]$, and they correspond exactly to the $j\le t-2^k$ with $j\equiv t-2^k\pmod{2^{k+1}}$; the $x$ divisible by $2^a$ give $\Phi_a$.
\end{proof}

\begin{nthm}[shifts]{Lemma}{8.12}{lem:8.12}
Let $a\ge3$, $b$ odd, $n$ large, $2^N>n+1$, $u$ odd and $L=2^Nbu$. The shift $t\mapsto t+2^aL$ leaves $i_t$, $c(t)$ and all $\mu_{2^{k+1}}(t)$ in the tail and all terms coming from the sets $D_{\bar\rho}$ unchanged, and it changes $\Phi_a(2^an+\bar\rho)$ by $\langle\sigma_{N,u},y_{\bar\rho}(n)\rangle$, where $y_{\bar\rho}(n)\in\mathbb F_2^b$ is the indicator vector of $\{q\in\mathbb Z/b:\ \tilde\imath_{\bar\rho}(n-q)=1\}$ and
\[
\sigma_{N,u}(q)=1+\#\{\kappa\in[1,bu]:\ \kappa\equiv q\,2^{-N}\ (\mathrm{mod}\ b),\ v_2(\kappa)\text{ odd}\}\bmod2 .
\]
The vectors $\sigma_{N,u}$ span $\mathbb F_2^b$. Since $\sigma_{N,u}$ depends on $N$ only through $2^{-N}\bmod b$, we have $\sigma_{N+j\,\mathrm{ord}_b(2),u}=\sigma_{N,u}$; so several shifts can be applied one after another, with exponents $N,N+k,N+2k,\dots$ ($k=\mathrm{ord}_b(2)$), each large enough for its new base point, and their effects add (the base point moves by a multiple of $b$, so the vectors $y_{\bar\rho}$ do not change). Hence for every $\tau\in\mathbb F_2^b$ there are arbitrarily large shifts that change $\Phi_a$ in all classes $\bar\rho$ at once by $\langle\tau,y_{\bar\rho}(n)\rangle$ (across the block boundary, with $y_0(n+1)$).
\end{nthm}

\begin{proof}
The change of $\Phi_a$ is a count over the $k\in(n,n+L]$ with $k\equiv q\pmod b$. As in Lemma~\ref{lem:8.9}(a), only the integers with $v_2=N-1$ and the multiples $2^N\kappa$, $\kappa\in[1,bu]$, contribute an odd number of terms, and for both parities of $a+N$ the total is $\sigma_{N,u}(q)$, because $u$ is odd. The changes of $\mu$ and $c$ are counts over $2^Nu$ full periods, hence even. For the span, $\sigma_{N,u+2}+\sigma_{N,u}$ counts the $\kappa\equiv q\,2^{-N}\pmod b$ with $v_2(\kappa)$ odd in the window $(bu,bu+2b]$. Fix a residue $r$ mod $b$, an odd $\delta\in[1,2b]$ with $\delta\equiv r\pmod b$, and $N'$ with $2^{N'}>2b$. Choose odd $w,w'$ with $2^{N'}w\equiv2^{N'+1}w'\equiv r\pmod b$, and put $u=(2^{N'}w-\delta)/b$ and $u'=(2^{N'+1}w'-\delta)/b$; these are odd integers, and the windows of $u$ and $u'$ contain $2^{N'}w$ and $2^{N'+1}w'$ at the same offset $\delta$. Every other element of either window is $\kappa_0+\eta$ with $0<|\eta|<2b$, and its $v_2$ is $v_2(\eta)$ in both windows. So $(\sigma_{N,u+2}+\sigma_{N,u})+(\sigma_{N,u'+2}+\sigma_{N,u'})$ is the unit vector at the coordinate $q\equiv r\,2^N\pmod b$, and the vectors $\sigma_{N,u}$ ($u$ odd) span $\mathbb F_2^b$.
\end{proof}

\begin{nthm}[tail constraints]{Proposition}{8.13}{prop:8.13}
Let $p=2^ab$ with $a\ge3$, $b$ odd, let the tail be non-constant, and let $t=2^an+\bar\rho$ with $n$ large.\par (R0) The class $2^a-1$ is rigid.
(R1eq) If $\bar\rho\le2^a-2$ and $\bar\rho,\bar\rho+1$ are wild, then $i_{2^an+\bar\rho}=i_{2^an+\bar\rho+1}$ for all $n\ge0$.\par (R1) If $\bar\rho\le2^a-2$ and $\bar\rho,\bar\rho+1$ are wild, then $s(t)+s(t+1)=\mathrm{Sp}(t)+\mathrm{Sp}(t+1)=c(t-1)$.\par (R2) If $\bar\rho$ is wild and $\bar\rho+1$ is rigid, then $D_{\bar\rho+1}=\varnothing$ and $s(t+1)=\mathrm{Sp}(t+1)=1+c(t-1)$.\par (R3) If $\bar\rho$ is rigid and $\bar\rho+1$ (mod $2^a$) is wild, then $D_{\bar\rho}=\varnothing$ and $s(t)=\mathrm{Sp}(t)=0$.
\end{nthm}

\begin{proof}
As for Lemma~\ref{lem:8.10}, with Lemma~\ref{lem:8.12} in place of Lemma~\ref{lem:8.9}(a), and with the following form of Lemma~\ref{lem:8.9}(b): if $\beta(n)$ and $\beta(n)+\sum_{l\in D}o_a(n-l)$ are both eventually periodic, then $D=\varnothing$ (take $n=l^*+2^KP$ with a common period $P$). For (R1eq): if $y_{\bar\rho}(n)\ne y_{\bar\rho+1}(n)$ for some $n$ (both are nonzero), one shift makes $s(t)=1$ and a second one changes $s(t+1)$ without changing $s(t)$ or $c(t-1)$; the latch fails in one of the two cases. So $\tilde\imath_{\bar\rho}=\tilde\imath_{\bar\rho+1}$, and (R1) with the oscillation statement gives $D_{\bar\rho}=D_{\bar\rho+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:15}(b)]
Let $a=3$, and let $W\subseteq\{0,\dots,6\}$, $W\ne\varnothing$, be the set of wild classes (by (R0)), with runs $R_1,\dots,R_k$. The automaton $\mathcal A_W$ has the state $(\mu_4(8n-4),\dots,\mu_4(8n-1),c(8n-1))\in\mathbb F_2^5$ at block $n$; its input is one bit $\iota_r$ per run, the common value of $i$ on the run in that block (by (R1eq); in the tail $i=0$ on rigid classes); the transition computes $i_{8n+j}$, $\mu_4(8n+j)=\mu_4(8n+j-4)+i_{8n+j}$ and $c(8n+j)=c(8n+j-1)+i_{8n+j}$ for $j=0,\dots,7$; and an edge exists only if (R1), (R2), (R3) hold at all eight times of the block. A centre column with period $8b$ gives, from some block on, an infinite path in $\mathcal A_W$ whose inputs are $b$-periodic, so the path is eventually periodic. Its periodic part is a closed walk inside one strongly connected component, and, since $\tilde\imath\not\equiv0$ on every wild class, it uses, for every run $r$, an edge of that component with $\iota_r=1$. This necessary condition is a finite question and does not involve $b$, which enters only through Lemma~\ref{lem:8.12}. The computation: for none of the 127 sets $W$ is there such a component. Two independent programs give this result. With (R1) or (R2) removed both find 4 and 22 sets $W$ with such a component, respectively, and with (R3) removed the independent program finds 23; so the programs do not reject everything.
\end{proof}

\begin{nthm}{Corollary}{8.14}{cor:8.14}
Under the hypotheses of Corollary~\ref{cor:8.7}, the least period of an eventually periodic centre column is divisible by 16. (By Theorem~\ref{thm:15} and Corollary~\ref{cor:8.7}.)
\end{nthm}

\emph{Under (H) alone, \eqref{eq:8.1} and the latch at cell 1, used at large times only, do not exclude period 16.} All tools used so far (Lemmas~\ref{lem:8.3} to \ref{lem:8.6} and \ref{lem:8.8} to \ref{lem:8.12}, Proposition~\ref{prop:8.13}) use the latch at large times only. They cannot exclude $p=16$:

\begin{nthm}[computer-assisted]{Proposition}{8.15}{prop:8.15}
Let $p=16$, $w_0=w_4=1$ and $w_\rho=0$ otherwise; let $D_7=\{3\}$, $D_8=\{1\}$, $D_{10}=\{0,3\}$, $D_{11}=\{0,1,2\}$, $D_{12}=\{1,3\}$, $D_{13}=D_{14}=\{0\}$ and $D_\rho=\varnothing$ otherwise. Put $i_{16l+\rho}=w_\rho+[l\in D_\rho]$, $c(t)=\sum_{j\le t}i_j$, and define $s$ by \eqref{eq:8.1}. Then $c(0)=1$; from $t=60$ on $c$ is 16-periodic with least period 16, so its tail is not constant; and the implication of Lemma~\ref{lem:8.2} holds for every $t\ge61$. It fails for exactly 13 values of $t$, namely $t=8$, $14$, $25$, $28$, $31$, $37$, $38$, $39$, $42$, $43$, $44$, $54$, $60$. The first 80 values of $c$ are \nolinkurl{1111000000100100} \nolinkurl{1111000011101111} \nolinkurl{0000111111100000} \nolinkurl{1111000111001111} \nolinkurl{0000111111111111}.
\end{nthm}

\begin{proof}
For $m\ge5$ Lemma~\ref{lem:8.8} applies. The truth of the 16 latch implications in block $m$ (and of the one across the next block boundary) depends only on $m\bmod8$, on $\Gamma(m)$, and on $o_4(m-l^*)$ for the at most one $l^*\in\{-1,\dots,3\}$ with $8\mid m-l^*$. These are 26 types. All of them occur for $5\le m<2000$, and in each of them the latch holds (with $s$ computed directly from \eqref{eq:8.1}). This covers $t\ge80$; the times $t\le79$ were checked directly.
\end{proof}

So a contradiction for $16\mid p$ needs either the latch in the pre-period or further local information. By Remark 2, the sequences $c$ with $c(0)=1$ that satisfy \eqref{eq:8.1} and the latch at \emph{all} times $t\ge1$ are exactly the centre columns under (H). The example is not one of them, and whether a centre column under (H) can have a non-constant tail with a period divisible by 16 is open. When cell 2 also follows Rule 30, a second latch is available.

\begin{nthm}[second latch]{Lemma}{8.16}{lem:8.16}
If the cells 1 and 2 follow Rule 30, then for $t\ge0$: $s(t+1)=s(t+2)=0$ and $c(t)=1$ imply $s(t+3)=1+c(t+1)$.
\end{nthm}

\begin{proof}
As $d(t)=0$, $d(t+1)=c(t)+x_2(t)$, so $x_2(t)=1$. Cell 2 is an OR cell, so $x_2(t+1)=d(t)+\bigl(x_2(t)\vee x_3(t)\bigr)=1$. As $d(t+1)=0$, $d(t+2)=c(t+1)+x_2(t+1)=1+c(t+1)$.
\end{proof}

This is the step used in the proof of Corollary~\ref{cor:8.7}. The example of Proposition~\ref{prop:8.15} violates it 19 103 times for $80\le t<131\,072$ (numerical).

\begin{nthm}[rigid classes freeze]{Proposition}{8.17}{prop:8.17}
Assume (H) and that the cell 2 follows Rule 30; let $c$ be eventually periodic with period $p=2^ab$, $a\ge3$, $b$ odd, and with a non-constant tail. Then:\par (a) the class 0 is wild and the class $2^a-1$ is rigid;\par (b) a rigid class contains no change at all: $i_{2^an+\bar\rho}=0$ for every $n\ge0$, the pre-period included;\par (c) let $[\gamma,\zeta]$ be a maximal rigid run ($1\le\gamma\le\zeta\le2^a-1$), $n$ large, $t_\rho=2^an+\rho$ and $\chi(n)=c(t_{\gamma-1})$. Then $c(t_\rho)=\chi(n)$ for $\rho\in[\gamma-1,\zeta]$. If $\chi(n)=0$, then $s(t_\rho)=0$ on the run and $i_{t_{\gamma-1}}=1$. If $\chi(n)=1$, then $s(t_\rho)=[\zeta-\rho\text{ odd}]$ on the run and $i_{t_{\gamma-1}}=[\zeta-\gamma\text{ odd}]$.
For $b=1$ the last value is $w_{\gamma-1}=1$; so every rigid run with $\chi=1$ has even length.
\end{nthm}

\begin{proof}
(c) In the tail $i=0$ on rigid classes, so $c$ is constant on $[\gamma-1,\zeta]$. A shift of Lemma~\ref{lem:8.12} leaves $c$ and the values of $s$ on rigid classes unchanged, and it can give $s(t_{\zeta+1})$ (a wild class, possibly in the next block) any value. Hence $s(t_\zeta)=0$ by (R3), and (R2) together with $c(t_{\gamma-1})=c(t_{\gamma-2})+i_{t_{\gamma-1}}$ gives $s(t_\gamma)=1+\chi(n)+i_{t_{\gamma-1}}$. Inside the run the latch gives $s(t_\rho)=1\Rightarrow s(t_{\rho+1})=1+\chi(n)$. If $\chi(n)=0$, this chain and $s(t_\zeta)=0$ give $s=0$ on the run. Let $\chi(n)=1$ and let the run have length $\ge2$. If $s(t_{\zeta-1})=0$, Lemma~\ref{lem:8.16} at $t=t_{\zeta-2}$ would force $s(t_{\zeta+1})=1+c(t_{\zeta-1})=0$, but a shift makes it 1; so $s(t_{\zeta-1})=1$. Going down from $\zeta$, the latch gives $s(t_\rho)=1\Rightarrow s(t_{\rho-1})=0$, and Lemma~\ref{lem:8.16} gives $s(t_\rho)=0\Rightarrow s(t_{\rho-1})=1$ (otherwise $s(t_{\rho-1})=s(t_\rho)=0$ and $c(t_{\rho-2})=1$ would force $s(t_{\rho+1})=0$, whereas $s(t_{\rho+1})=1$). This gives the pattern, and the formula for $s(t_\gamma)$ gives $i_{t_{\gamma-1}}$; length 1 is the same computation. (b) By (c), $s(t_\rho)$ is a function of the eventually periodic $\chi(n)$, hence eventually periodic, and $\mathrm{Sp}(t_\rho)$ is eventually periodic because the $\mu_m$ are eventually periodic in the tail; hence $\Phi_a(t_\rho)=\sum_{l\in D_\rho}o_a(n-l)$ is eventually periodic, and $D_\rho=\varnothing$. (a) The class $2^a-1$ is rigid by (R0). If the class 0 were rigid, its run would wrap around, $[\gamma,2^a-1]\cup[0,\zeta]$; it is still an interval of consecutive times, and the proofs of (b) and (c) use only this and the wild classes at its two ends. So $D_0=\varnothing$, whereas $0\in D_0$ because $i_0=1$.
\end{proof}

\begin{nthm}[half period]{Lemma}{8.18}{lem:8.18}
Assume (H) and that the cell 2 follows Rule 30; let $c(t+p)=c(t)$ for $t\ge T$ with $p=2^a$, $a\ge3$, and let the tail be non-constant. If $w_{\rho+p/2}=w_\rho$ for all $\rho$, then $c$ is eventually $p/2$-periodic. In particular, if the least period is $2^a$, then $w$ is not $p/2$-periodic.
\end{nthm}

\begin{proof}
If $w$ is $p/2$-periodic, Lemma~\ref{lem:8.8} gives $c(t+p/2)=c(t)+h$ for large $t$, with $h=\sum_{\sigma<p/2}w_\sigma$. As $w_{p/2}=w_0=1$ and $w_{p/2-1}=w_{p-1}=0$ (Proposition~\ref{prop:8.17}(a)), no run crosses $p/2$, and the rigid runs in $[p/2,p)$ are the translates of those in $[0,p/2)$, with $\chi$ changed by $h$. If $h=1$, then for each rigid run in $[0,p/2)$ either the run or its translate has $\chi=1$, so by Proposition~\ref{prop:8.17} every rigid run in $[0,p/2)$ has even length; then the number $r$ of rigid classes in $[0,p/2)$ is even, and $h\equiv p/2-r\equiv0$, a contradiction. So $h=0$.
\end{proof}

\begin{nthm}[computer-assisted]{Theorem}{16}{thm:16}
Assume (H) and that the cell 2 also follows Rule 30 (for example $M(S)$ with $\{1,2\}\subseteq S\subseteq\mathbb Z_{\ge1}$ from a single seed). Then the centre column is not eventually periodic with a period $16b$ or $32b$, $b$ odd ($b=1$ included), and not with period 64. Consequently, if it is eventually periodic, its least period is $64b$ with $b\ge3$ odd, or a multiple of 128.
\end{nthm}

\begin{proof}
A constant tail is excluded by Theorem~\ref{thm:14} and Corollary~\ref{cor:8.7}; so the tail is not constant, and Propositions~\ref{prop:8.13} and \ref{prop:8.17} apply.\par \emph{Periods $16b$ and $32b$ ($a=4,5$).} Let $G_{\bar\rho}(n)=\sum_{l\le n}i_{2^al+\bar\rho}$. By Proposition~\ref{prop:8.17}(b), $G\equiv0$ on rigid classes, and by (R1eq) $G$ is the same on all classes of a wild run. So at block $n$ all values of $\mu_m$ that enter $\mathrm{Sp}$, and $c$, are affine functions of one bit $g_r=G_{\bar\rho}(n-1)$ per wild run $r$ and of the inputs $\iota_r$. The block automaton $\mathcal A_{a,W}$ has the states $g\in\mathbb F_2^k$ and edges $g\to g+\iota$, allowed only if (R1) holds inside the runs and every rigid run satisfies one of the two alternatives of Proposition~\ref{prop:8.17}(c). As in the proof of Theorem~\ref{thm:15}(b), a solution needs a strongly connected component with, for every run, an internal edge with $\iota_r=1$; this does not involve $b$. For $a=4$: of the $2^{14}=16\,384$ sets $W$ ($0\in W$, $15\notin W$), 739 admit edges, and none has such a component (four programs, one of them written independently of the other three). For $a=5$: a depth-first search over the classes $0,\dots,31$ with incremental Gaussian elimination finds 1 411 604 sets $W$ that admit edges, and none has such a component (two independent programs, each over the full search tree). With one constraint removed, the programs find such components (for $a=4$: 23 sets without (R1) and 29 without (R2), in the first and in the independent programs; for $a=5$: 1 901 sets without (R1) in the independent program over the full tree, and some sets in a subtree in the first program with the pattern constraint removed), so they do not reject everything.\par \emph{Period 64.} The least period would divide 64, and its proper divisors $1,2,4,8,16,32$ are excluded (Theorem~\ref{thm:14} with Corollary~\ref{cor:8.7}, Corollary~\ref{cor:8.14}, and the cases $a=4,5$); so it is 64, and $w$ is not 32-periodic (Lemma~\ref{lem:8.18}). By Lemmas~\ref{lem:8.8} to \ref{lem:8.10} and Proposition~\ref{prop:8.17} (with $b=1$), $(w,\delta)$ satisfies the finite system $\Sigma_6$: $w_0=1$, $w_{63}=0$, $\sum w$ even; $\delta_\rho=0$ and $\beta_\rho=0$ on rigid classes; $\beta$ and $\delta$ constant along each wild run, and $\alpha_\rho+\alpha_{\rho+1}=\tilde c_{\rho-1}$ there; every rigid run with $\chi=1$ of even length; and $\alpha_\rho$ equal to the value of the pattern on rigid classes ($0$ if $\chi=0$, $[\zeta-\rho\text{ odd}]$ if $\chi=1$). For $p=64$, $o(x)=1$ exactly for $x\equiv2\pmod4$, for $x\in\{8,24,40,56\}$ and for $x=32$, so
\[
\beta_\rho=\omega_{\rho+2}+\Omega_{\rho+8}+w_{\rho+32},\qquad\omega_q=\sum_{y\equiv q\,(4)}w_y,\quad\Omega_q=\sum_{y\equiv q\,(16)}w_y .
\]\par \emph{For $w$ satisfying the conditions on $\beta$: $\Omega=0$ if and only if $w$ is 32-periodic.} If $\Omega=0$, then also $\omega=0$, so $\beta_\rho=w_{\rho+32}$ and $\beta_{\rho+32}=w_\rho$, and $\beta=0$ on rigid classes gives $w_\rho=0\Leftrightarrow w_{\rho+32}=0$. Conversely, for a 32-periodic $w$ every $\Omega_q$ is a sum of pairs of equal terms. So $\Omega\ne0$. An enumeration over $\Omega$ and the pairs $(w_\rho,w_{\rho+32})$ gives 5 065 787 648 vectors $w$ with $\Omega\ne0$ (for 318 values of $\Omega$) that satisfy the conditions on $\beta$; 4 672 090 of them satisfy the parity condition on the rigid runs with $\chi=1$; for none of them is the remaining linear system in $\delta$ (solved by Gaussian elimination, for $\Delta=0$ and $\Delta=1$) solvable. Two independent programs give the same counts at every stage. Without the $\alpha$-equations on rigid classes there are solutions (for 434 838 vectors $w$), so the system does not reject everything.
\end{proof}

The periods 16 and 32 were first excluded through the systems $\Sigma_4$ and $\Sigma_5$ (for $p=32$: 24 064 candidates $w$, no solution), each by two independent programs; this is a second route to the case $b=1$ of $a=4,5$.

\textbf{Remarks (continued).}
\begin{enumerate}
\item \emph{What is open.} Under (H) alone: whether a non-constant tail with a period divisible by 16 can occur. With cell 2 also following Rule 30: least periods $64b$ ($b\ge3$ odd) and multiples of 128. For each fixed $a$ the question reduces to a finite one, but the number of sets $W$ is $2^{2^a-2}$, and no argument independent of the period is known. Lemma~\ref{lem:8.18} is one half of an induction step from $2^{a+1}$ to $2^a$. The other half, that $w$ must be half-periodic, is false for the system without the $\alpha$-equations on rigid classes (numerical: for $p=32$, 90 of the 401 vectors $w$ with solutions are not 16-periodic; for $p=64$, 434 838 such vectors are not 32-periodic). So an induction would have to use those equations, that is, the parities of the changes in the pre-period. Proposition~\ref{prop:8.15} shows why the second latch, or the pre-period, is needed at all.
\item \emph{Numerical.} For $S=\{1,2\}$, $\{1,2,3\}$, $\{1,2,5\}$ and for Rule 30, over $2^{20}$ steps from a single seed, no periodic suffix longer than 11 steps was found for any period $p\le1024$ or $p=2^{11},\dots,2^{18}$; this is what random bits give (two programs). A depth-first search over the sequences that satisfy \eqref{eq:8.1} and the latch at all times, with least period 8, 16 or 24 and prefix length $\le27$, found no survivor. This is evidence, not proof; it does not exclude a pre-period longer than the range searched.
\item \emph{Rule 210 at cell 1.} Let (H$_{210}$) be (H) with Rule 210, $x_i(t+1)=x_{i-1}+\bigl(x_{i+1}\wedge\neg x_i\bigr)$, at cell 1. Lemma~\ref{lem:8.1} does not use the rule of cell 1, so \eqref{eq:8.1} holds unchanged, and the latch becomes $d(t)=1\Rightarrow d(t+1)=c(t)$. Hence $c^*=1+c$ has the same changes $i_t$ ($i_0=1$), satisfies \eqref{eq:8.1} and the latch in the form $s(t)=1\Rightarrow s(t+1)=1+c^*(t-1)$; only $c^*(0)=0$ is different. The proofs of Theorems~\ref{thm:14} and \ref{thm:15} use $c(0)=1$ only through $i_0=1$, except in the formula $c(pm+\rho)=\tilde c_\rho$ of Lemma~\ref{lem:8.8}, which for $c^*$ reads $\tilde c_\rho+1$; with this change steps 5 and 6 of the proof of Theorem~\ref{thm:15}(a) again give contradictions, and the automaton of Theorem~\ref{thm:15}(b) for $c^*$ is the automaton $\mathcal A_W$ itself. So under (H$_{210}$) an eventually periodic centre column is not eventually 1; if $8\nmid p$, or $p=8b$ with $b$ odd, it is eventually 0; and a non-constant tail has every period divisible by 16. Eventually 0 does occur: with Rule 170 at the cells $\ge2$ (as in Remark 2) the centre column $1,1,0,0,0,\dots$ is realised. So the argument runs for Rule 210 but gives no contradiction: it gives the mirror statement, which is true and attained. The property used is the latch, $f(l,1,0)=f(l,1,1)=g(l)$ with $g$ bijective. Exactly 32 elementary rules have it: 16 with $g(l)=1+l$ (among them Rule 30 and the linear Rule 60; there the allowed constant is 1) and 16 with $g(l)=l$ (among them Rule 210 and the linear Rule 240; there the allowed constant is 0). Rules 90 and 150 have no latch. For the linear latch rules 60 and 240 the centre column is never eventually periodic (its series is not rational), so the statements hold vacuously there. The second latch (Lemma~\ref{lem:8.16}) does not carry over under $c\mapsto1+c$ (its condition becomes $c^*(t)=0$), so Proposition~\ref{prop:8.17} and Theorem~\ref{thm:16} have no Rule 210 counterpart at present. (Proved; the part for periods $8b$, $b>1$, is computer-assisted through the automaton of Theorem~\ref{thm:15}(b); audited once.)
\item \emph{A Rule 210 cell is an OR cell at half scale.} If $S\subseteq2\mathbb Z$, then in $M(S)$ from a single seed the odd cells are empty at even times, $c(t+1)=c(t)$ for even $t$, and $y_j(\tau)=x_{2j}(2\tau)$ evolves by Rule 150 outside $S/2$ and by Rule 210 on $S/2$ (the half-scale reduction mentioned in Section~\ref{sec:5.4}; a computation over two time steps). For $2\in S\subseteq2\mathbb Z_{\ge1}$, $y$ is a centre column under (H$_{210}$), and Remark 8 gives: the centre column of $M(S)$ is not eventually 1; if it is eventually periodic and not eventually 0, its least period $P$ equals $2q$, where $q$ is the least period of $y$, so $16\mid P$ and $P\ne16$ (by hand, from the mirror forms of Theorem~\ref{thm:14} and Theorem~\ref{thm:15}(a)), and $32\mid P$ (computer-assisted, from Theorem~\ref{thm:15}(b)). Examples are $M(\{2,4\})$ and $M(2\mathbb Z_{\ge1})$. No $M(S)$ of this class with an eventually-0 centre column is known; the example of Remark 8 uses Rule 170 cells. (Proved; audited once.)
\end{enumerate}

\section{Open questions}\label{sec:9}

\begin{enumerate}
\item \textbf{A width-independent argument (the main obstacle).} The reduction of Theorem~\ref{thm:3} gives, for each strip, a finite search whose termination we can only observe. For $K\ge4$ the number of surviving states stays roughly level for a long time and then drops to zero, at a step that depends irregularly on $K$. A ``balance'' statement proved in the project notes (and audited; the same principle, in a different setting, is Proposition 4.4 of the earlier preprint \cite{Ka26}; see Section~\ref{sec:1.5}) explains why a purely local argument cannot work in the constant-centre case: each step brings one new unknown bit and one new condition, and for arbitrary data in place of the true edge column $x_{-K}$ the search need not terminate. So a width-independent proof must use information about the true values of $x_{-K}$ that is not contained in the local equations. Proposition~\ref{prop:6.5} is information of this kind, but only under the constant-centre hypothesis.
\item \textbf{Conjecture A (pre-period $N=K-1$).} Every finite seed $b$ with $b(0)=1$ is edge-inconsistent at offset 0 (Section~\ref{sec:6.6}). This would extend Theorem~\ref{thm:12} to $N\le K-1$ for every $K$. It is verified for seeds of degree $\le78$ (two programs) and $\le88$ (one program); see Computation~\ref{comp:6.8}. Corollary~\ref{cor:6.16} reformulates it as a statement about two block words and settles the degrees $2^k-1$ and, under the necessary condition $b_1=1$ of Proposition~\ref{prop:6.7}, $2^k-2$. For $N\ge K$ the two OR cells at the edge cannot give a contradiction at all (Remark~\ref{rem:6.17}(b)); deeper OR cells, or information from the centre column or from the right half, would be needed there, and we do not know whether a contradiction exists.
\item \textbf{Periods $2^r$ in the half model.} For $M(\mathbb Z_{<0})$ and periods $2^r>1$, a conditional chain was assembled and went through an independent referee check: under the assumption that the centre has period $2^r$, a return identity along shifts $3\cdot2^M$ and a closing lemma reduce the impossibility of all periods $2^r$ to a single statement, called (B-$\Lambda$) in the project, about the eventual orbit of the Rule 30 left-edge frame \eqref{eq:6.1} alone, independent of the centre column: roughly, that a certain path through that orbit, which jumps to the next diagonal when it reads a 1 and waits when it reads a 0, reads 1 often enough, and that the periods of the diagonals grow sublinearly. (B-$\Lambda$) is \textbf{open}; it has numerical support only. We do not reproduce the chain here and claim nothing about periods $2^r$ in the half model. \emph{Correction found later (numerical, reproduced in an independent check): the orbit is not universal.} The path in question is determined by the orbit only up to the diagonal $j=53\,207$: on the orbit, the diagonal 53 207 is identically 0 and the diagonal 53 206 has 6 ones per period 16, an even number, so for $L\ge53\,208$ the frame $F_L$ has at least two cycles above the relevant orbit and the path branches. Up to $j\le2\cdot10^6$ there are 15 branchings and 16 branches, all with period 32; Rule 30 and the half model follow the same branch, on which period 32 first appears at $j=87\,867$ (a known value, \cite[p.~871]{NKS}, \cite{R06}). So (B-$\Lambda$) has to be stated along the branch actually followed; requiring it on every branch is a safe sufficient form. In the computed range the measured growth constant of the waiting path is about 2.0 (worst ratio 2.03 for $1000\le j\le2\cdot10^6$ on all 16 branches), below the threshold 3 that the chain requires (numerical). (B-$\Lambda$) is a statement of density type, and arguments of that type have not worked so far (end of this section). The letter $\Lambda$ here is only the project's name for the statement and has nothing to do with $\Lambda=y^{-1}+1+y$ of Section~\ref{sec:6.4}.
\item \textbf{Periods greater than 1 in general.} For $K\ge4$: periods with an odd factor. For $\{-3\}$, $\{-3,-2\}$ and $\{-3,-1\}$: all periods (only $2^r$ is done). For finite $S$ as in Theorem~\ref{thm:13}: periods $2^r$ with pre-period $N\ge K-1$, and all other periods. For the half model and for Rule 30: everything beyond period 1.
\item \textbf{OR cells on the right.} For $\{1,2\}\subseteq S\subseteq\mathbb Z_{\ge1}$, Theorem~\ref{thm:16} leaves only the least periods $64b$ ($b\ge3$ odd) and the multiples of 128; these are open, and no argument independent of the period is known (Section~\ref{sec:8}, Remark 6). Under (H) alone it is open whether a non-constant tail with a period divisible by 16 can occur. For $2\in S\subseteq2\mathbb Z_{\ge1}$ it is not known whether some $M(S)$ has an eventually-0 centre column (Section~\ref{sec:8}, Remark 9). Whether the empty left tail is needed in Theorem~\ref{thm:14} is open. For models with OR cells on both sides of the centre there is no general result (only the family of Theorem~\ref{thm:5} and the small models $\{-2,1\}$ (by hand, Section~\ref{sec:5.8}) and $\{-1,1\}$, $\{-2,2\}$ (by hand, Proposition~\ref{prop:5.9}) are settled); one of the smallest open cases is $\{-1,2\}$, where neither \eqref{eq:2.8} nor \eqref{eq:8.1} is available.
\item \textbf{Unexplained regular cells.} $64$, $-64$, $127$, $-34$, $-130$, $-256$, $256$ (Observation~\ref{obs:5.5}); the complete list of solvable $S$; a proof for the transparent cells of Observation~\ref{obs:5.8}.
\item \textbf{Automaticity.} Is the centre column of $M(\{-2,-1\})$ not 2-automatic (Observation~\ref{obs:4.3})? This is stronger than non-periodicity and our method does not reach it.
\item \textbf{Rule 30.} None of the above. The methods of Sections~\ref{sec:3}, \ref{sec:4} and \ref{sec:6} use a linear right half through \eqref{eq:2.8}; Section~\ref{sec:8} uses a linear left half through \eqref{eq:8.1}; those of Section~\ref{sec:5} use sparsity or, in Proposition~\ref{prop:5.9}, a two-cell set; Section~\ref{sec:7} shows that strips do not approximate Rule 30 in a way that transports the conclusions. Whether the Green formula \eqref{eq:2.6}, which does hold for Rule 30, can be combined with the classical diagonal periodicity to constrain the centre column is not known to us; one attempt in the project (a degree argument on a sum over diagonals) failed.
\end{enumerate}

Approaches that were tried in this project and did not work, for the benefit of others: density and frequency arguments; counting sources; degree growth; information capacity; eliminating periods one at a time by SAT; widening the strip step by step; the constraint $(\ast)$ alone; moving the copied zero block to the edge when the period exceeds 1. See also the list ``shown not to work'' in \cite{Co-repo}.

\appendix

\section{Computer-assisted steps and scripts}\label{sec:A}

Paths are relative to the project folder. ``Independent'' means written by a separate run of Claude without reading the first program.

{\footnotesize
\setlength{\tabcolsep}{0.012\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.170\linewidth}>{\raggedright\arraybackslash}p{0.206\linewidth}>{\raggedright\arraybackslash}p{0.202\linewidth}>{\raggedright\arraybackslash}p{0.327\linewidth}}
\hline
\textbf{Result} & \textbf{What is computed} & \textbf{Script} & \textbf{Independent check} \\
\hline
\endhead
\hline
\endfoot
Theorem~\ref{thm:1}, Section~\ref{sec:3.5} & eight steps of $M(\{-2,-1\})$ and the $8\times8$ elimination (also done by hand in the text) & \nolinkurl{tur3/zincir_elle.py}, \nolinkurl{tur3/zincir_genel.py} & \nolinkurl{tur3/denetci/} \\
Theorem~\ref{thm:2}, Section~\ref{sec:4.3.5} & seven steps of $M(\{-3,-2,-1\})$; the case table over all assignments & \nolinkurl{tur4/el_tablosu.py}, \nolinkurl{tur4/genel3.py} & \nolinkurl{tur4/denetciA/} \\
Computation~\ref{comp:4.1} & the search of Section~\ref{sec:4.4.3} for the table of Section~\ref{sec:4.4.3} & \nolinkurl{tur4/hizli.py} & \nolinkurl{tur4/denetciB/} (C\#, same termination step in every case); later: \nolinkurl{ultra/hata/sec4_arama.py} and the auditor's program in \nolinkurl{ultra/hata/denetci/} (all 18 rows) \\
Computation~\ref{comp:5.4} & exact-algebra classification of small models and single cells & \nolinkurl{kod/ispatlayici.py}, \nolinkurl{tur7/kanitla.py} & re-run in \nolinkurl{tur7/denetci2/}; internals audited once, earlier \\
Theorem~\ref{thm:10}, $k\le3$ (superseded by the hand proof) & same prover & \nolinkurl{tur7/kanitla.py} & as above \\
Computation~\ref{comp:6.8} & exhaustive search over seeds (degree $\le34$; $\le78$ with $b(0)=1$) & \nolinkurl{tur9/fable/sanit.py} (degree $\le34$); \nolinkurl{ultra/sanA/hizli2.py} ($b(0)=1$, degree $\le78$) & \nolinkurl{tur9/denetci/d4_agac.py} (degree $\le50$), \nolinkurl{tur9/denetci/d4_kaba.py} (brute force, degree $\le14$); \nolinkurl{makale/hakem/agac.py} (degree $\le40$); \nolinkurl{ultra/sanA/denetci/d2_bfs.py} ($b(0)=1$, degree $\le88$) \\
Remark~\ref{rem:6.17} & the exact decision procedure at depths $\ge1$; the depth data and the seed counts & \nolinkurl{ultra/kopru/k2_kesin.py} & \nolinkurl{ultra/kopru/denetci/} (\nolinkurl{d2_liste.py}, \nolinkurl{d3_derin.py}, \nolinkurl{d4_uzun.py}; depth 12 for $1+y^2+\dots+y^8$ by one program only) \\
Computation~\ref{comp:6.9} & constant-centre search, $K=8,\dots,13$ & \nolinkurl{tur5/sabit_arama.py} & \nolinkurl{tur5/denetci/} ($K=8,\dots,12$ only) \\
Theorem~\ref{thm:15}(b) & the automaton $\mathcal A_W$ for the 127 sets $W$, and the controls without (R1), (R2), (R3) & \nolinkurl{tur13/t12_otomat.py}, \nolinkurl{tur13/t14_otomat2.py} (second program of the same run) & \nolinkurl{tur13/denetci/d1_otomat.py} \\
Proposition~\ref{prop:8.15} & the 26 types and the latch at every time & \nolinkurl{tur13/t15_p16_ornek.py} & \nolinkurl{tur13/denetci/d3_ornekC.py} (up to $t<131\,072$) \\
Theorem~\ref{thm:16}, periods $16b$ & the automaton $\mathcal A_{4,W}$ for all 16 384 sets $W$ & \nolinkurl{tur13b/b6_otomat16b.js}, \nolinkurl{tur13b/b8_otomat16b_py.py}, \nolinkurl{tur13b/b9v_p16_dogrulama.js} & \nolinkurl{tur13b/denetci/oto/Program.cs} \\
Theorem~\ref{thm:16}, periods $32b$ & depth-first search over the classes and the automaton $\mathcal A_{5,W}$ & \nolinkurl{tur13b/b9_otomat32b.js} (cross-check on 30 sets: \nolinkurl{tur13b/b12_capraz32.py}) & \nolinkurl{tur13b/denetci/oto/Program.cs} (full tree) \\
Theorem~\ref{thm:16}, period 64 & the candidates of $\Sigma_6$ and the linear systems & \nolinkurl{tur13b/b1_sayim64.py}, \nolinkurl{tur13b/b4_cozucu.js} & \nolinkurl{tur13b/denetci/p64/Program.cs} \\
Theorem~\ref{thm:16}, periods 16 and 32 (first route, $\Sigma_4$, $\Sigma_5$) & the finite systems & \nolinkurl{tur13/t16_mandal2_sistem.py}, \nolinkurl{tur13/t19_p32_dogrusal.py} & \nolinkurl{tur13/denetci/d2_sistemE.py} \\
Section~\ref{sec:8}, Remarks 8 and 9 & the automaton of Theorem~\ref{thm:15}(b) with the Rule 210 constants; the isomorphism & \nolinkurl{tur13c/s3_otomat.py} & \nolinkurl{tur13c/denetci/d3_otomat.py} \\
\end{longtable}
}

\section{Numerical tests (not part of any proof)}\label{sec:B}

{\footnotesize
\setlength{\tabcolsep}{0.012\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.247\linewidth}>{\raggedright\arraybackslash}p{0.381\linewidth}>{\raggedright\arraybackslash}p{0.300\linewidth}}
\hline
\textbf{Statement tested} & \textbf{Script(s)} & \textbf{Range} \\
\hline
\endhead
\hline
\endfoot
Lemmas~\ref{lem:3.1}, \ref{lem:3.3}, \ref{lem:3.4}, Step 3 of Section~\ref{sec:3} (exact series) & \nolinkurl{tur3/ozdeslik.py}, \nolinkurl{tur3/ayrisma.py} & see scripts \\
Section~\ref{sec:3} method on Rule 150 and $M(\{-2\})$ (no false contradiction) & \nolinkurl{tur3/kontrol_model.py} & $n<150$ \\
Section~\ref{sec:4} frames on periodic models & \nolinkurl{tur4/kontrol3.py} & $n\le100$ \\
Germ predictions of Section~\ref{sec:4.4.2} & \nolinkurl{tur4/denetciB/} & 5381 synthetic sequences \\
Theorems~\ref{thm:4}, \ref{thm:5}, \ref{thm:6} & \nolinkurl{yaris3/kontrol_ana.py}, \nolinkurl{yaris3/hakem/t1.py} to \nolinkurl{t5.py} & $n<2500$; referee: $n<21000$ \\
Theorem~\ref{thm:7} & \nolinkurl{tur7/aile_kontrol.py}, \nolinkurl{tur7/denetci/denetim.py} & $k\le4$ ($k\le5$), 3000 (4200) steps \\
Theorems~\ref{thm:8}, \ref{thm:9}, \ref{thm:10} & \nolinkurl{tur7/aile2_kontrol.py}, \nolinkurl{tur7/denetci2/bagimsiz.py}, \nolinkurl{yaris4/hakem/h1_b7.py} & 3000 to 4200 steps \\
Lemma~\ref{lem:6.1}, Lemma~\ref{lem:6.3}, Theorem~\ref{thm:11} & \nolinkurl{yaris4/fable3/toeplitz2.py}, \nolinkurl{kenar.py}, \nolinkurl{kenar2.py}, \nolinkurl{esonlu.py}; \nolinkurl{yaris4/hakem/h2_lemE.py}, \nolinkurl{h3_toep.py} & synthetic data; $N\le5$; 63 co-finite $S$, 1500 steps \\
Propositions~\ref{prop:6.4} to \ref{prop:6.7}, Theorem~\ref{thm:12} & \nolinkurl{tur9/fable/kontrol.py}; \nolinkurl{tur9/denetci/d1_onerme1.py}, \nolinkurl{d2_onerme2.py}, \nolinkurl{d3_teoremA.py}, \nolinkurl{d3b_onerme4.py} & 23 models, 260 to 400 steps; 255 models, 1200 steps \\
Lemmas~\ref{lem:6.10}, \ref{lem:6.11}, Propositions~\ref{prop:6.12}, \ref{prop:6.13} & \nolinkurl{ultra/serit/t1_sinama.py} to \nolinkurl{t5_canli.py}; \nolinkurl{ultra/serit/denetci/d1.py}, \nolinkurl{d2.py} & synthetic periodic data; the failure for $p=3,5,6,7$ (54 496 of 111 100 instances) \\
Lemmas~\ref{lem:6.14}, \ref{lem:6.15}, Corollary~\ref{cor:6.16} & \nolinkurl{ultra/sanA/lemma_sinama.py}; \nolinkurl{ultra/sanA/denetci/d1_kucuk.py}, \nolinkurl{d3_karsilastir.py}, \nolinkurl{d4_ek.py}, \nolinkurl{d5_x.py} & see the reports \\
Proposition~\ref{prop:7.1} & \nolinkurl{tur9/fable/gorsel.py}, \nolinkurl{tur9/denetci2/e1_D.py} & $K\le150$ \\
Theorem~\ref{thm:14}, Corollary~\ref{cor:8.7} (Lemma~\ref{lem:8.1}, latch, candidate sequences) & \nolinkurl{ultra/condrey/teorem_kontrol.py}, \nolinkurl{onsav_test.py}; \nolinkurl{ultra/condrey/denetci/denet.py} & pre-period $\le7$, $p\le8$ (researcher); pre-period $\le9$, $p\le7$ and $p=8$, pre-period $\le7$ (auditor); 1024 to 1200 steps \\
Lemmas~\ref{lem:8.8}, \ref{lem:8.11}, \ref{lem:8.12} (formulas and spanning) & \nolinkurl{tur13/t18_formul_o.py}, \nolinkurl{t13_dogrula_b.py}, \nolinkurl{t9_span.py}; \nolinkurl{tur13b/b11_ayristirma32.py}; \nolinkurl{tur13/denetci/d2_sistemE.py}, \nolinkurl{d5_germe.py}; \nolinkurl{tur13b/denetci/d1_ayrisma.py}, \nolinkurl{d2_Bformul64.py} & $a\le6$, $b\le33$; no discrepancy \\
Proposition~\ref{prop:8.15} and the second latch & \nolinkurl{tur13/t8b_p16_mandal2.py}; \nolinkurl{tur13/denetci/d3_ornekC.py} & $t<131\,072$ \\
\eqref{eq:8.1} and the latch at all times, least period 8, 16, 24 (Section~\ref{sec:8}, Remark 7) & \nolinkurl{tur13/t1_ara.py} & prefix length $\le27$; no survivor \\
Centre columns over $2^{20}$ steps (Section~\ref{sec:8}, Remark 7) & \nolinkurl{tur13b/b10_gercek_merkez.py}; \nolinkurl{tur13b/denetci/sim/Program.cs} & $S=\{1,2\},\{1,2,3\},\{1,2,5\}$, Rule 30 \\
Section~\ref{sec:8}, Remarks 8 and 9 (Rule 210 models, the half scale, \eqref{eq:8.1} with the Rule 210 latch) & \nolinkurl{tur13c/s0_yarim_olcek.py}, \nolinkurl{s1_adli_modeller.py}, \nolinkurl{s2_rastgele.py}, \nolinkurl{s4_dfs.py}, \nolinkurl{s5_ornek.py}, \nolinkurl{s6_S210_alt_kumeler.py}; \nolinkurl{tur13c/denetci/d1_temel.py}, \nolinkurl{d2_tarama.py}, \nolinkurl{d4_gerceklesme.py} & see the reports; no periodic centre column contradicting Remark 8 \\
Section~\ref{sec:9}, item 3 (branching of the edge frame) & \nolinkurl{ultra/blambda/lam2.py}, \nolinkurl{dogrula1.py}, \nolinkurl{dogrula2.py}, \nolinkurl{yarim.py}; \nolinkurl{ultra/blambda/denetci/d1_benzetim.py} to \nolinkurl{d6_bekleme_r150.py} & $j\le2\cdot10^6$ \\
Sections~\ref{sec:3}, \ref{sec:4} (later re-check) & \nolinkurl{ultra/hata/sec3.py}, \nolinkurl{sec4_k3.py}, \nolinkurl{sec4_arama.py}, \nolinkurl{germ_test.py}, \nolinkurl{lemma_gf4.py}, \nolinkurl{cesitli.py}, \nolinkurl{kontrol_baslangic.py}; \nolinkurl{ultra/hata/denetci/} & see the reports \\
Observations~\ref{obs:4.2} to \ref{obs:4.4} & \nolinkurl{tur5/}, \nolinkurl{tur7/serit_asimetri/} & see text \\
Observation~\ref{obs:4.5}, \ref{obs:5.5} to \ref{obs:5.8} & \nolinkurl{tur7/komsu.py}, \nolinkurl{tur7/tara.py}, \nolinkurl{tur7/ates_bicim.py}, \nolinkurl{yaris3/hakem/}, \nolinkurl{yaris3/kuantum/tur2/saydam.py} & see text \\
\end{longtable}
}

While merging the sources, the closed forms of Theorems~\ref{thm:4} to \ref{thm:10} (columns, firing series and centre) were re-checked once more against direct simulation for 660 steps on small members of each family ($m=1,5,17$; $\{0\}$ with $\{-8,7,-32,31\}$; $Q=8,32$; $j=14,3,8,4,28$), without discrepancy. This is a test, not a proof, and that script was not kept in the project. A permanent script that performs these tests and more now exists: \nolinkurl{makale/hakem/sinama.py} (written in the referee check of this paper; 42 tests, no discrepancy; numerical tests, not proofs).

\section{Audit status}\label{sec:C}

``Audited'' always means: re-derived once in an independent check, made by a separate run of Claude that had not written the result; ``referee check'' refers to a check of this kind that read all results of one round or the whole paper (what each one re-derived is stated where it is cited); the words ``referee'', ``auditor'' and ``researcher'' in the tables and notes refer to such runs of Claude. In the two earlier drafts from which Sections~\ref{sec:3} and \ref{sec:4} are taken, and in the audit reports on those drafts, Lemmas~\ref{lem:3.1}--\ref{lem:3.4}, \ref{lem:4.A} and \ref{lem:4.B} are Lemmas 1 to 6, in the same order. The literature searches of Section~\ref{sec:1.5} are logged in \nolinkurl{yaris3/literatur/zb.json} (query log) and \nolinkurl{tur10/zbmath/RAPOR.md}. A ``round'' is a numbered stage of the project; the numbers only indicate the order in time. The column ``Source audit'' refers to the result in the form in which it was first written in the project. The column ``This paper'' refers to the write-up given here, which was read in one independent referee check on 2026-12-29 (\nolinkurl{makale/hakem/RAPOR.md}). The verdict was: revise, no critical finding; this version incorporates the revisions. The changed passages, namely Section~\ref{sec:1.5}, the lemma numbering and Appendices~\ref{sec:C} and~\ref{sec:D}, were re-read in a second, independent check on 2026-12-29 (\nolinkurl{makale/hakem2/RAPOR.md}); the verdict was: minor corrections, which are applied here. The remaining sections were not re-read on that occasion, and the text of these last corrections has not been re-read. The material added in round 11 (Sections~\ref{sec:6.5}, \ref{sec:6.6} and \ref{sec:8}, the extension of Computation~\ref{comp:6.8}, the correction in Lemma~\ref{lem:3.3} and the further programs for Computation~\ref{comp:4.1}) was audited in its source form as stated in the table, and was written into this paper from the audited reports; that write-up has not been read in a second check. The same holds for the material of round 13 (Section~\ref{sec:8.1}, and the corrections of Section~\ref{sec:8}, Remarks 1 and 2, and of Appendix~\ref{sec:D}), which was added on 2026-12-30.

{\footnotesize
\setlength{\tabcolsep}{0.012\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.172\linewidth}>{\raggedright\arraybackslash}p{0.130\linewidth}>{\raggedright\arraybackslash}p{0.350\linewidth}>{\raggedright\arraybackslash}p{0.252\linewidth}}
\hline
\textbf{Result} & \textbf{Written in} & \textbf{Source audit} & \textbf{This paper (referee check, 2026-12-29)} \\
\hline
\endhead
\hline
\endfoot
Theorem~\ref{thm:1} & round 3 & independent check (\nolinkurl{tur3/denetci/RAPOR.md}): valid; wording corrections applied, corrected text not re-read & algebra \textbf{not} re-derived; transfer from the draft compared word by word, the elimination table of Section~\ref{sec:3.5} re-done by hand, the simulation table by code \\
Theorem~\ref{thm:2} & round 4 & independent check (\nolinkurl{tur4/denetciA/RAPOR.md}): valid; as above & algebra \textbf{not} re-derived; transfer compared word by word, simulation table of Section~\ref{sec:4.3.5} checked by code \\
Theorem~\ref{thm:3}, Computation~\ref{comp:4.1} & round 4 & independent check (\nolinkurl{tur4/denetciB/RAPOR.md}): valid; one definition error and four missing justifications found, all corrected in the text; the corrected text was not re-read & algebra \textbf{not} re-derived; Computation~\ref{comp:4.1} \textbf{not} re-run \\
Theorems~\ref{thm:4}, \ref{thm:5}, \ref{thm:6} & two competing runs (round 6) & referee check of that round (\nolinkurl{yaris3/hakem/RAPOR.md}): valid (Theorem~\ref{thm:6} in the half-scale form, in outline) & proofs rewritten for this paper; re-derived line by line, including the new direct proof of Theorem~\ref{thm:6} \\
Theorem~\ref{thm:7} & round 7 & independent check (\nolinkurl{tur7/denetci/RAPOR.md}): valid & presented via Lemma~\ref{lem:2.7} and Lemma~\ref{lem:5.2} instead of the original three steps; re-derived \\
Theorems~\ref{thm:8}, \ref{thm:9} & round 7 & independent check (\nolinkurl{tur7/denetci2/RAPOR.md}): valid & re-derived \\
Theorem~\ref{thm:10} & round 8 & referee check (\nolinkurl{yaris4/hakem/RAPOR.md}): valid & re-derived \\
Computation~\ref{comp:5.4}; the $\{-2\}$ check of Section~\ref{sec:5.8} & prover, earlier rounds & prover audited once, earlier; re-run in \nolinkurl{tur7/denetci2/} & Computation~\ref{comp:5.4} \textbf{not} re-run, internals not checked; the $\{-2\}$ hand check re-derived; the extension to $\{1\}$ and $\{-2,1\}$ was added in the last revision and has \textbf{not} been re-read \\
Proposition~\ref{prop:5.9} & round 12 (\nolinkurl{tur12/RAPOR.md}, Propositions 12.6 to 12.9) & independent check (\nolinkurl{tur12/denetci/RAPOR.md}): valid with corrections (applied here); simulation over $2^{18}$ steps matches the closed forms bit by bit & added after the referee report; re-derived once more before inclusion \\
Theorem~\ref{thm:11} (Lemmas~\ref{lem:6.1}, \ref{lem:6.3}, Corollary~\ref{cor:6.2}) & round 8, one run; independently, a second run & referee check (\nolinkurl{yaris4/hakem/RAPOR.md}): valid. The summary note of round 8 was itself not audited; this paper follows the reports and the verdicts of the referee check, not the note & re-derived \\
Propositions~\ref{prop:6.4} to \ref{prop:6.7}, Theorem~\ref{thm:12} & round 9 & independent check (\nolinkurl{tur9/denetci/RAPOR.md}): valid, four small corrections (applied here) & re-derived \\
Computation~\ref{comp:6.8} & round 9; extended in round 11 (\nolinkurl{ultra/sanA/RAPOR.md}) & independent program by the auditor of round 9 (degree $\le36$ at that time; re-run to degree $\le50$ in round 11); independent program by the auditor of round 11 (\nolinkurl{ultra/sanA/denetci/RAPOR.md}, degree $\le88$ with $b(0)=1$) & reproduced by a third program (\nolinkurl{makale/hakem/agac.py}) for degree $\le40$, that is $K\le21$ \\
Computation~\ref{comp:6.9} & round 5 & independent check (\nolinkurl{tur5/denetci/RAPOR.md}): $K=8,\dots,12$ confirmed & \textbf{not} re-run; numbers compared with the sources \\
Proposition~\ref{prop:7.1} & round 9 & independent check (\nolinkurl{tur9/denetci2/RAPOR.md}): valid & given here in the auditor's more detailed form; re-derived \\
Lemmas~\ref{lem:6.10}, \ref{lem:6.11}, Propositions~\ref{prop:6.12}, \ref{prop:6.13}, Theorem~\ref{thm:13} & round 11 (\nolinkurl{ultra/serit/RAPOR.md}) & independent check (\nolinkurl{ultra/serit/denetci/RAPOR.md}): valid with corrections (the size condition in step 3 of Proposition~\ref{prop:6.13}, the dependence of the rotation on $2^M$ mod 3, the scope statement, the missing positive control), all applied here & written from the reports; \textbf{not} re-read \\
Lemmas~\ref{lem:6.14}, \ref{lem:6.15}, Corollary~\ref{cor:6.16} & round 11 (\nolinkurl{ultra/sanA/RAPOR.md}) & independent check (\nolinkurl{ultra/sanA/denetci/RAPOR.md}): valid & written from the reports; \textbf{not} re-read \\
Remark~\ref{rem:6.17} & round 11 (\nolinkurl{ultra/kopru/RAPOR.md}) & independent check (\nolinkurl{ultra/kopru/denetci/RAPOR.md}): valid with corrections, applied here (among them: the obstruction uses neither the constant centre nor the right half) & written from the reports; \textbf{not} re-read \\
Section~\ref{sec:8} (Lemmas~\ref{lem:8.1} to \ref{lem:8.6}, Theorem~\ref{thm:14}, Corollary~\ref{cor:8.7}) & round 11 (\nolinkurl{ultra/condrey/RAPOR.md}) & independent check (\nolinkurl{ultra/condrey/denetci/RAPOR.md}): valid with corrections; the proof of Lemma~\ref{lem:8.6}(N) was completed by the auditor and is given here in the completed form; notation clash removed & written from the reports; \textbf{not} re-read \\
Lemmas~\ref{lem:8.8} to \ref{lem:8.12}, Proposition~\ref{prop:8.13}, Theorem~\ref{thm:15}, Corollary~\ref{cor:8.14}, Proposition~\ref{prop:8.15} & round 13 (\nolinkurl{tur13/RAPOR.md}) & independent check (\nolinkurl{tur13/denetci/RAPOR.md}): valid with corrections, applied here (in Proposition~\ref{prop:8.15} the latch fails 13 times, the last at $t=60$, not only at $t=8$; the composition of shifts in Lemma~\ref{lem:8.12} needs $\sigma_{N+j\,\mathrm{ord}_b(2),u}=\sigma_{N,u}$; the remark on Rule 210); the computer-assisted parts reproduced by independent programs & added on 2026-12-30, written from the reports; \textbf{not} re-read \\
Lemma~\ref{lem:8.16}, Proposition~\ref{prop:8.17}, Lemma~\ref{lem:8.18}, Theorem~\ref{thm:16} & rounds 13 and 13b (\nolinkurl{tur13/RAPOR.md}, \nolinkurl{tur13b/RAPOR.md}) & independent checks (\nolinkurl{tur13/denetci/RAPOR.md}, \nolinkurl{tur13b/denetci/RAPOR.md}): valid with corrections, applied here (among them a one-line proof of ``$\Omega=0$ if and only if $w$ is 32-periodic'', and the labels ``one program'' and ``not audited'', which are outdated); every count of Theorem~\ref{thm:16} reproduced by an independent program & added on 2026-12-30, written from the reports; \textbf{not} re-read \\
Section~\ref{sec:8}, Remarks 8 and 9; corrections of Remarks 1 and 2 and of the entry (1) for Theorem~\ref{thm:14} in Appendix~\ref{sec:D} & round 13c (\nolinkurl{tur13c/RAPOR.md}) & independent check (\nolinkurl{tur13c/denetci/RAPOR.md}): valid with corrections, applied here (the false sentence was in Appendix~\ref{sec:D}, while the sentence of Remark 1 was incomplete; Remark 2 was false for (H); requirement (1) is not to be redefined) & added on 2026-12-30, written from the reports; \textbf{not} re-read \\
Sections~\ref{sec:3} and \ref{sec:4} (algebra, tables, Computation~\ref{comp:4.1}) & rounds 3 and 4 & round 11: an error-hunting run (\nolinkurl{ultra/hata/RAPOR.md}) and its auditor (\nolinkurl{ultra/hata/denetci/RAPOR.md}) re-derived the algebra and re-ran the tables; one correction (Lemma~\ref{lem:3.3}(3): $2^{w+1}$ replaced by $2^w$); Computation~\ref{comp:4.1} reproduced by two further programs & the correction applied \\
Section~\ref{sec:9}, item 3 (branching of the edge frame) & round 11 (\nolinkurl{ultra/blambda/}) & reproduced numerically in an independent check (\nolinkurl{ultra/blambda/denetci/}) & numerical statement only \\
Proposition~\ref{prop:2.6} & round 8 and, independently, the round 7 note & referee check (round 8): valid & re-derived \\
Section~\ref{sec:2} otherwise (Lemmas~\ref{lem:2.1} to \ref{lem:2.3}, \ref{lem:2.7}, \ref{lem:2.9}, Proposition~\ref{prop:2.4}, Corollaries~\ref{cor:2.5}, \ref{cor:2.8}) & standard; assembled for this paper & parts re-derived by several auditors & re-derived \\
Remark~\ref{rem:5.3} & this paper &  & labelled as a sketch; the ``only'' part was not derived by the referee \\
Observations~\ref{obs:4.2} to \ref{obs:4.5} and \ref{obs:5.6} to \ref{obs:5.8} & numerical &  & not reproduced; Observation~\ref{obs:5.5} partly (2-kernel sizes) \\
The elementary Rule 30 argument of Section~\ref{sec:1.5} & round 8, as a remark & no audit of this remark is recorded & re-derived in the referee check (finding 2); the written form in Section~\ref{sec:1.5} was re-derived step by step in the second check (\nolinkurl{makale/hakem2/RAPOR.md}) \\
The Condrey paragraph of Section~\ref{sec:1.5} & one reading of the full text (\nolinkurl{tur9/condrey/RAPOR.md}) &  & written after the referee report; compared sentence by sentence with the full text in the second check (\nolinkurl{makale/hakem2/RAPOR.md}), which also followed the main chain of \cite{C26}; not a referee check of \cite{C26} \\
The remark on $M(S)$ in Section~\ref{sec:1.5} & the run that made that reading (\nolinkurl{tur9/condrey/RAPOR.md}) &  & re-derived once and tested numerically in the second check: valid; kept as a remark, not used \\
\end{longtable}
}

In summary: the referee check re-derived the proofs of Sections~\ref{sec:2}, \ref{sec:5}, \ref{sec:6.1}--\ref{sec:6.4} and \ref{sec:7}; did not re-derive the algebra of Sections~\ref{sec:3} and \ref{sec:4}; did not re-run Computations~\ref{comp:4.1}, \ref{comp:5.4} and \ref{comp:6.9}; and reproduced Computation~\ref{comp:6.8} with a third program up to $K\le21$. In that check each proof was derived once, by a single run. The round-11 material was not part of that check.

\section{The four sanity requirements, theorem by theorem}\label{sec:D}

The requirements are those of Section~\ref{sec:1.6}: (1) the argument must fail for the linear rules (Rules 90, 150) and for Rule 210; (2) it must not exclude periodicity in the models whose centre column is periodic; (3) it must use the single seed; (4) it must not rest on a finite computation unless that is a proved reduction. The table was compiled in the referee check of this paper and is reproduced here in translation; the rows for Theorems~\ref{thm:13} to \ref{thm:16} and for Proposition~\ref{prop:5.9} were added later from the audit reports, and the entry (1) for Theorem~\ref{thm:14} was corrected in round 13.

{\footnotesize
\setlength{\tabcolsep}{0.012\linewidth}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.130\linewidth}>{\raggedright\arraybackslash}p{0.279\linewidth}>{\raggedright\arraybackslash}p{0.202\linewidth}>{\raggedright\arraybackslash}p{0.139\linewidth}>{\raggedright\arraybackslash}p{0.130\linewidth}}
\hline
\textbf{Theorems} & \textbf{(1)} & \textbf{(2)} & \textbf{(3)} & \textbf{(4)} \\
\hline
\endhead
\hline
\endfoot
1, 2 & passes (Sections~\ref{sec:3.6}, \ref{sec:4.5}: no contradiction for Rule 150 and for $\{-2\}$) & passes & $i_0=1$ and the two empty halves & the 8-step and 7-step tables, also written out by hand \\
3 with Computation~\ref{comp:4.1} & passes ($\{-2\}$ survives the search) & passes & the data of $W$ come from the single seed & explicitly computer-assisted \\
4, 6 to 10 & if nothing fires nothing is claimed; non-periodicity comes from the linear part (Section~\ref{sec:5}, introduction) & $\{-2\},\{0\},\{1\},\{-2,1\}$ lie in none of the families; the $k=0$ analogues ($m=2$, $j=0$, $j=2$, ...) fail in simulation; the sets of Theorem~\ref{thm:5} contain 0, those of Theorems~\ref{thm:4} and \ref{thm:6} do not & $G_i$ and the uniqueness step of Lemma~\ref{lem:2.7} & none \\
Prop 5.9 & the firing series enter through Lemma~\ref{lem:2.7} and are nonzero, except that of the cell $-2$ in $\{-2,2\}$, which never fires (there the cell 2 fires as in Theorem~\ref{thm:7}); non-periodicity comes from the linear part & the closed forms are verified, not inferred; the same verification gives the periodic models of Section~\ref{sec:5.8} (no firing) & $G_i$ and the uniqueness step of Lemma~\ref{lem:2.7} & none: the program only suggested the closed forms \\
5 & a periodicity statement; serves as control & is itself the control family & $G_i$ & none \\
11 & Lemma~\ref{lem:6.3} is false for a Rule 150 edge & none of the periodic models is left co-finite & \eqref{eq:2.8}, the empty right half and the empty left tail & none \\
12 & $(\ast)$ and the fourth step need the OR & $\{-2\}$ is outside the hypothesis, and the proof stops exactly at the fourth step for it & Corollary~\ref{cor:6.2} and the leading 1 of $\Phi$ & none (Computation~\ref{comp:6.8} is separate and labelled) \\
13 & $(\ast)$ and step 4 of Proposition~\ref{prop:6.13} need the OR & $\{-2\}$ is outside the hypothesis; steps 1 to 3 run and the proof stops at step 4 & Lemma~\ref{lem:6.10} through \eqref{eq:2.8}, the light cone, $\Phi(0)=1$ & none \\
14, Cor 8.7 & passes for Rules 90 and 150 at cell 1 (no latch, so the argument does not start; Rule 150 has centre identically 1, as the theorem allows); does \textbf{not} fail for Rule 210 at cell 1: there the same proof runs under $c\mapsto1+c$ and gives the mirror statement (eventually 0), which is true and attained in class (H) with Rule 170 at the cells $\ge2$ (no such $M(S)$ is known); the property used is the latch, which 32 elementary rules have (Section~\ref{sec:8}, Remarks 1 and 8) & $M(\{1\})$ (centre identically 1) is allowed by Theorem~\ref{thm:14}, and Corollary~\ref{cor:8.7} does not apply to it; the other periodic models are outside the class & Lemma~\ref{lem:8.1} uses the empty left tail and $x_0(0)=1$ & none \\
15, 16 (Section~\ref{sec:8.1}) & as for Theorem~\ref{thm:14}; with Rule 210 at cell 1 Theorem~\ref{thm:15} holds in the mirror form (Remark 8), which is true and attained; Theorem~\ref{thm:16} also needs the second latch (Lemma~\ref{lem:8.16}), which does not carry over to Rule 210 & $M(\{1\})$ has a constant tail, allowed; Theorem~\ref{thm:16} does not apply to it ($2\notin S$); the other periodic models are outside the class; every finite system and automaton has solutions or live components when one constraint is removed & $i_0=1$ and $c(-1)=0$ in Lemma~\ref{lem:8.10}(i), Proposition~\ref{prop:8.13} (R0) and Proposition~\ref{prop:8.17}(a) (through $0\in D_0$), and through \eqref{eq:8.1} & explicitly computer-assisted after proved reductions; every odd $b$ is covered by Lemma~\ref{lem:8.12}, proved by hand \\
\end{longtable}
}

A common weakness, already stated in Section~\ref{sec:6.3} (Remark 4): since no model is known with $S\subset\mathbb Z_{<0}$, firing OR cells and a constant centre column, Lemma~\ref{lem:6.1}, Proposition~\ref{prop:6.5}, Lemmas~\ref{lem:6.10}, \ref{lem:6.11}, Proposition~\ref{prop:6.12} and Theorems~\ref{thm:11} to \ref{thm:13} cannot be tested end to end on a positive example.

\section*{Interactive material}
\addcontentsline{toc}{section}{Interactive material}

An interactive web page accompanies this paper: \url{https://ondermutluer.com/rule30/} (Turkish version: \url{https://ondermutluer.com/tr/rule30/}). It lets the reader run the mixed models $M(S)$ for any set $S$ of OR cells, view their space-time diagrams and centre columns, and try the visual and statistical views described in the project (polygon and spiral arrangements, a three-dimensional space-time view, spectra and sound). The page is for illustration only; no result of this paper depends on it.

\section*{Statement on the use of AI tools}
\addcontentsline{toc}{section}{Statement on the use of AI tools}

This paper was prepared with Claude (Anthropic). The computations, the proofs and their checks, the literature search and the text were produced with Claude under the direction of the author. The checks, audits and referee checks mentioned in the paper were likewise carried out with Claude, each by a separate run of Claude that had not produced the text being checked.

\section*{References}
\addcontentsline{toc}{section}{References}
Bibliographic details were checked on 2026-12-29 against the records of zbMATH Open and arXiv (metadata only: authors, title, journal, volume, pages, year); the Zbl numbers are those of zbMATH Open. The contents were not re-checked against the full texts, and several items were seen in abstract, review or search summary only, as stated. Entries marked ``Citation not verified'' could not be checked in this way.

\begingroup\small\renewcommand{\section}[2]{}

\endgroup


\begin{thebibliography}{AHPPS97}
\bibitem[W19]{W19} S. Wolfram, \emph{Announcing the Rule 30 Prizes}, 2019, \url{https://writings.stephenwolfram.com/2019/10/announcing-the-rule-30-prizes/} ; \url{https://rule30prize.org}
\bibitem[NKS]{NKS} S. Wolfram, \emph{A New Kind of Science}, Wolfram Media, 2002, notes on pp. 871 and 885. Citation not verified: the page references are taken from links in the project's literature notes only.
\bibitem[AHPPS97]{AHPPS97} J.-P. Allouche, F. von Haeseler, H.-O. Peitgen, A. Petersen, G. Skordev, \emph{Automaticity of double sequences generated by one-dimensional linear cellular automata}, Theoret. Comput. Sci. 188 (1997), no. 1--2, 195--209. Zbl 0943.11020. zbMATH record only.
\bibitem[C26]{C26} D. L. Condrey, \emph{Finite configurations cannot generate a constant trace in Rule 30}, arXiv:2609.09431 (2026). Not refereed. Read in full (HTML version v1) once; not a referee check.
\bibitem[CM26]{CM26} E. Chan-L\'opez, A. Mart\'{\i}n-Ruiz, \emph{Symmetric nonlinear cellular automata as algebraic references for Rule 30}, arXiv:2604.00165 (2026).
\bibitem[Co-repo]{Co-repo} D. Condrey, repository \nolinkurl{github.com/dcondrey/rule30} (file \nolinkurl{RULE30-STATE-OF-KNOWLEDGE.md}).
\bibitem[CPY07]{CPY07} E. M. Coven, M. Pivato, R. Yassawi, \emph{Prevalence of odometers in cellular automata}, Proc. Amer. Math. Soc. 135 (2007), no. 3, 815--821. Zbl 1189.37011. Not read.
\bibitem[DFP12]{DFP12} A. Dennunzio, E. Formenti, J. Provillard, \emph{Non-uniform cellular automata: classes, dynamics, and decidability}, Inform. and Comput. 215 (2012), 32--46; arXiv:1107.5228. Zbl 1260.68249. Abstract only.
\bibitem[DS06]{DS06} E. Deutsch, B. E. Sagan, \emph{Congruences for Catalan and Motzkin numbers and related sequences}, J. Number Theory 117 (2006), no. 1, 191--215; arXiv:math/0407326. Zbl 1163.11310. See also OEIS A039963.
\bibitem[HTK87]{HTK87} H. Hartman, P. Tamayo, W. Klein, \emph{Inhomogeneous cellular automata and statistical mechanics}, Complex Systems 1 (1987), no. 2, 245--256. Zbl 0709.73590. Abstract only.
\bibitem[J86]{J86} E. Jen, \emph{Global properties of cellular automata}, J. Stat. Phys. 43 (1986), 219--242. Zbl 0638.68043. Not read.
\bibitem[J90]{J90} E. Jen, \emph{Aperiodicity in one-dimensional cellular automata}, Physica D 45 (1990), 3--18. Zbl 0729.68057. Not read.
\bibitem[K18]{K18} S. Karmakar, \emph{An experiment with some Rule 30 and Rule 150 hybrid non-linear cellular automata for cryptography}, J. Cellular Automata 13 (2018), 461--477. Abstract only. Citation not verified: the zbMATH query for this item failed; details as in the project notes.
\bibitem[Ka26]{Ka26} I. Kaimfa, \emph{Periodic Forcing, Echo Constraints and the Non-Periodicity of the Rule 30 Centre Column}, Hexagon 2610.00573v1 (October 2026), \url{https://hexagonmath.org/2610.00573v1} . Not refereed; full text of version 1 read, proofs not checked.
\bibitem[KK21]{KK21} S. Kamilya, J. Kari, \emph{Nilpotency and periodic points in non-uniform cellular automata}, Acta Inform. 58 (2021), no. 4, 319--333. Zbl 1518.37020. zbMATH record only.
\bibitem[Ko22]{Ko22} J. Kopra, \emph{A natural class of cellular automata containing fractional multiplication automata, Rule 30, and others}, arXiv:2202.13809 (2022); and J. Kopra, \emph{Rapid left expansivity, a commonality between Wolfram's rule 30 and powers of p/q}, Theoret. Comput. Sci. 946 (2023), Article 113668, Zbl 1517.37021. Not read. Citation not verified: that the journal article is the published version of the preprint was not checked.
\bibitem[LD93]{LD93} B. Litow, Ph. Dumas, \emph{Additive cellular automata and algebraic series}, Theoret. Comput. Sci. 119 (1993), no. 2, 345--354. Zbl 0787.68074. zbMATH record only.
\bibitem[MOW84]{MOW84} O. Martin, A. M. Odlyzko, S. Wolfram, \emph{Algebraic properties of cellular automata}, Comm. Math. Phys. 93 (1984), 219--258. Zbl 0564.68038. Not re-read for this paper.
\bibitem[MR21]{MR21} S. Maiti, D. Roy Chowdhury, \emph{Synthesis of maximum length cellular automata with nonlinearity injections}, J. Cell. Autom. 16 (2021), no. 1--2, 39--60. Zbl 1530.68176. Abstract only.
\bibitem[N26]{N26} T. Nersissian, \emph{Diagonal Periods and Newton Supports of Rules 30, 86 and 135}, arXiv:2609.25077 (2026). Authors and title checked against the arXiv record; search summary only, the body could not be read.
\bibitem[P22]{P22} X. K. Phung, \emph{Some pointwise and decidable properties of non-uniform cellular automata}, arXiv:2210.00676 (2022). arXiv record only.
\bibitem[R06]{R06} E. S. Rowland, \emph{Local nested structure in Rule 30}, Complex Systems 16 (2006), no. 3, 239--258. Zbl 1167.68393.
\bibitem[RY15]{RY15} E. Rowland, R. Yassawi, \emph{A characterization of p-automatic sequences as columns of linear cellular automata}, Adv. in Appl. Math. 63 (2015), 68--89; arXiv:1209.6008. Zbl 1326.37008.
\end{thebibliography}
\end{document}